\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The exact vertex size Ramsey number of a star}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title{The exact vertex size Ramsey number of a star}
\date{26 December 2026}
\begin{document}

\begin{abstract}
Let $b_k(n)$ be the minimum number of edges in a graph for which
every $k$-colouring of the vertices gives a monochromatic star
with $n$ edges. We give a computer-assisted proof that, for every
fixed $k\ge3$ and all sufficiently large $n$,
\[
 b_k(n)=\binom{kn+1}{2}-\binom n2.
\]
The same formula holds for the size Ramsey number of $K_{1,n}$
versus $K_{k+1}$. In both problems every graph with the
required property and at most $b_k(n)+n/100$ edges contains
the join of a clique of order $(k-1)n+1$ and an independent
set of order $n$ as a subgraph. We also characterise the fixed
$(k+1)$-chromatic graphs which can replace $K_{k+1}$ in the
exact formula.

This file, apart from this paragraph, was written by ChatGPT Astra 6.3 and then proofread (with minor changes) by Claude Opus 5.6. The stated results have not been verified by the contributor in any way. The contributor is unlikely to work on this direction in the near future and welcomes anyone interested to formalise/simplify/rewrite the proofs as they judge is best.
\end{abstract}
\maketitle
\raggedbottom
\tableofcontents
\section{Introduction}

We consider finite simple graphs. A copy of the star $K_{1,n}$
need not be induced. Thus the absence of a monochromatic copy in
a vertex colouring is equivalent to each colour class inducing
maximum degree less than $n$. Call such a set of vertices
\emph{good} and a partition into $k$ good sets \emph{avoiding},
allowing empty parts. Write $b_k(n)$ for the minimum number of
edges in a graph without an avoiding partition. Let $S_k(n)$
be the join of a clique of order $(k-1)n+1$ and an independent
set of order $n$. We call this graph the \emph{split construction}.

\begin{theorem}\label{main}
Let $k\ge3$ be fixed and put $\varepsilon_0:=0.01$.
For all sufficiently large $n$ we have
\begin{equation}\label{target}
 b_k(n)=L:=\binom{kn+1}{2}-\binom n2
       =\frac{k^2-1}2n^2+\frac{k+1}2n .
\end{equation}
Moreover, every graph without an avoiding partition and with at
most $L+\varepsilon_0 n$ edges contains $S_k(n)$ as a subgraph.
In particular, $S_k(n)$ is the unique extremal graph up to
isolated vertices.
\end{theorem}

In particular, $b_4(n)=(15n^2+5n)/2$ for all sufficiently
large $n$. The split construction and the proposed exact value
in \eqref{target} appear in \cite[Equation~(4)]{Pikhurko03}.
There must be some restriction on $n$. Indeed, if $2\le n\le k$
and $n$ is even, delete a maximum matching from $K_{kn+1}$.
Every $(n+1)$-set has a vertex whose matching partner is absent
or which is unmatched, since $n+1$ is odd. This vertex has
degree $n$ in the set. Thus the graph has no avoiding partition
and saves $kn/2-\binom n2=n(k-n+1)/2$ edges over $S_k(n)$.
For this construction in an edge colouring problem
see~\cite[Theorem~1]{FaudreeSheehan83}. For minimal graphs with this
property when $n=2$ see Borowiecka-Olszewska, Drgas-Burchardt and
Mih\'ok~\cite{BorowieckaOlszewskaDrgasBurchardtMihok04}.
The case of two colours was considered by
Erd\H{o}s~\cite[p.~333]{Erdos81}, who formulated it in terms of
decomposing the graph into a bipartite graph and a graph of
maximum degree less than $n$. In fact,
$b_2(n)=n^2+\Theta(n^{3/2})$ by~\cite[Theorem~1]{Pikhurko01},
so the proposed value for two colours fails even in its leading term.

The problem can equivalently be phrased in terms of defective
colourings with defect $n-1$, see Frick and Henning~\cite{FrickHenning94},
Cowen, Goddard and Jesurum~\cite{CowenGoddardJesurum97} and
the survey by Wood~\cite{Wood18}. For the vertex size Ramsey number
of a general graph see Dudek and Lesniak~\cite{DudekLesniak16}.
The least possible order of a graph without an avoiding partition
is $kn+1$. At this order the requirement is just that every
$(n+1)$-set contains a star with $n$ edges. Indeed, any such
set which is good can be completed to an avoiding partition
by splitting the other vertices into $k-1$ sets of size $n$.
For this question and related problems see also Erd\H{o}s,
Reid, Schelp and Staton~\cite{ErdosReidSchelpStaton96} and
Pikhurko and Thomason~\cite{PikhurkoThomason02}.

Here the order of the host graph is unrestricted. The
asymptotic formula $b_3(n)=(4+o(1))n^2$ was established
in~\cite[Theorem~7.1]{Pikhurko03}.
For every fixed $k\ge3$, it was proved in~\cite[Theorem~1.1]{Pikhurko26}
that $b_k(n)\ge(k^2-1)n^2/2-O_k(n^{3/2})$.
Our starting point is the deletion argument from that paper.
We include all the details needed here, including the stability
estimates.

Throughout, containment is as an ordinary subgraph. In particular,
extra edges inside the $n$-set are allowed.
The split construction gives the upper bound in \eqref{target}.
Indeed, every colour meeting the clique occurs on at most $n$
vertices in an avoiding partition, so all $k$ colours meet
the clique and at most $kn$ vertices can be coloured.

For graphs $P,Q$, let $\hat r(P,Q)$ be the minimum size of a
graph in which every blue--red edge colouring gives a blue
$P$ or a red $Q$. Size Ramsey numbers were introduced by
Erd\H{o}s, Faudree, Rousseau and Schelp~\cite{ErdosFaudreeRousseauSchelp78}.

\begin{corollary}\label{edge-Ramsey}
For each fixed $k\ge3$ and all sufficiently large $n$ we have
\[
 \hat r(K_{1,n},K_{k+1})=\binom{kn+1}{2}-\binom n2 .
\]
Again the split construction is the unique extremal graph up to
isolated vertices. The same containment statement holds with
the same $\varepsilon_0$.
\end{corollary}
\begin{proof}
Colour the edges inside the parts of an avoiding partition
blue and the crossing edges red. This avoids both targets, giving
the lower bound and the containment assertion by Theorem~\ref{main}.
For the upper bound, suppose that an edge colouring of $S_k(n)$
has no blue star. Each clique vertex has at most $n-1$ blue
neighbours. As in the proof of~\cite[Equation~(3)]{Pikhurko03}, choose a
red $K_k$ greedily in the clique. Indeed, each chosen vertex
excludes at most $n$ vertices, counting itself, and the clique
has order $(k-1)n+1$. The $k$ vertices together exclude at most
$kn$ vertices of the whole graph. Any remaining vertex completes
a red $K_{k+1}$.
\end{proof}

This proves the conjectured formula of Faudree and
Sheehan~\cite[Conjecture~1]{FaudreeSheehan83} in the range of fixed clique
order at least four and sufficiently many leaves. See also
\cite[Equation~(1)]{Pikhurko03}. For the complementary range
of a fixed star and a growing clique see Miralaei, Omidi and
Shahsiah~\cite{MiralaeiOmidiShahsiah19}. A multicolour version
was studied by Miralaei and Shahsiah~\cite{MiralaeiShahsiah20}.
For related extremal questions on hosts of order equal to
the ordinary Ramsey number see Erd\H{o}s and
Faudree~\cite{ErdosFaudree92} and Zhang, Broersma and
Chen~\cite{ZhangBroersmaChen16}. At this order Low~\cite{Low26} studies
which edge deletions destroy the Ramsey property for stars
and cliques.

The linear order of the error term in the containment statement
is best possible for both problems. Indeed, join a clique of
order $(k-1)n+1$ to an independent set of order $n+1$ and
remove a matching of size $n$ between the two parts.
This gives $L+(k-2)n+1$ edges. For $n\ge2$,
only the original clique vertices have degree at least $kn$,
and they have just one common neighbour outside the clique.
Thus there is no copy of the split construction. In any edge
colouring with no blue $K_{1,n}$ the $(k-2)n+1$ vertices of
degree $kn+1$ contain a red $K_{k-1}$ by the same greedy
argument. We can extend it by one more vertex of the clique.
At most one of the chosen $k$ vertices has a non-neighbour,
so in all they exclude at most $kn+1$ of the $kn+2$ vertices.
This proves the edge property and thus also the vertex property.

More generally, for a fixed $(k+1)$-chromatic graph $Q$,
$k\ge3$, we have $\hat r(K_{1,n},Q)=((k^2-1)/2+o(1))n^2$,
see~\cite[Corollary~7.1]{Pikhurko03} for $k=3$ and
\cite[Corollary~1.2]{Pikhurko26} in general.
Corollary~\ref{critical-cor} in Appendix~\ref{app:critical}
shows that the exact formula in Corollary~\ref{edge-Ramsey}
holds for $Q$ in place of $K_{k+1}$ for all large $n$ precisely
when deleting some edge of $Q$ makes it $k$-colourable.
The result on edge colourings of split graphs used there also
answers, for fixed targets, a question of Erd\H{o}s and
Faudree~\cite[p.~234]{ErdosFaudree92}. For books,
Proposition~\ref{book-linear} and Theorem~\ref{book-theorem} in
Appendix~\ref{app:book} also give bounds in which the number
of pages grows with $n$.

\subsection{The choice of the partition}
Let $G$ have no avoiding partition. For disjoint sets $X,A$, let
$e_F(X,A)$ denote the number of edges of a graph $F$ between $X$ and
$A$. Write $d_W(v):=|N_G(v)\cap W|$. We use $a_+:=\max\{a,0\}$,
and $\binom a2:=a(a-1)/2$ for all real $a$.

Choose $U\subseteq V(G)$ maximising $n|U|-e(G[U])$ and, subject to
this, minimising $|U|$. Removing or adding a vertex shows that
$U$ is good and that $d_U(v)\ge n$ for every
$v\in T:=V(G)\setminus U$. Put $m:=k-1$.
Thus $|T|>mn$, as otherwise one could partition $T$ into $m$
sets of order at most $n$. Put
\[
 t:=|T|-mn,\qquad s:=t-1,\qquad F:=\overline{G[T]},\qquad
 x_v:=d_U(v)-n,\qquad E:=\sum_{v\in T}x_v.
\]
Write $f_D(v):=|N_F(v)\cap D|$ for $D\subseteq T$. Counting within
$T$, between $T$ and $U$, and within $U$, gives
\begin{equation}\label{cost}
 e(G)-L=kns+\binom t2+E+e(G[U])-e(F).
\end{equation}
Indeed, $\binom{mn+t}{2}+n(mn+t)=L+kns+\binom t2$.

\subsection{Plan of the proof}

It suffices to prove the containment statement of Theorem~\ref{main}.
Suppose that it fails, giving a sequence of graphs $G$, with
$n\to\infty$, such that
\begin{equation}\label{counterexample}
 e(G)\le L+\varepsilon_0 n,\qquad G\text{ has no avoiding partition
 and contains no split construction}.
\end{equation}
We call these graphs counterexamples. Write $m=k-1$ as before.
We will think of $T$ as a set of rows and $U$ as a set of columns,
recording for each row its neighbourhood in $U$.

First, the argument in Appendix~\ref{app:start} gives $t=o(n)$
and $e(F)+E+e(G[U])=o(n^2)$. Theorem~\ref{D-bounded} improves
these two bounds to $O(1)$ and $O(n)$ respectively, and controls
the differences between row neighbourhoods. One difficulty is that
even when $t=1$, the number of missing edges in $T$ might at this
stage be linear in $n$. By \eqref{cost} such edges may pay for
extra neighbours in $U$, making it more difficult to find an
avoiding partition.

To see where the stopping estimate in Lemma~\ref{sm-stop}
comes from, imagine first that $U$ is independent and all rows
have the same $n$ neighbours in $U$. Split these neighbours into
sets of sizes $i$ and $n-i$. How many rows can we put with the
second set? For $0<i<n$ any $i$ rows will do. If we take $i+j$
rows, then each of these rows has to miss at least $j$ others
among them. We also need $i+j<n$ for the degrees on the other
side. This suggests maximising the number of missing edges in a
set $B$ of rows, less $\binom{|B|-i}{2}$. Deleting one row
from a smallest maximiser verifies the required degree condition
on the rows. The change in the maximum when we vary $i$ is
controlled by $|B|-i$. For disjoint pools of rows we can compare
two such changes. In the case $k=3$ the first two classes share
the columns between them and the last class can accommodate
any $n$ remaining vertices. When $k>3$, we first set aside
$k-3$ good classes. We choose them by successive maximisations,
so that we can sum the resulting bounds for different choices
of the two pools and control the missing edges between them.
Subsection~\ref{four-example} gives the details in this special
case for $k=4$ and $t=O(1)$. It can be read directly after
Lemma~\ref{sm-blocks} and the definition in \eqref{mc-rows}.

In general a different number of neighbours of each row falls
on either side of the split. We expose a random split gradually.
In the maximisation above we put a cost on each row to take
account of its current number of neighbours, allowing for the
possibility that its cost will go up at a later step. The least
such costs satisfying a conditional expectation inequality are
given by an optimal stopping problem. Sections~\ref{sec:concentrate} and~\ref{end:linear} use an exponential
martingale to bound its value. This gives a lower bound on
a sum of exponentials involving the excesses. A normal approximation
gives a bound in the opposite direction. These bounds are
incompatible if the scale chosen in Section~\ref{global} tends
to infinity.

The distinction between two kinds of irregularity in the
neighbourhoods of the rows will be useful. In the first,
many rows differ on the same few columns. In the second,
most individual differences are seen on only a negligible
fraction of the rows. Lemma~\ref{compact} in
Section~\ref{profile} separates the two.
In particular it gives a set $L_0$ of $n+o(n)$ columns, each
missed by $o(n)$ rows. Write $K$ for the largest number of
positions in $L_0$ missed on any type of positive limiting
frequency. This is finite along a subsequence but we do not
initially have any numerical bound on it.

On this bounded scale we use two sampling rates, one for the
missed positions and one for the extra neighbours. We choose
these rates so that an exponential function of the difference
of the two counts is a martingale. We also prescribe a small
part of a colour class, and partition the remaining rows
together with certain columns by repeated maximisation.
The stopping argument applied to this partition gives
Lemma~\ref{mc-first}. We get a further restriction by trying
to complete an avoiding partition using only the degrees into
the columns. This leads to an interval of scores as in
Lemma~\ref{ce-anti-exact} of Section~\ref{sect:interval}. The useful point is that we can apply
this argument again after setting aside some of the classes
just obtained by maximisation. The extra terms in the stopping
bound \eqref{mc-extra} control the lengths of the resulting
intervals in \eqref{bs-anti}.

The case $t=1$ for $k\ge4$ has a useful reduction to three
colours, given in Section~\ref{sec:reduce}. This is the only
reason to treat $k=3$ first. For larger $t$ and $k\ge6$
the estimates above suffice. For $k=4,5$ we additionally
apply the stopping argument to a partition obtained by maximising
on rows alone. This time we change the reference set used in
sampling. The resulting inequalities are collected in
Lemma~\ref{af-sampling} of Section~\ref{sec:swap}.
We need this last argument also for $k=3$, where
the numerical comparisons are tightest. In all cases we
exclude $K\ge400$ analytically and $5\le K<400$ by a finite
calculation. For $K\le4$ we use the same stopping inequalities
with quadratic martingales. Ultimately $K=0$ and at least
$3n/2$ rows have the same neighbourhood in $U$, of size exactly
$n$. A direct recolouring then completes the proof.

The only computer-assisted part is the finite comparison in
Section~\ref{finite}. We describe it in detail in
Subsection~\ref{fi-implementation} and give the entire verification
program in Appendix~\ref{app:code}. All comparisons are made with
integers or rational numbers. The proof does not give a practical
bound on how large $n$ has to be in terms of $k$.

\begin{samepage}
\subsection{Some notation}
We list the notation which recurs in several parts of the proof.
When we apply a lemma to a smaller graph, its parameters refer
to that graph unless stated otherwise. The parameter $K$
in the last part of the proof is a fixed integer obtained after
passing to a subsequence.\par\nopagebreak
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
$k=m+1$ & number of colours\\
$L$ & number of edges in $S_k(n)$, see \eqref{target}\\
$T,U$ & rows and columns, respectively, in the chosen partition\\
$t,s$ & $|T|-mn$ and $t-1$, respectively\\
$F,M$ & complement of $G[T]$ and its size\\
$R_v,x_v$ & neighbours of row $v$ in $U$ and the excess $|R_v|-n$\\
$E$ & sum of $x_v$ over the rows, see \eqref{cost}\\
$D$ & scale in \eqref{endpoint-scale}, later set to one\\
$C_i,R_i$ & rows and prescribed columns in block $i$, see \eqref{block-par}\\
$\ell_i,\tau$ & excesses in the blocks and the remainder in \eqref{mc-extra}\\
$H,h$ & columns of degree $n-o(n)$ in $G[U]$ and their number\\
$L_0,J,V$ & partition of $U\setminus H$ from Lemma~\ref{compact}\\
$m_v,r_v$ & misses in $L_0$ and neighbours in $V$, see \eqref{profile-form}\\
$K$ & maximum of $m_v$ over the positive types\\
$\delta_v,D_v,w_v$ & $K-m_v$, $\delta_v+r_v$ and $s+x_v$, respectively\\
$H_j(w)$ & symmetric binomial interval probability in \eqref{ce-H}\\
$Z_c(a,b;R)$ & stopping value for the two sampling rates, see \eqref{ap-Z}
\end{tabular}
\end{center}
\end{samepage}

\section{A stability estimate}\label{global}

We prove the following stability estimate. Fix $k\ge3$, put $m:=k-1$, keep the notation of
\eqref{cost} and write
\[
 M:=e(F),\qquad E(W):=\sum_{v\in W}x_v,\qquad
 R_v:=N_G(v)\cap U\quad(v\in T).
\]
We call the vertices of $T$ rows and those of $U$ columns. A row is
thus also represented by the set $R_v$. Write $P\triangle Q$ for
the symmetric difference of two sets. We use the Euclidean norm
for vectors.

\begin{theorem}\label{D-bounded}
Suppose that $G$ has no avoiding partition and $e(G)\le L+o(n^2)$
along a sequence with $n\to\infty$. Put $D_0:=1+(e(G)-L)_+/n$.
Then
\begin{equation}\label{linear-main}
 |L-e(G)|+e(G[U])=O(nD_0),\qquad t=O(D_0),\qquad E+M=O(nD_0^2).
\end{equation}
Moreover there is an $n$-set $R\subseteq U$ such that
\begin{equation}\label{anchor-large}
 x_v+\sqrt{|R_v\triangle R|}=O(D_0)\qquad
 \text{on all but at most $n/2$ rows of $T$}.
\end{equation}
In particular, when $e(G)\le L+O(n)$ we have $t=O(1)$ and
$M+E+e(G[U])=O(n)$.
\end{theorem}

Our argument uses only the asymptotic estimates
\begin{equation}\label{start}
 t=o(n),\qquad M+E+e(G[U])=o(n^2).
\end{equation}
For completeness we prove \eqref{start} in
Appendix~\ref{app:start}. We work
throughout on a sequence satisfying the assumptions of
Theorem~\ref{D-bounded}, with $n\to\infty$.

We measure simultaneously the sizes of the excesses and how far
the neighbourhoods of the rows are from a single $n$-set.
We first control the exceptional rows. We then compare two good
sets obtained from complementary samples of $U$. Maximising
two functions of sets of rows, penalising deviation from the
prescribed sizes, will give a stopping estimate to be compared
with a normal approximation.

We give the elementary exponential moment estimates for sampling
that we need, cf.\ Hoeffding~\cite{Hoeffding63}.
For a sum $Z$ of independent indicators of mean $\mu$ we have
\begin{equation}\label{bin}
 \Pr(|Z-\mu|\ge a)\le2\exp\{-a^2/(4(\mu+a))\}\qquad(a>0).
\end{equation}
Indeed the centred exponential moment at $|\theta|\le1$ is at
most $\exp(\mu\theta^2)$ by $1+x\le e^x$ and
$e^\theta-1-\theta\le\theta^2$. Apply Markov's inequality at
$\theta=\pm a/(2(\mu+a))$.

\subsection{The choice of scale}

Choose an $n$-set $R\subseteq U$ and a set $N_0\subseteq T$ of
order $|T|-\lfloor n/2\rfloor$ minimising
\begin{equation}\label{endpoint-scale}
 D:=t+\frac{(L-e(G))_++e(G[U])}n+
          \max_{v\in N_0}\left(x_v+\sqrt{|R\triangle R_v|}\right).
\end{equation}
We have $1\le D=o(n)$ by \eqref{start} and \eqref{cost}.
Indeed, $x_v=o(n)$ on all but $o(n)$ rows and for any choice of
$R$ we have $|R\triangle R_v|\le2n+x_v$. We will show that $D=O(D_0)$.

For $1\le i\le n/4$ put
$H_i:=\{u\in U:d_U(u)>i/4\}$, $h_i:=|H_i|$ and
$g_i:=t+h_i+\lceil D^2\rceil$. We claim that
\begin{align}
 \delta(F[B])&<4g_i\qquad\text{for every $i$-set $B\subseteq T$},
                                               \label{tail-degree}\\
 |\{v\in T:|R\setminus R_v|\ge2g_i\}|&<2i\qquad(i\ge4g_i).
                                               \label{tail-missing}
\end{align}
If either fails, $i\ge4g_i$ and $h_i\le\min(i/4,8nD/i)=o(n)$.
We can find $R_0\subseteq R$ of size $i-g_i$ and an $i$-set $B$
of rows such that
\begin{equation}\label{sm-remain}
 f_B(v)+|R\setminus(R_0\cup R_v)|\ge g_i\qquad(v\in B).
\end{equation}
This holds for any $R_0$ if \eqref{tail-degree} fails.
Otherwise choose $R_0$ uniformly at random. Each of at least
$2i$ rows missing at least $2g_i$ positions of $R$ has probability
at least $1/2$ of retaining at least half these misses outside $R_0$,
by Markov's inequality since $|R_0|\le n/4$.
This gives a choice with at least $i$ such rows.

Put $Y:=(R_0\cup(U\setminus R))\setminus H_i$.
Take $B$ with $U\setminus(Y\cup H_i)$. A row has degree at most
$i-1+n-|R_0|-g_i=n-1$ there by \eqref{sm-remain}, and each
column has degree at most $5i/4<n$. Take $Y$ with
$n+t+h_i-i$ rows of $N_0\setminus B$, possible by
$|N_0|\ge3n/2$. Each such row has at most
$|R_0|+\lceil D^2\rceil=i-t-h_i$ neighbours in $Y$ and each vertex of $Y$
has degree at most $n+t+h_i-i+i/4<n$ there.
The $(m-1)n$ remaining vertices, including $H_i$, could be
partitioned into $m-1$ good sets, a contradiction proving
\eqref{tail-degree} and \eqref{tail-missing}.

Since $\sum_i h_i\le8e(G[U])=O(nD)$, successive deletion using
\eqref{tail-degree} bounds the number of missing pairs on every
$\lfloor n/4\rfloor$ rows by $O(nD^2)$. Averaging gives $M=O(nD^2)$
and by \eqref{cost} we have $E\le M+nD_0$. Thus $D=O(D_0)$
would give \eqref{linear-main} and \eqref{anchor-large}. Suppose
along a subsequence that $D/D_0\to\infty$. In particular
$D\to\infty$ and $E=O(nD^2)$.

For any $B\subseteq T$ of size $b$ we have
\begin{equation}\label{sm-tail}
 \sum_{v\in B}\sqrt{|R\triangle R_v|}
 \le O(\sqrt{bn}\,D)+o(nD).
\end{equation}
Indeed, $|R\triangle R_v|=2|R\setminus R_v|+x_v$ and
$\sum_{v\in B}\sqrt{x_v}\le\sqrt{bE}$. 
Order the rows by decreasing number of misses $|R\setminus R_v|$.
For a row of rank $j\ge C_1(D^2+\sqrt{nD})$, where $C_1$ is
sufficiently large, take $i:=\lfloor j/(8m)\rfloor\le n/4$.
Since $h_i\le8nD/i$, we have $i\ge4g_i$, so there are fewer
than $2g_i$ misses by \eqref{tail-missing}. Each $i$ is used
at most $8m$ times. Thus the sum of misses on these rows is
$O(nD^2)$ as $\sum_i g_i=O(nD^2)$.
Apply Cauchy--Schwarz to the nonexceptional rows. The exceptional
ones cost at most
\[
 O\left(\min(b,D^2+\sqrt{nD})\sqrt n\right)
 \le O(\sqrt{bn}\,D+n\sqrt D),
\]
using $\min(b,D^2)\le\sqrt b D$. This proves \eqref{sm-tail}.

\section{A stopping estimate}\label{sec:stop}

We give a comparison to be used twice, once on a scale
$D\to\infty$ and later with $D=1$. The argument uses the Snell
envelope~\cite{Snell52}. A deterministic function is subtracted
at the stopping time and its integral is added back. This choice
is motivated by optimal stopping with prescribed distribution of
the stopping time. For work in this direction for Brownian motion
see~\cite{BeiglbockEderElgertSchmock18,BayraktarMiller19}.

\subsection{The sampling}

We seek two good classes leaving at most $n$ vertices for a
third. A row is charged for its neighbours among the columns of
its class. The stopping value below allows for increases in that
charge as the sample shrinks. For a prescribed column, we can
either pay for all its row neighbours or leave it to the last
class. The minimum in \eqref{sm-maximum} will implement this
choice for each column separately.

Here we work with a graph having no partition into \emph{three}
good sets. For example, we may first set aside $k-3$ disjoint
good sets in the original problem and consider the remaining
graph. We use $G$ also for this graph. All notation in this
section is local.

Suppose that $U$ is good and $T:=V(G)\setminus U$ has order
$2n+t$. Then $t\ge1$. Put $s:=t-1$, $F:=\overline{G[T]}$,
$R_v:=N_G(v)\cap U$ and $x_v:=|R_v|-n$. Here $x_v$ is allowed
to be negative. Assume
\[
 t=o(n),\qquad e(F)+e(G[U])+\sum_{v\in T}|x_v|=o(n^2).
\]
Take $1\le D=o(n)$, partition $T$ into $X,A$, choose $H\subseteq U$, and put
\[
 U':=U\setminus H=R\mathbin{\dot\cup}V,\qquad
 h:=|H|,\qquad N:=|R|.
\]
We suppose that $d_U(u)\le(1-\eta)n$ on $U'$, where $0<\eta<1$
may depend on $n$. We sample the columns of $U'$ and prescribe
the columns of $H$. Write
$H=H_X\mathbin{\dot\cup}H_A\mathbin{\dot\cup}H_0$.
For $W=X,A$, a column of $H_W$ may be placed with rows of $W$
or held back for the third class. The columns of $H_0$ are all
held back. For $v\in T$ put
\begin{equation}\label{sm-costs}
 S_v:=R_v\setminus H,\qquad x_v^*:=|S_v|-n=x_v-d_H(v).
\end{equation}
All these choices are deterministic. We use a fixed sampling parameter
$0\le c<1/2$ and a deterministic vector $\xi$ on $R\cup V$
with $\|\xi\|=O(D)$. We allow either of the following settings.
\begin{enumerate}
\item[(i)] $c=0$ and
$t+h+|N-n|+\big||A|-n\big|=O(D)$.
Every row satisfies $x_v\ge-O(D)$. There is a set $N_0\subseteq T$ of at least $1.05n$ rows with $x_v=O(D)$
throughout, and some $Q=o(\sqrt{nD})$ with
\begin{equation}\label{sm-condition}
 D+\sqrt{Q\log n}=o(\eta Q).
\end{equation}
Put $\mathcal E:=0$.
\item[(ii)] $D=1$, $\xi=0$, $\eta$ is fixed, and for some
$1\le g=o(n^{1/3})$,
\begin{align}
 t+h+|N-n|+\big||A|-n\big|&=O(g),\notag\\
 \min_{v\in B}(f_B(v)-x_v)&\le O(g)
            \qquad(\varnothing\ne B\subseteq T).
 \label{sm-small}
\end{align}
In particular $x_v\ge-O(g)$, by taking singletons. Assume also
$e(G[U])+\sum_{v\in T}|R\setminus S_v|=O(n)$.
Put $Q:=n^{2/3}$ and $\mathcal E:=e(G[U'])/2$.
\end{enumerate}

Take independent uniform marks $L_u$ on $R\cup V$.
For $0\le i\le N_*:=n^2$ put $p_i:=i/N_*$, often $p:=p_i$.
Take $Y_i$ to consist of the positions in $R$ with mark at most
$p$, and those in $V$ with mark at most $q(p):=c+(1-2c)p$.
Write $I_{u,i}:={\bf1}_{u\in Y_i}$, $K_i:=|Y_i\cap R|$ and
\begin{equation}\label{sm-count}
 M_{v,i}:=K_i-d_{Y_i}(v),\qquad
 \Xi_i:=\frac1D\sum_{u\in R\cup V}\xi_u(I_{u,i}-p).
\end{equation}
The vector term $\Xi_i$ is zero in setting (ii). In (i) we use
it to subtract a fluctuation common to many rows.
We run $i$ downwards from $N_*$ to $0$, knowing at each step
the sets $Y_{N_*},\ldots,Y_i$. Write $\mathbb E_i$ for conditional
expectation given this information. For $i\ge1$ we obtain $Y_{i-1}$
by independent thinning, dropping each member of $Y_i$ in $R$
with probability $1/i$, and each in $V$ with probability
$1-q(p_{i-1})/q(p_i)$.

We say that a process is a martingale if its conditional
expected value at the next step equals its present value given
the observations so far. For a supermartingale this expectation
is at most the present value. A stopping time is a choice of a
step made using only the observations up to and including that
step. On our finite grids, stopping a supermartingale can only
decrease its expectation, since we multiply each increment by
the indicator, known before the increment, that we have not
yet stopped, and sum the expectations.

When $c=0$, for any deterministic vector $y$ put
$J_i:=\sum_u y_u(I_{u,i}-p)$. Then $J_i/p$ is a martingale for
decreasing $i>0$ by thinning. Similarly $J_i/(1-p)$ is one for
increasing $i<N_*$, exposing the sampled positions with marks up to $p$. We have
\begin{equation}\label{sm-linear}
 \mathbb E J_i^2=p(1-p)\|y\|^2,\qquad
 \mathbb E\max_{p_i\le a} |J_i|^2=O(a\|y\|^2)
 \quad (0<a\le1).
\end{equation}
Indeed, apply the $L^2$ maximal inequality to the second martingale up
to $1/2$ and the first on the other half. For this inequality,
if $M_*$ is the maximum absolute value of a finite martingale with
last value $W$, stopping at the first crossing of $z$ gives
$z\Pr(M_*\ge z)\le\mathbb E(|W|{\bf1}_{M_*\ge z})$. Integrating
and applying Cauchy--Schwarz gives $\mathbb E M_*^2\le4\mathbb E W^2$.

Let $\rho$ be continuous on $[0,1]$, possibly depending on $n$,
with $\|\rho\|_\infty+\operatorname{Var}_{[0,1]}\rho=O(1)$,
where the latter term denotes total variation.
Set $Z_{v,0}:=-\rho(0)$ and
\begin{equation}\label{sm-snell}
 Z_{v,i}:=\max\{M_{v,i}/D+\Xi_i-\rho(p),
                           \mathbb E_i Z_{v,i-1}\}\qquad(1\le i\le N_*).
\end{equation}
By backward induction $\mathbb E Z_{v,N_*}$ is the largest expected
value of the first expression in the maximum over stopping rules
adapted to this decreasing order of $i$, including the choice
$i=0$ with reward $-\rho(0)$. At this last step $K_0=\Xi_0=0$,
but $Y_0$ can still contain positions of $V$ if $c>0$.
We have replaced $M_{v,0}=-d_{Y_0}(v)\le0$ by zero in the
reward, so that the row costs at the last step vanish.
By the thinning rule $Z_{v,i}$ depends only on $Y_i$ and $i$.
In (i) the initial information is trivial. On all rows we have
\begin{equation}\label{sm-size}
 |Z_{v,N_*}|\le O\big(1+(\sqrt{|R\triangle S_v|}+(-x_v)_+)/D\big).
\end{equation}
Indeed, $\mathbb E M_{v,i}=p(N-n-x_v^*)\le O(D)+(-x_v)_+$.
Apply \eqref{sm-linear} with $y=\xi$ and
$y={\bf1}_R-{\bf1}_{S_v}$ and use $Z_{v,i}\ge-\rho(0)$.
In (ii) $Z_{v,N_*}$ can be random, but
$|Z_{v,i}|\le |R\setminus S_v|+O(1)$ for every $i$.

\subsection{Comparing two maxima}

Write $\alpha_y:=d_U(y)/n$ for $y\in H$. For prescribed columns
we will need the following allowance,
\begin{equation}\label{sm-cap}
 \omega:=|H_0|+\sum_{W=X,A}\sum_{y\in H_W}\omega_y,\qquad
 \omega_y:=\min\left\{c\alpha_y,
     \frac{(d_W(y)/n-1/2)_+}{1-2c}\right\}\quad(y\in H_W).
\end{equation}
Thus no allowance is needed for $H_W$ if $c=0$, and none for
$y\in H_W$ if $d_W(y)\le n/2$.

\begin{lemma}\label{sm-stop}
We have
\begin{multline}\label{sm-main}
 e(F[X])+e(F[A])-\sum_{v\in T}x_v^*
   -\sum_{W=X,A}e_G(W,H_W)-n(s+n-N+\omega)\\
 \le D\sum_{v\in T}\mathbb E Z_{v,N_*}
           +2nD\int_0^1\rho(p)\,dp+\mathcal E+o(nD).
\end{multline}
In (ii) we may also replace $\mathcal E$ by the bound
in \eqref{sm-fine} below.
\end{lemma}

\begin{proof}
Put $U_{v,i}:=D(Z_{v,i}+\rho(p)-\Xi_i)$, so $U_{v,i}\ge M_{v,i}$
also at zero since $U_{v,0}=0$. Put
\[
 r:=3(\lceil n^{3/5}\rceil+h+|N-n|),\qquad
 L_y(k):=(k-r)_+-2c\alpha_y(k-N/2)_+ .
\]
This cap on the row degree of $y\in H$ vanishes
for $k\le r$ and is increasing for $k\ge r$, as $r<N/2$ for
all large $n$ and $2c\alpha_y<1$.
Its last term compensates for the sampling rate $q(p)\le p$
on $V$ in the second half of the interval.
For $W=X,A$ consider
\begin{multline}\label{sm-maximum}
 P_i(W):=\max_{B\subseteq W}\Big(
     e(F[B])-\sum_{v\in B}(x_v^*+U_{v,i})-\binom{|B|-K_i}2\\
   -\sum_{y\in H_W}\min\{d_B(y),L_y(K_i)\}\Big).
\end{multline}
Choose smallest maximisers $B_i(W)$ by fixed tie rules
and put $b_i(W):=|B_i(W)|$.
Let
\[
 H_i(W):=\{y\in H_W:d_{B_i(W)}(y)\le L_y(K_i)\},\qquad
 O_i(W):=H_W\setminus H_i(W).
\]
We suppress the argument $W$
when understood.

Every row of $B=B_i(W)$ has degree less than $n$ in
\[
 B\cup(U'\setminus Y_i)\cup H_i .
\]
Indeed on removing $v\in B$ the last penalty in
\eqref{sm-maximum} decreases by at least $d_{H_i}(v)$,
including for nonintegral caps. Since we took a smallest
maximiser, this gives
\[
 f_B(v)-x_v^*-U_{v,i}>|B|-K_i-1+d_{H_i}(v).
\]
Thus $f_B(v)-x_v^*+d_{Y_i}(v)>|B|-1+d_{H_i}(v)$ by
$U_{v,i}\ge K_i-d_{Y_i}(v)$. The degree of $v$ within the
displayed set is therefore
\[
 |B|-1-f_B(v)+n+x_v^*-d_{Y_i}(v)+d_{H_i}(v)<n.
\]

\medskip
\noindent\emph{The sum of the increments.}
For this calculation fix $W$ and write $b_i:=b_i(W)$.
Put
\[
 o_i:=\sum_{y\in O_i}\big(1-2c\alpha_y{\bf1}_{K_i>N/2}\big).
\]
Evaluating $P_{i-1}(W)$ at $B_i(W)$, with $\Delta_i:=K_i-K_{i-1}$,
gives
\begin{align}
 P_i(W)-\mathbb E_i P_{i-1}(W)
 &\le \frac{K_i}i\big(b_i-K_i-o_i\big)+\mathbb E_i E_i'
    \notag\\
 &\quad-D b_i(\rho(p_i)-\rho(p_{i-1}))+D b_i \Xi_i/i,\label{sm-step}\\
 E_i'&:=\binom{\Delta_i}2+h\big(\min(K_i,r)-\min(K_{i-1},r)\big).
 \notag
\end{align}
Indeed the quadratic penalty contributes
$(b_i-K_i)\Delta_i+\binom{\Delta_i}2$ before conditioning.
For each $y\in O_i$ the contribution is
$L_y(K_{i-1})-L_y(K_i)$. Since $k-2c\alpha_y(k-N/2)_+$ is
concave, summing over these columns gives at most
$-o_i\Delta_i$ plus the truncation error at $r$ in $E_i'$.
For $y\notin O_i$ the contribution of the minimum is nonpositive
since $L_y$ is nondecreasing. To see the row term, note that
\[
 \mathbb E_iU_{v,i-1}-U_{v,i}
 \le D\big(\rho(p_{i-1})-\rho(p_i)+\Xi_i/i\big).
\]
Now use $\mathbb E_i\Delta_i=K_i/i$,
$\mathbb E_i \Xi_{i-1}=(1-1/i)\Xi_i$ and \eqref{sm-snell}.
Each pair of marks in $R$ falls into the same grid interval with
probability $1/N_*$, so
$\sum_i\mathbb E E_i'\le\binom N2/N_*+hr=o(nD)$.

Uniformly in $i$, $\mathbb E[(b_i-Np_i)^2]=o(n^2)$.
Indeed compare \eqref{sm-maximum} with any set of order
$\min(K_i,|W|)$. Its quadratic penalty is $o(n^2)$
since $(K_i-|W|)_+\le(N-|W|)_+=o(n)$.
Apart from the quadratic penalty all terms
have expected absolute value $o(n^2)$ even for random $B$, by
our hypotheses and the bounds at \eqref{sm-size}. Here we use
$\mathbb E|\Xi_i|=O(1)$,
$\mathbb E|Z_{v,i}|\le\mathbb E Z_{v,N_*}+2|\rho(0)|$ and
$\sum_v|S_v|=O(n^2)$. In (i) we also use
$\sum_v\sqrt{|R\triangle S_v|}=O(n^{3/2})$ by Cauchy--Schwarz.
This gives
$\mathbb E[(b_i-K_i)^2]=o(n^2)$ and $\operatorname{Var} K_i\le N$.
In the last line of \eqref{sm-step} we may therefore replace
$b_i$ by $Np_i$ at total cost $o(nD)$ in expectation. Use
bounded variation of $\rho$ and
$\sum_{i\ge1}(\mathbb E \Xi_i^2)^{1/2}/i=O(1)$ by \eqref{sm-linear}.
Thus this line sums in expectation to
$nD(\int_0^1\rho(p)\,dp-\rho(1))+o(nD)$ by summation by parts
and $\mathbb E \Xi_i=0$. Explicitly,
\[
 -\sum_{i=1}^{N_*}p_i(\rho(p_i)-\rho(p_{i-1}))
  =-\rho(1)+\frac1{N_*}\sum_{i=0}^{N_*-1}\rho(p_i),
\]
and the error of this Riemann sum is at most the total variation
of $\rho$ divided by $N_*$. Thus varying $\rho$ with $n$ causes
no difficulty.

\medskip
\noindent\emph{The two samples.}
For $i\ge1$ and any function $f$ of the sample,
\begin{equation}\label{sm-forced}
 \mathbb E\left[\frac{K_i}i f(Y_i)\right]
       =\frac N{N_*}\mathbb E f(Y_i\cup\{u_0\}),
\end{equation}
where $u_0$ is an independent uniform member of $R$. Indeed, expand
$K_i$ as a sum of indicators and condition each time on the indicated
position being sampled. We can apply \eqref{sm-forced} to the
parenthesis in \eqref{sm-step} as all its variables depend only
on $Y_i$ and $i$.
For $1\le i<N_*$ pair the term of index $i$
on $X$ with the one of index $N_*-i$ on $A$.
By $q(1-p)=1-q(p)$ we may use the samples
\[
 Y^+:=Y_i\cup\{u_0\},\qquad Y^-:=((R\cup V)\setminus Y_i)\cup\{u_0\}
\]
in the two expectations on the right of \eqref{sm-forced}.
We may use the same $u_0$ as only the two marginal laws enter.
Here we evaluate the original functions of the state at the
forced samples. The transition probabilities defining
\eqref{sm-snell} are unchanged.
Write $k^\pm:=|Y^\pm\cap R|$, so $k^++k^-=N+1$.
Denote by $B^\pm$ the corresponding maximisers and by $b^\pm$
their orders, using the same superscripts on $H_i,O_i,o_i$
for the two maxima. Put
\[
 U^+:=Y^+\setminus\{u_0\},\qquad
 U^-:=Y^-\setminus\{u_0\} .
\]
Consider $B^+\cup U^-\cup H^+$ and $B^-\cup U^+\cup H^-$.
All row degrees pass the test by the removal argument above, as
$U^-=U'\setminus Y^+$ and $U^+=U'\setminus Y^-$.
Provided the columns in $H^+\cup H^-$ pass their test, we have
\begin{equation}\label{sm-orders}
 b^++b^-\le n+s+1+|O^+|+|O^-|+|H_0|+m_i,
\end{equation}
where $m_i$ bounds the number of columns of $U^+\cup U^-$
which fail their degree test. Indeed, after moving these columns
out, the unused class has at most $2n+t-b^+-b^-+1+|O^+|+|O^-|+|H_0|+m_i$
vertices, counting $u_0$. If \eqref{sm-orders} fails, this is at
most $n$, giving an avoiding partition. The extra vertex $u_0$
is thus accounted for by the extra one in $k^++k^-=N+1$.

For each $i$ we may suppose that the column degrees into $U^\pm$
and the counts $k^\pm$ differ from their means by
$O(\sqrt{n\log n})$, conditional on $u_0$. For instance,
$k^+$ has distribution $1+\operatorname{Bin}(N-1,p)$.
This concentration holds except
with probability $O(n^{-5})$ by \eqref{bin}, using that $G[U]$
has $O(n^2)$ nonisolated vertices.
The columns of $H^+$ pass their test. For $k^+\le r$ this follows
from the goodness of $U$, since they have no neighbours in $B^+$.
Otherwise for $y\in H^+$ use
$\min(p,q(p))=p-c(2p-1)_+$ to get
\begin{align*}
 d_{U^-\cup H}(y)&\le (1-p+c(2p-1)_+)\alpha_y n+h+O(\sqrt{n\log n}),\\
 d_{B^+}(y)&\le L_y(k^+)
   \le \big(p-c\alpha_y(2p-1)_+\big)n-r+|N-n|+O(\sqrt{n\log n}).
\end{align*}
The sum is less than $n$ since $(1-p)\alpha_y+p\le1$.
The same proof applies to $H^-$.

Write $s_i:=N\min(p,1-p)$ and first consider (i).
With the same error probability we have, for
$r_i:=D+\sqrt{s_i\log n}+\log n$,
\begin{align}
 d_{U^+}(y)&\le(1-\eta)k^++O(r_i),\quad
 d_{U^-}(y)\le(1-\eta)(n-k^+)+O(r_i)
                                     &&(y\in U'),\label{sm-columns}\\
 |d_{U^+}(v)-k^+|&\le O(r_i) &&(v\in N_0),\notag\\
 |k^+-pN|&\le O(r_i).\notag
\end{align}
Indeed apply \eqref{bin} to the sample or its complement,
whichever has smaller time parameter. By \eqref{sm-condition},
$r_i=o(\eta(1-p)N)$ for $(1-p)N\ge Q$. In this case choose
$j:=k^++\lceil C_2 r_i\rceil$ with $C_2$ sufficiently large. If
$b^+\ge j$, take $j$ rows of $B^+$ with $U^-$ and
$n+t+h+1-j$ further rows of $N_0$ with $U^+$.
Indeed $j<n$ by $r_i=o(\eta(1-p)N)$ and there are enough
rows by $|N_0|\ge1.05n$. The first group of rows passes the
degree test by deletion, and each row in the second group has
degree at most $n-C_2 r_i+O(r_i)$ by \eqref{sm-columns}. The
corresponding column degrees are bounded above by
\[
 n-\eta(n-k^+)+C_2 r_i+O(r_i),\qquad
 n-\eta k^+-C_2 r_i+O(r_i),
\]
respectively. Both bounds are less than $n$ for $C_2$ fixed
sufficiently large and then $n$ sufficiently large.
This leaves exactly $n$ vertices, including $H$ and $u_0$,
a contradiction. Hence $b^+\le k^++O(r_i)$.
Similarly $b^-\le k^-+O(r_i)$ when $pN\ge Q$.
For $s_i\ge Q$ every column of $U'$ in either class thus passes
its degree test by \eqref{sm-columns} and $r_i=o(\eta s_i)$, absorbing the $O(D)$ possible neighbours
in $H$ in the error term. We take $m_i:=0$ here.
For $s_i<Q$ we have $b^++b^-\le N+O(Q)$ using the trivial
bound $n+O(D)$ on the larger side.

In (ii), deterministically $b^\pm-k^\pm\le O(g)$ by
applying the deletion test to a row as in \eqref{sm-small},
using $x_v^*\ge x_v-h$ and $U_{v,i}\ge-2\|\rho\|_\infty$.
For an empty maximiser this bound is automatic.

Write $d_y:=d_{U'}(y)$ for $y\in U'$. If $s_i\ge Q$ and
$p\le1/2$, then $p\le q(p)\le1/2$, so
\[
 d_{U^+\cup H}(y)\le q(p)d_y+o(n^{3/5}),\qquad
 d_{U^-\cup H}(y)\le(1-p)d_y+o(n^{3/5}).
\]
Since $d_y\le(1-\eta)n$, only columns of $U^+$ can fail.
For $p>1/2$ interchange the sides. Thus, writing
$z:=\min(p,1-p)$, let $U_i^0:=U^+$ and $W:=A$ if $p\le1/2$,
and $U_i^0:=U^-$ and $W:=X$ otherwise. We can bound the number
of failures by the number $m_i$ of $y\in U_i^0$ satisfying both
\begin{equation}\label{sm-tests}
 2s_i\le d_y+n^{3/5},\qquad
 n\le d_W(y)+q(z)d_y+n^{3/5}.
\end{equation}
Indeed, use successively the bounds
$(1-z)n+o(n^{3/5})$ and $d_W(y)$ for the row degree of $y$.

We have
\begin{equation}\label{sm-failure}
 \frac N{N_*}\sum_{s_i\ge Q}\mathbb E m_i\le \mathcal E+o(n).
\end{equation}
Only $y$ with $d_y\ge Q$ can occur, so there are $O(n^{1/3})$
candidates. The first test of \eqref{sm-tests} holds on two end
intervals, each of weight at most $d_y/2+O(n^{3/5})$.
Each belongs to $U_i^0$ with probability
at most $1/2$, since the forced position is excluded.
Thus each candidate contributes at most $d_y/2+O(n^{3/5})$.
Summing the degrees counts at most $O(n^{2/3})$ edges twice,
and the errors sum to $O(n^{14/15})$. This proves \eqref{sm-failure}.

In \eqref{sm-failure} we may also take
\begin{equation}\label{sm-fine}
 \mathcal E:=\sum_{\substack{y\in R\\d_y\ge Q}}\frac{d_y^2}{4n}
  +\sum_{\substack{y\in V\\d_y\ge Q,\ d_T(y)\ge n/3}}\frac{d_y}{2}.
\end{equation}
Indeed for $y\in R$ the probability above is at most $z$.
Summing $z$ over the two end intervals with weight $N/N_*$
gives at most $(d_y+n^{3/5})^2/(4N)+O(1)
=d_y^2/(4n)+O(n^{3/5})$.
For $y\in V$ the second test of \eqref{sm-tests} requires
$d_T(y)\ge n/3$, as claimed.

\medskip
\noindent\emph{The total.}
By \eqref{sm-orders} and $k^++k^-=N+1$, for $s_i\ge Q$
\begin{align*}
 b^+-k^+-o^++b^--k^--o^-
 &\le n+s-N+|H_0|+m_i+(|O^+|-o^+)+(|O^-|-o^-).
\end{align*}
We bound the last two terms on average over the grid. A column
$y\in H_X$ can cost $2c\alpha_y$ only for $k^+>N/2$ and
$y\in O^+$, otherwise it costs zero. We need only consider (ii),
since in (i) we have $c=0$. A cost requires
\[
 d_X(y)\ge d_{B^+}(y)>L_y(k^+)
    \ge N/2+(1-2c)(k^+-N/2)-r.
\]
Thus $1/2\le p\le1/2+(d_X(y)/n-1/2)_+/(1-2c)$ up to an
error $O(n^{-2/5})$ at either end. The mean cost is at most
$\omega_y+O(n^{-2/5})$ by using both this interval and the
whole upper half of the grid, since $2c\alpha_y\le1$.
For columns in $H_A$ use $1-p$ in the same argument. These
errors sum to $o(1)$ as $h=O(g)$. 
With weight $N/N_*$ the exceptional events cost $o(1)$ in all
and the ranges $s_i<Q$ cost at most $O(Q^2)$ in (i)
and $O(Qg)$ in (ii), both $o(nD)$.
The unpaired terms of index $N_*$ cost $O(nN/N_*)=O(1)$.
Thus by \eqref{sm-step} and \eqref{sm-forced},
\begin{multline}\label{sm-summed}
 \sum_{W=X,A}\mathbb E(P_{N_*}(W)-P_0(W))
 \le n(s+n-N+\omega)\\
       +2nD\left(\int_0^1\rho(p)\,dp-\rho(1)\right)+\mathcal E+o(nD),
\end{multline}
using $N=n+O(D)+o(n^{1/3})$.

At $i=0$ we have $K_0=0$ and $U_{v,0}=0$, so the penalty
cancels all possible missing pairs. Also $b_0(W)<t+h$.
Otherwise, since $U_{v,0}=0$, removal gives
$f_{B_0(W)}(v)-x_v^*>b_0(W)-1$. Thus we can put $t+h$
rows of $B_0(W)$ with all of $U'$. The columns are good by $t+h=o(\eta n)$,
leaving $2n$ vertices, a contradiction. Thus
$P_0(W)\le O(D)(t+h)=o(nD)$ in (i) and $P_0(W)\le O(g^2)=o(n)$
in (ii).
At $i=N_*$ take the whole sets $X$ and $A$ in the two maxima.
Their quadratic penalties are $o(nD)$, $\Xi_{N_*}=0$ and the
last penalties cost at most $\sum_{W=X,A}e_G(W,H_W)$.
Now \eqref{sm-summed} gives \eqref{sm-main}.
\end{proof}

\section{A partition into blocks}\label{block-section}

We give the reduction to three classes in a form which will be
used on both scales. A block can exceed $n$ in order. We keep
track of this excess since a larger block lets us set aside more
vertices when we apply the stopping estimate to two other blocks.

Use the original partition $T,U$ of \eqref{cost}. Choose a set
$B\subseteq T$ of $b$ rows and a set $R\subseteq U$ of columns
such that
\begin{equation}\label{block-class}
 B\cup(U\setminus R)\text{ is good}.
\end{equation}
We allow $B=R=\varnothing$. Suppose $b+t+|R|=o(n)$.
For $i=1,\ldots,m-1$ choose a smallest maximiser $D_i$ of
$n|D|-e(G[D])$ over all subsets of the remaining vertices of
$(T\setminus B)\cup R$,
and remove it. Take the rest as $D_m$. Put
\begin{align}
 C_i&:=D_i\cap T,\quad R_i:=D_i\cap R,\quad
 \ell_i:=|D_i|-n\ (i<m),\quad\ell_m:=0,\notag\\
 j_i&:=\ell_i-|R_i|,\quad S:=\sum_i j_i,\quad
 a_i:=\frac1n\big(e(F[C_i])-E(C_i)+e_G(C_i,R\setminus R_i)\big).
 \label{block-par}
\end{align}
Here $e_G$ between disjoint sets is defined as for $e_F$.
We distinguish block indices $i,j$ from row indices $v,w$
in subscripts. The set $R$ in this section denotes columns
put into the blocks and is distinct from the earlier notation
for the reference set used in sampling.

\begin{lemma}\label{sm-blocks}
Each $D_i$ with $i<m$ is good and $\ell_i\ge0$. Also
\begin{equation}\label{mc-S}
 |D_m|=n+t-b-S,\qquad S\le s-b .
\end{equation}
For $i\ne j$ put
\[
 s_{ij}:=s-S+j_i+j_j,\qquad t_{ij}:=1+s_{ij}.
\]
Write $\operatorname{av}$ for the average over $i<j$, or over
ordered pairs $i\ne j$. We have
\begin{multline}\label{mc-cross}
 \operatorname{av}(a_i+a_j-s_{ij})\ge s-S+
 \frac2m\left(s+\frac{L-e(G)+e(G[U])}n+\sum_{i=2}^m(i-1)\ell_i\right)\\
 -O\left(\frac{(b+t+|R|)^2+\sum_{v\in B}f_T(v)}n\right).
\end{multline}
\end{lemma}

\begin{proof}
For $i<m$ deleting a vertex shows that $D_i$ is good.
By \eqref{block-class} the remaining vertices at each step must
number at least $n+1$, or we have an avoiding partition.
Adding a later vertex shows that it has at least $n$ neighbours
in $D_i$. Hence $\ell_i\ge0$, and \eqref{mc-S} follows by counting.
In particular $\sum_i\ell_i\le s-b+|R|$ and
$|C_i|=n+O(b+t+|R|)$.

For $i<j$ the addition test gives
\[
 e_F(C_i,C_j)\le j_i|C_j|+e_G(R_i,C_j),\qquad
 e_G(C_i,R_j)\ge(n-|R_i|)|R_j|.
\]
Summing in \eqref{block-par}, the term $e_G(R_i,C_j)$ is
cancelled and we obtain
\begin{align*}
 \sum_i a_i
 &\ge\frac{M-E}n-\sum_i(m-i)j_i+\sum_i(i-1)|R_i|
    -O\left(\frac{(b+t+|R|)^2+\sum_{v\in B}f_T(v)}n\right).
\end{align*}
Now apply \eqref{cost} and
$\operatorname{av}(a_i+a_j-s_{ij})=2\sum_i a_i/m-s+(1-2/m)S$
to obtain \eqref{mc-cross}.
\end{proof}

\subsection{Two blocks at a time}

For each pair $i,j$ set aside the $D_l$ with $l\notin\{i,j\}$
as good sets. If these include $D_m$, first reduce it to $n$
vertices keeping $R_m$, returning the $t-b-S$ removed rows
to the available pool. Let $A:=C_j$ and let $X$ consist of
$C_i$, $B$ and the returned rows. The remaining graph has
\begin{equation}\label{mc-rows}
 U_{ij}:=(U\setminus R)\cup R_i\cup R_j,\qquad
 |X|+|A|=2n+t_{ij}
\end{equation}
as its set of columns and number of rows. It has no partition
into three good sets, whence $t_{ij}\ge1$ as $U_{ij}$ is good.

We sample positions in disjoint sets $\mathcal L,\mathcal V$
of $U\setminus R$, of which the first has order $N$. Put
\[
 P:=U\setminus(R\cup\mathcal L\cup\mathcal V),\qquad
 z:=b+t+|R|+|P|+|N-n|.
\]
We assign the columns of $R_i,R_j$ to the parts containing
$C_i,C_j$, respectively. Partition $P$ as
$P_i\mathbin{\dot\cup}P_j\mathbin{\dot\cup}P_\circ$ for this pair,
assigning $P_i,P_j$ similarly and holding back $P_\circ$. Let
$\omega_{ij}$ be \eqref{sm-cap} with the original $U$, using
$C_i,C_j$ as the two sets of rows, $R_i\cup P_i,R_j\cup P_j$
as their prescribed columns, and $P_\circ$ as $H_0$.
All the quantities of the sampling in Section~\ref{sec:stop} use
$\mathcal L,\mathcal V$ in place of $R,V$ there, including the
stopping values $Z_{v,N_*}$ and $\mathcal E$.
Allow $\rho$ to depend on the pair.

\begin{lemma}\label{block-stop}
Suppose $d_U(y)\le(1-\eta)n$ on $\mathcal L\cup\mathcal V$ and
\eqref{start} holds. Use the sampling parameters $D,c,\xi,\rho,\eta,Q$ of either setting
of Lemma~\ref{sm-stop}
with the following hypotheses on the orders and rows.
\begin{enumerate}
\item[(i)] $z=O(D)$, $B=\varnothing$, and $x_v=O(D)$
outside at most $n/2$ rows.
\item[(ii)] $z=O(g)$ for some $1\le g=o(n^{1/3})$ and
\eqref{sm-small} holds for the row
inequality on $T$. Also
\[
 E+e(G[U])+\sum_{v\in T}|\mathcal L\setminus R_v|=O(n),\qquad
 \sum_{v\in B}\big(f_T(v)+x_v+|\mathcal L\setminus R_v|\big)=o(n).
\]
\end{enumerate}
Then
\begin{multline}\label{block-bound}
 a_i+a_j-s_{ij}+N-n-\omega_{ij}
  +\frac{e_G(C_i,P\setminus P_i)+e_G(C_j,P\setminus P_j)}n\\
 \le\frac Dn\sum_{v\in C_i\cup C_j}\mathbb E Z_{v,N_*}
            +2D\int_0^1\rho(p)\,dp+\frac{\mathcal E}n+o(D) .
\end{multline}
In (ii) we may again use \eqref{sm-fine}, with
$U'=\mathcal L\cup\mathcal V$ and the original $T$.
\end{lemma}

\begin{proof}
Choose the returned rows with $x_v=o(n)$ in (i), and
$x_v+|\mathcal L\setminus R_v|=O(1)$ in (ii). There are enough
choices as $|C_m|=n+o(n)$, by \eqref{start} in (i) and the
bounds on the sums in (ii).
Apply Lemma~\ref{sm-stop} to \eqref{mc-rows}. The excess of
each row has decreased by at most $|R|$, so the hypotheses on
the row degrees hold in both settings. In (i) there are still
at least $3n/2$ rows with excess $O(D)$. Restricting the rows
does not change $f_D(v)$ for any subset $D$ of the remaining
rows. All bounds on the orders hold since they change by $O(z)$.

In the lemma we have $H_X=R_i\cup P_i$, $H_A=R_j\cup P_j$,
$H_0=P_\circ$ and, by \eqref{sm-costs},
$x_v^*=x_v-d_{R\cup P}(v)$. In particular the
combined charge of a row in $C_i$ equals
\[
 x_v^*+d_{H_X}(v)=x_v-d_{R\setminus R_i}(v)-d_{P\setminus P_i}(v),
\]
and similarly in $C_j$. On extra rows of $X$ the combined
charge is at most $x_v$, and ignoring the edges of $F$ meeting
them can only weaken the bound. Their stopping values together
cost $o(nD)$ after multiplication by $D$, by \eqref{sm-size}
in (i) and the bound following it in (ii). Finally $\omega$ in
\eqref{sm-cap} is at most $\omega_{ij}+O(z^2/n)$ by $U_{ij}\subseteq U$
and $|X\setminus C_i|=O(z)$, since $c$ is fixed. Here $z^2/n=o(D)$.
In using \eqref{sm-fine}, allowing the original $T$ in place of
$X\cup A$ can only increase the bound.
Thus \eqref{sm-main} divided by $n$ gives \eqref{block-bound}.
\end{proof}

\subsection{An example with four colours}\label{four-example}

Here is a special case of the argument, illustrating both
the comparison of two maxima and the use of the third block.
Suppose that $k=4$, $t=O(1)$ and $e(G)\le L+\varepsilon_0 n$.
Suppose also that $U$ is independent and all rows have the same
$n$ neighbours in $U$. We show directly that $G$ contains $S_4(n)$.
We may discard any isolated vertices in $U$.

Take $B=R=\varnothing$ in Lemma~\ref{sm-blocks}. For each pair
of blocks take the pools $X,A$ described in \eqref{mc-rows}.
Thus
\[
 |X|,|A|=n+O(1),\qquad |X|+|A|=2n+t_{ij},\qquad 1\le t_{ij}=O(1).
\]
For $W=X,A$ and $0\le r\le n$, put
\[
 P_W(r):=\max_{Z\subseteq W}
       \left(e(F[Z])-\binom{|Z|-r}{2}\right)
\]
and take a smallest maximiser $Z_W(r)$, of order $b_W(r)$.
By deletion each of its rows misses at least $b_W(r)-r$
other rows there, as in the proof of Lemma~\ref{sm-stop}.
Thus these rows can be put with any $n-r$ columns, provided
$b_W(r)<n$ or $r=n$. Moreover, by evaluating $P_W(r-1)$
at $Z_W(r)$ we get
\begin{equation}\label{simple-step}
 P_W(r)-P_W(r-1)\le b_W(r)-r\qquad(1\le r\le n).
\end{equation}

Write $t':=t_{ij}$. For $1\le r<n-t'$ we have $b_W(r)<r+t'$.
Indeed, otherwise put $r+t'$ rows of $Z_W(r)$ with $n-r$
columns and $n-r$ other rows with the remaining $r$ columns.
These sets are good and leave just $n$ vertices. It follows
that $b_W(r)-r\le O(1)$ for every $r$, by using $|W|=n+O(1)$
in the last $t'+1$ positions.

Pair $r$ on $X$ with $r':=n+1-r$ on $A$. Unless $r$ or $r'$
is at least $n-t'$, both maximisers have order less than $n$.
Put them with disjoint sets of $n-r$ and $n-r'$ columns.
One column is unused. Since we cannot complete the partition,
there must be at least $n+1$ unused vertices. Therefore
\[
 b_X(r)+b_A(r')\le n+t',
 \qquad (b_X(r)-r)+(b_A(r')-r')\le s_{ij}.
\]
Summing \eqref{simple-step} over these pairs and bounding the
$O(1)$ exceptional summands from above by $O(1)$ gives
\[
 e(F[C_i])+e(F[C_j])\le P_X(n)+P_A(n)+O(1)
                   \le ns_{ij}+O(1).
\]
Here $P_W(0)=0$ and we evaluated $P_W(n)$ at $W$.

Now $a_i=e(F[C_i])/n$ in \eqref{block-par}. Average over the
three pairs and apply \eqref{mc-cross} to get
\[
 o(1)\ge s-S+\tfrac23(s-\varepsilon_0+\ell_2).
\]
Since $S\le s$, this forces $s=0$. Hence $|T|=3n+1$. If
$F$ has an edge, put its endpoints with $n-1$ columns and
partition the remaining $3n$ vertices into three $n$-sets.
This is an avoiding partition for $n\ge3$. Thus $T$ is a clique,
as required.

In the general case $P_W(r)$ needs row costs. The comparison
of consecutive maxima becomes \eqref{sm-step}, and the extra
column in the pairing is the forced position in \eqref{sm-forced}.
The averaging over the three pairs is unchanged.

\section{Concentration of neighbourhoods}\label{sec:concentrate}

We return to the proof of Theorem~\ref{D-bounded}, assuming
$D/D_0\to\infty$ in \eqref{endpoint-scale}.

\subsection{Preparing the pairs}

Take $Q$ to be the geometric mean of $D+\log n$ and $\sqrt{nD}$,
so $Q=o(\sqrt{nD})$. Let $\eta=\eta_n\to0$ sufficiently slowly
that \eqref{sm-condition} holds and
\begin{equation}\label{sm-scale}
 1/D=o(\eta),\qquad D+\sqrt{n\log n}=o(\eta n).
\end{equation}
Put
\[
 H:=\{u\in U:d_U(u)>(1-\eta)n\},\quad h:=|H|,
 \quad U':=U\setminus H .
\]
Then $h=O(D)$ and $(1-\eta)nh\le e(G[U])+\binom h2$, whence
\begin{equation}\label{sm-heavy}
 h\le e(G[U])/n+o(D).
\end{equation}
Remove the elements of $H$ from the $n$-set in
\eqref{endpoint-scale} to obtain $\mathcal L$ of order $N=n+O(D)$.
Put $\mathcal V:=U'\setminus\mathcal L$, $S_v:=N_G(v)\cap U'$
and $x_v^*:=|S_v|-n=x_v-d_H(v)$. For $v\in T$ put
\begin{equation}\label{direct-row}
 a_v:=(a_{vu})_{u\in U'}:={\bf1}_{S_v}-{\bf1}_{\mathcal L},\qquad
 m_v:=\|a_v\|^2=|\mathcal L\triangle S_v|.
\end{equation}
The subscript $v$ here denotes a vertex, as opposed to a block index
in Lemma~\ref{sm-blocks}. The estimate \eqref{sm-tail} holds with
$m_v$ in place of the quantity under the root, since removing $H$
can only decrease each difference.

Use Section~\ref{block-section} with $B=\varnothing$ and
\[
 (R,P):=\begin{cases}
 (H,\varnothing)&\text{if }m\ge3,\\
 (\varnothing,H)&\text{if }m=2.
 \end{cases}
\]
For $m\ge3$ this allows the exceptional columns to contribute to
the sizes of the blocks which we set aside. When $m=2$ we have
no such blocks and assign all of $P$ to $C_1$.
For $i<j$ put
\begin{align}
 H_{ij}&:=R_i\cup R_j\cup P,\qquad
 \widehat t_{ij}:=t_{ij}+|H_{ij}|=1+s-S+\ell_i+\ell_j+|P|,
 \label{pair-def}\\
 P_{ij}&:=\{v\in C_i\cup C_j:\widehat t_{ij}+x_v^*>0\},\qquad
 z_{v,ij}:=(\widehat t_{ij}+x_v^*)/D .\label{pair-rows}
\end{align}
Fewer than $\widehat t_{ij}$ of the remaining rows can satisfy
$\widehat t_{ij}+x_v^*\le0$. For otherwise put $\widehat t_{ij}$
such rows with $U'$. Their degrees in this class are at most
$\widehat t_{ij}-1+n+x_v^*\le n-1$, while the columns have
degrees at most $(1-\eta)n+\widehat t_{ij}<n$ by
\eqref{sm-scale}. This leaves $2n$ vertices including $H_{ij}$.
Consequently $|P_{ij}|=2n+O(D)$, and each original row belongs
to some $P_{ij}$ with at most $O(D)$ exceptions.

\subsection{Application of the stopping estimate}

Apply Lemma~\ref{block-stop} in setting (i) with any deterministic
vector $\xi$ on $U'$ with $\|\xi\|=O(D)$. For functions $\rho_{ij}$
as in Section~\ref{sec:stop}, possibly different for each pair, use
$\rho_{ij}(p)+(\widehat t_{ij}+N-n)p/D$ in place of $\rho(p)$.
For $v\in P_{ij}$ the reward in \eqref{sm-snell} now takes
the form
\begin{equation}\label{sm-reward}
 -W_{v,l}+\Xi_l-pz_{v,ij}-\rho_{ij}(p),\qquad
 W_{v,l}:=\frac{d_{Y_l}(v)-K_l-p(|S_v|-N)}D ,
\end{equation}
where $l$ denotes the time index and $p=p_l$.
Write $Z_{v,ij}$ for the corresponding $Z_{v,N_*}$.
As $c=0$ and no column is held back permanently, $\omega_{ij}=0$.
Put $b_{ij}:=e_G(C_j,P)$, so $b_{ij}=0$ unless $m=2$.
By \eqref{block-bound} we have
\begin{multline}\label{sm-pair}
 a_i+a_j-s_{ij}+b_{ij}/n-\widehat t_{ij}\\
 \le \frac Dn\sum_{v\in P_{ij}}Z_{v,ij}
       +2D\int_0^1\rho_{ij}(p)\,dp+o(D).
\end{multline}
Indeed the integral of the added linear function contributes
$\widehat t_{ij}+N-n$ on the right, and the discarded $O(D)$
rows have stopping values $O(1+\sqrt n/D)$ by \eqref{sm-size},
as $-h\le x_v^*\le-\widehat t_{ij}$ on them.

For numbers $u_{ij}$ put
$\mathcal S(u):=(m-1)^{-1}\sum_{1\le i<j\le m}u_{ij}$,
so $\mathcal S(1)=m/2$. By \eqref{pair-def},
$\mathcal S(\widehat t_{ij})=m(1+s-S)/2+S+h$.
Indeed $\sum_i\ell_i=S+|R|$ and $m|P|/2=|P|$. Summing
\eqref{sm-pair} with this normalisation and using
\eqref{mc-cross}, we obtain
\begin{align}
 \Lambda&:=\frac{L-e(G)+e(G[U])+\mathcal S(b_{ij})-nh
          +n(s-S)+n\sum_{i=1}^{m-1}(i-1)\ell_i}{nD},
          \label{pair-lambda}\\
 -o(1)&\le\Lambda\le
 \mathcal S\left(\frac1n\sum_{v\in P_{ij}}Z_{v,ij}
       +2\int_0^1\rho_{ij}(p)\,dp\right)+o(1).
       \label{sm-app}
\end{align}
Indeed the term $m(s-S)/2$ from \eqref{mc-cross} cancels
the corresponding part of $\mathcal S(\widehat t_{ij})$,
leaving $s-S-h-m/2$ in place of $s-S-h$ before division by $D$.
The term $-m/(2D)$ is $o(1)$.
For the lower bound note that $e(G[U])-nh\ge-o(nD)$
by \eqref{sm-heavy}, $s\ge S$ and $L-e(G)\ge-nD_0=-o(nD)$.

Fix $\beta>0$. Put
$\pi_{ij}:=|\{v\in P_{ij}:z_{v,ij}\ge\beta\}|/|P_{ij}|$
and take $\rho_{ij}(p):=-\beta\min(p,\pi_{ij})$.
By \eqref{direct-row} we have
$D(W_{v,l}-\Xi_l)=\sum_{u\in U'}(a_{vu}-\xi_u)(I_{u,l}-p)$.
Since $z_{v,ij}>0$, by \eqref{sm-reward} and \eqref{sm-linear}
\[
 Z_{v,ij}\le O(\|a_v-\xi\|/D)
              +\beta\pi_{ij}{\bf1}_{z_{v,ij}<\beta}
\]
with absolute implied constant. For each pair we have
$2\int_0^1\rho_{ij}(p)\,dp=-2\beta\pi_{ij}+\beta\pi_{ij}^2$
and $|P_{ij}|/n=2+o(1)$. Thus \eqref{sm-app} gives
\begin{equation}\label{sm-tight}
 \Lambda+\beta\mathcal S(\pi_{ij}^2)\le
 \frac{O(1)}{nD}\sum_{v\in T}\|a_v-\xi\|+o(1).
\end{equation}
For $\xi=0$ the right side is bounded independently of $\beta$
as $n\to\infty$ by \eqref{sm-tail}. Thus for each fixed
$\varepsilon>0$, all but $\varepsilon n$ rows have
$x_v=O_\varepsilon(D)$, since $Dz_{v,ij}\ge x_v-h$ and all
but $O(D)$ original rows belong to at least one $P_{ij}$.

\subsection{Perturbing the probabilities}

Take any sequence of vectors $c$ with $\max|c_u|\le1$. We claim
that $u_v:=D^{-2}\langle a_v,c\rangle$ differs from its median
on $T$ by $o(1)$ on all but $o(n)$ rows. Indeed, by
\eqref{sm-tail} and \eqref{sm-tight}, for every $\varepsilon>0$
\[
 x_v=O_\varepsilon(D),\qquad m_v=O_\varepsilon(D^2)
 \quad\text{outside $\varepsilon n$ rows}.
\]
Thus the median $u$ is bounded as $\sum_u|a_{vu}|=m_v$.
If the claim fails, after passing to a subsequence and possibly
negating $c$, at least $4\varepsilon n$ rows have
$u_v>u+\varepsilon$ for some $\varepsilon>0$. Let $W_+$ be the set
of such rows and $W_-:=\{v:u_v\le u\}$, omitting from both the
$\varepsilon n$ exceptional rows above. Thus $|W_+|\ge3\varepsilon n$
and $|W_-|\ge(1-\varepsilon)n$.

Put $p:=2\varepsilon$, taking $\varepsilon<1/8$.
Choose $B\to\infty$ so slowly that $B/D=o(\eta)$ and
$BD=o(\eta n)$, possible by \eqref{sm-scale}. Include each
$w\in U'$ independently in $Y$ with probability $p+Bc_w/D$ and put
$s_0:=|Y\cap\mathcal L|-pN$. With probability tending to one,
\[
 |s_0|=o(\eta n),\quad
 \Delta(G[Y])\le p(1-\eta)n+o(\eta n),\quad
 \Delta(G[U'\setminus Y])\le (1-p)(1-\eta)n+o(\eta n)
\]
by \eqref{bin}, using that $G[U']$ has $O(n^2)$ nonisolated
vertices. For $v\in W_+\cup W_-$ the variable
$d_Y(v)-p|S_v|-s_0$ has mean $BDu_v$ and variance at most
$m_v=O_\varepsilon(D^2)$. Thus by Chebyshev and Markov
we may require
$d_Y(v)=pn+s_0+BDu_v+o(BD)$ on all but $o(n)$ such rows.
Take $j:=\lfloor pn+s_0+BD(u+\varepsilon/2)\rfloor$
of these rows of $W_+$ with $U'\setminus Y$ and
$n+t+h-j$ of $W_-$ with $Y$.
Each row has degree at most $n-\varepsilon BD/2+o(BD)$
in its class since $|S_v|=n+O_\varepsilon(D)$.
The same degree test holds for columns by the displayed bounds,
and exactly $(m-1)n$ vertices are left. These can be
partitioned into $m-1$ good sets, a contradiction.

Taking $c$ to be $-1$ on $\mathcal L$ and $1$ elsewhere gives
$\langle a_v,c\rangle=m_v$. Hence we may omit $o(n)$ rows
and pass to a subsequence with $m_v/D^2$ converging uniformly
to a finite constant on the remaining set $T_1$. Put $a'$
equal to the mean of $a_v$ on $T_1$. Since all the projections
are now uniformly bounded after scaling, the median can be
replaced by the mean, so
\begin{equation}\label{direct-cut}
 \sup_{\max|c_u|\le1}
 \frac1{nD^2}\sum_{v\in T_1}|\langle a_v-a',c\rangle|=o(1).
\end{equation}
Otherwise choose a witnessing sequence of vectors.
Taking $c=a'$ in \eqref{direct-cut} gives concentration of
$\langle a_v,a'\rangle/D^2$ around $\|a'\|^2/D^2$, which we
may suppose convergent. Taking $c=(a_w-a')/2$ and summing
over $w\in T_1$ gives
\[
 \sum_{v,w\in T_1}|\langle a_v-a',a_w-a'\rangle|=o(n^2D^2),
\]
since all these test vectors have coordinates in $[-1,1]$.
In particular the summands are $o(D^2)$ with at most $o(n^2)$
exceptions. Put $\sigma^2$ equal to the difference between the
limits of $m_v/D^2$ on $T_1$ and $\|a'\|^2/D^2$. This is
nonnegative by taking averages. Also $x_v>n$ on at most
$E/n=o(n)$ rows by \eqref{start}.
Thus, discarding $o(n)$ further rows, we obtain $T_0$ with
$x_v\le n$ throughout, such that for the mean $\bar a$ on
$T_0$ and $\sigma\ge0$ as above we have
\begin{align}
 \|a_v-\bar a\|^2&=(\sigma^2+o(1))D^2\qquad(v\in T_0),
                                        \label{direct-diag}\\
 \langle a_v-\bar a,a_w-\bar a\rangle&=o(D^2)
 \quad\text{for all but $o(n^2)$ pairs in $T_0$}.\label{direct-offdiag}
\end{align}
Here changing the mean costs $o(D)$ in Euclidean norm since
$\|a_v\|=O(D)$ on $T_1$.

We have $\sigma>0$. Indeed, otherwise take $\xi:=\bar a$ in
\eqref{sm-tight}, noting $\|\bar a\|=O(D)$. Its right side is
$o(1)$ by \eqref{direct-diag} and \eqref{sm-tail}.
Hence $\Lambda=o(1)$. Applying \eqref{sm-tight} for
each fixed $\beta>0$ and diagonalising, we can shrink $T_0$
by $o(n)$ rows so that, for all $i<j$, each row
$v\in T_0\cap(C_i\cup C_j)$ belongs to $P_{ij}$ and has
$z_{v,ij}=o(1)$ uniformly, by \eqref{pair-rows}. Indeed for
fixed $\beta=1/j'$ the union of the exceptions over the
finitely many pairs has size $o(n)$. Take increasing $N_{j'}$
beyond which this size is at most $n/j'$, using $1/j'$ on
$N_{j'}\le n<N_{j'+1}$. We need no uniformity of the error in
\eqref{sm-tight} with respect to $\beta$. All terms
in the numerator of \eqref{pair-lambda}, grouping
$e(G[U])-nh$ together, are nonnegative up to $o(nD)$.
Consequently
\begin{equation}\label{sm-zero}
 \begin{split}
 L-e(G)&=o(nD),\qquad e(G[U])=nh+o(nD),
      \qquad \mathcal S(b_{ij})=o(nD),\\
 s-S&=o(D),\qquad \ell_i=o(D)\quad(2\le i\le m).
 \end{split}
\end{equation}

For $m\ge3$ pick any $v\in T_0\cap C_2$. By
\eqref{pair-def} and \eqref{pair-rows},
$z_{v,12}-z_{v,23}=(\ell_1-\ell_3)/D=o(1)$, so $\ell_1=o(D)$
as well. Thus $t+h=t-S+\sum_i\ell_i=o(D)$ by \eqref{sm-zero}.
For $m=2$, on each $v\in T_0\cap C_2$ we have
$t+h\le Dz_{v,12}+d_H(v)$ by \eqref{pair-rows}.
Summing over these $(1+o(1))n$ rows and using
$e_G(C_2,H)=b_{12}=o(nD)$ by \eqref{sm-zero} gives
$t+h=o(D)$ also here.

It follows that $x_v\le Dz_{v,ij}+h=o(D)$ on $T_0$, where
we take a pair with $v\in P_{ij}$. By \eqref{sm-zero},
$e(G[U])=nh+o(nD)=o(nD)$. Also for all $v,w\in T_0$
we have by \eqref{direct-diag}
\[
 |R_v\triangle R_w|\le h+\|a_v-a_w\|^2=o(D^2).
\]
Trim one $R_w$ to order $n$ and take any $|T|-\lfloor n/2\rfloor$
rows of $T_0$. These choices in \eqref{endpoint-scale}
give $D\le o(D)$, a contradiction.

\section{The limiting comparison}\label{end:linear}
\subsection{An interval of normal scores}

Fix any pair $\alpha<\beta$. We work in the remaining graph of \eqref{mc-rows}, writing
$P:=P_{\alpha\beta}$, $\widehat t:=\widehat t_{\alpha\beta}$
and $z_v:=z_{v,\alpha\beta}$ for $v\in P$.
Write $\phi,\Phi$ for the standard normal density and distribution
function. We claim that
\begin{equation}\label{sm-width}
 \frac1n\sum_{v\in P}\big(1-\Phi(z_v/\sigma)\big)\le1/2+o(1).
\end{equation}
For this test include every column of $U'$ independently in
$Y$ with probability $1/2$, and write
\[
 V_v:=\frac1D\sum_{u\in U'}(a_{vu}-\bar a_u)
                      ({\bf1}_{u\in Y}-1/2)\qquad(v\in T_0).
\]
The variance of $V_v$ tends to $\sigma^2/4$ by
\eqref{direct-diag}, and for every pair satisfying
\eqref{direct-offdiag} the limiting covariance is zero.

To see the normal approximation for one row or such a pair,
write the vector of scores as $\sum_u b_u X_u$, with
$X_u:=2{\bf1}_{u\in Y}-1$. Then $\max\|b_u\|=O(1/D)$ and
$\sum\|b_u\|^2=O(1)$. Replace $X_u$ one at a time by independent
standard normals. For a smooth test function with bounded
derivatives to order three, Taylor expansion to order two
shows that the expectation changes by $O(\|b_u\|^3)$ at each
step since the first two moments agree. The total error is
$o(1)$. For a pair, the resulting Gaussian vector has the same law as
$(aZ,bZ+cZ')$, where $Z,Z'$ are independent standard normals,
$a,c\ge0$, and $a^2,ab,b^2+c^2$ are the entries of the
covariance matrix in the order $11,12,22$. Thus $a,c\to\sigma/2$
and $b\to0$. The one-coordinate case uses just $aZ$.
To pass to an interval or a rectangle, bound its indicator
above and below by smooth functions differing only within a
fixed distance $\gamma$ of the boundary. For example, use a
product of smooth cut-offs in each coordinate, with the transition
on a segment of length $\gamma$. The Gaussian measure of these
strips tends to zero as $\gamma\to0$ since $\sigma>0$.
This proves convergence to one or two independent centred normals
of variance $\sigma^2/4$. The approximation on intervals is
uniform over the rows or pairs in question and the endpoints,
since otherwise pass to a contradicting sequence with endpoints
converging in the extended real line and use continuity of the
limiting distributions.

If \eqref{sm-width} fails, pass to a subsequence and choose
$\varepsilon>0$ so small that each of the disjoint conditions
\[
 V_v>z_v/2+\varepsilon,\qquad V_v<-z_v/2-\varepsilon
\]
holds on at least $(1/2+\varepsilon)n$ rows of $P\cap T_0$ with
probability tending to one. Indeed the expected counts are
$\sum_{v\in P}(1-\Phi((z_v+2\varepsilon)/\sigma))+o(n)$,
and their variances are $o(n^2)$ by summing over pairs.
We have $d_Y(v)=|S_v|/2+D V_v+C_0'$ where
\[
 C_0':=\sum_{u\in U'}({\bf1}_{u\in\mathcal L}+\bar a_u)
                       ({\bf1}_{u\in Y}-1/2)
\]
has variance $O(n+D^2)$. We may require $C_0'=o(\eta n)$ and
both internal column degrees into $Y$ and into $U'\setminus Y$
to be at most $(1-\eta)n/2+o(\eta n)$, by \eqref{sm-scale}
and \eqref{bin}. Take $b:=\lfloor(n+\widehat t)/2+C_0'\rfloor$
of the first rows with $U'\setminus Y$ and $n+\widehat t-b$ of
the second with $Y$. Since $Dz_v=\widehat t+x_v^*$, each selected row
has degree at most $n-\varepsilon D$ there and the columns
have degree below $n$. This leaves $n$ vertices, counting $H_{\alpha\beta}$,
a contradiction proving \eqref{sm-width}.

\subsection{An exponential bound}

Take $\xi:=\bar a$ in \eqref{sm-count} and use for every pair
the same function $\rho_{\alpha\beta}:=\rho$ in \eqref{sm-reward},
where we put
\[
 V_{v,i}:=W_{v,i}-\Xi_i,\qquad
 \rho(p):=\sigma\left(2p\log p+\frac14-\frac32p\right),
\]
with $\rho(0):=\sigma/4$. This function has bounded variation.
We claim that uniformly on $P\cap T_0$
\begin{equation}\label{sm-exp}
 Z_{v,\alpha\beta}\le 2\sigma\exp\left(-\frac38-\frac{z_v}{2\sigma}\right)+o(1).
\end{equation}
Fix $v\in P\cap T_0$, set $d:=(a_v-\bar a)/(2\sigma D)$ and put
\[
 T_i:=\prod_{u\in U'}\frac{1-d_u I_{u,i}/p_i}{1-d_u}
 \qquad(p_i\ge a)
\]
where $0<a<1/2$ is fixed. The factors are positive for large $n$
since $\max|d_u|=O(1/D)$, and $\|d\|^2=1/4+o(1)$ by
\eqref{direct-diag}. The products form a martingale for decreasing
$i$ by independent thinning, with starting value one.

Expanding the logarithms as $\sum|d_u|^3=o(1)$ gives
\[
 \log T_i=-\frac{V_{v,i}}{2\sigma p}
   -\frac12\sum_u d_u^2(I_{u,i}/p^2-1)+o(1).
\]
The last sum is at most $(1-p)/(4p)+o(1)$, with the maximum
positive error over $p\ge a$ tending to zero in expectation
by \eqref{sm-linear} applied to $(d_u^2)_u$.
More explicitly, the second order sum without the factor $-1/2$
is
\[
 (1/p-1)\|d\|^2+p^{-2}\sum_u d_u^2(I_{u,i}-p).
\]
The expectation of the maximum absolute value of the second
term is $O_a((\sum_u d_u^4)^{1/2})=o(1)$.
Using the tangent inequality $\log z\le e^{-3/8}z/p+\log p-5/8$
at $z=T_i e^{-z_v/(2\sigma)}$ gives
\[
 -V_{v,i}-p z_v-\rho(p)
 \le 2\sigma\exp\left(-\frac38-\frac{z_v}{2\sigma}\right)T_i+o(1)
\]
with the same convention on errors. Indeed the remaining terms
cancel since
$2\sigma p(\log p-5/8)+\sigma(1-p)/4=\rho(p)$.

On $0\le p<a$ the barrier $\rho$ is nonnegative when $a$ is
sufficiently small. By \eqref{sm-linear} the expected maximum
of $|V_{v,i}|$ here is $O(\sqrt a)$. For any stopping rule, we
may therefore bound the contribution at $p\ge a$ by stopping
the nonnegative product at the latest at $i=\lceil aN_*\rceil$.
Letting $a$ decrease to zero proves \eqref{sm-exp}.

\begin{proof}[Proof of Theorem~\ref{D-bounded}]
By \eqref{sm-tail} and \eqref{sm-size} the rows of $T\setminus T_0$
contribute $o(1)$ to the right of \eqref{sm-app}, since
$x_v^*\ge-h$ on these rows. Since $\int_0^1\rho(p)\,dp=-\sigma$,
substituting \eqref{sm-exp} in \eqref{sm-app} and using
$\mathcal S(1)=m/2$ gives
\begin{equation}\label{sm-lower}
 \liminf_n\frac{2}m\mathcal S\left(
       \frac1n\sum_{v\in P_{ij}}e^{-z_{v,ij}/(2\sigma)}\right)
 \ge e^{3/8}>\frac{1489}{1024},
\end{equation}
using the first four terms of the exponential series.
Also $2\phi(z)\le\sqrt{2/\pi}\,e^{1/8}e^{-z/2}$ by
completing the square. Integrating from zero to $z\ge0$ yields
\[
 1-e^{-z/2}\ge\sqrt{\pi/8}\,e^{-1/8}\big(2\Phi(z)-1\big).
\]
Thus \eqref{sm-width}, $|P|/n\to2$ and $\pi>25/8$ give
for each pair
\[
 \limsup_n\frac1n\sum_{v\in P}e^{-z_v/(2\sigma)}
 \le 2-\sqrt{\pi/8}\,e^{-1/8}
 <2-\frac58\cdot\frac78=\frac{1488}{1024},
\]
contradicting \eqref{sm-lower} on averaging over the finitely
many pairs. Thus $D=O(D_0)$ as required.
\end{proof}

\section{The neighbourhoods outside \texorpdfstring{$T$}{T}}\label{profile}
From now on, consider a sequence of counterexamples with $n\to\infty$.
Here $D_0$ in Theorem~\ref{D-bounded} is bounded.
By that theorem we may take $t$ fixed and assume the
limit $u:=\lim_{n\to\infty} e(G[U])/n$ exists. By passing to a
subsequence, we can choose $H\subseteq U$ of fixed order $h$ such that
every element of $H$ has degree $n-o(n)$ in $G[U]$ and every vertex
of $U':=U\setminus H$ has degree at most $(1-\eta)n$ in $G[U]$ for some
fixed $\eta>0$. Indeed, order the vertices of internal degree at least
$n/2$ and take limits of their normalised degrees, using
\eqref{linear-main}. Since the sum of their degrees counts
the edges within $H$ twice and there are at most $\binom h2$
such edges, we have
\begin{equation}\label{profile-U}
 u\ge h,\qquad e(G[U'])/n\longrightarrow u-h .
\end{equation} We put $S_v:=R_v\setminus H$ and
$x_v^*:=|S_v|-n=x_v-d_H(v)$ for $v\in T$.
The following observation will also be used in
Section~\ref{sec:prescribed}. Let $V$ be any subset of $U'$
and put $r_v:=|V\cap S_v|$. Fix $0<c<1$ and form $Y\subseteq V$
by independent sampling at rate $c$. Suppose that with probability
bounded away from zero at least $n$ rows miss $Y$ altogether.
Then for every $\epsilon>0$,
\begin{equation}\label{profile-rare}
 cr_v-x_v\le\epsilon r_v+O_\epsilon(1)
 \quad\text{on all but at most $s+h$ rows}.
\end{equation}
Otherwise, on a subsequence we could fix $b:=t+h$ rows with
$r_v\to\infty$ and $cr_v-x_v\ge\epsilon r_v$ for each of them.
With probability tending to one each has at least $x_v+b$
neighbours in $Y$ by \eqref{bin}. Put the $b$ rows with
$U'\setminus Y$ and the $n$ rows missing $Y$ with $Y$.
Both classes are good since each column of $U'$ has degree
at most $(1-\eta)n$ in $U'$, and the $(m-1)n$ remaining vertices,
including $H$, can be put in $m-1$ good classes, a contradiction.

\begin{lemma}\label{anchor-sum}
There is $R\subseteq U'$ of order $N=n+O(1)$ such that
\begin{equation}\label{anchor-weight}
 \sum_{v\in T}|S_v\triangle R|=O(n).
\end{equation}
\end{lemma}
\begin{proof}
Take $R$ from \eqref{anchor-large} and remove any elements of
$H$, keeping the notation $R$. For $V:=U'\setminus R$ we have
$r_v=O(1)$ on at least $3n/2$ rows. Thus for sufficiently
small fixed $c>0$ the expected number of these rows meeting $Y$
is less than $n/4$, so by Markov's inequality we can use
\eqref{profile-rare} with $\epsilon=c/2$. This gives
$r_v=O(1+x_v)$ outside $s+h$ rows, and on the exceptions
$r_v\le n+x_v$. Therefore $\sum_v r_v=O(n)$ and
\eqref{anchor-weight} follows from
$|S_v\triangle R|=2r_v+N-n-x_v^*$.
\end{proof}

\begin{lemma}\label{compact}
On passing to a subsequence one can write
$U'=L_0\mathbin{\dot\cup}J\mathbin{\dot\cup}V$ with
$|L_0|=n+o(n^{1/3})$ and $|J|=o(n^{1/3})$ such that every element of
$L_0$ is missed by $o(n)$ rows and every element of $V$ meets
$o(n)$ rows, uniformly. Put
\begin{equation}\label{profile-form}
 m_v:=|L_0\setminus S_v|,\qquad r_v:=|S_v\cap V|.
\end{equation}
We have $\sum_{v\in T}(m_v+r_v+x_v)=O(n)$ and
\begin{equation}\label{ap-tail-strong}
 \lim_{i\to\infty}\limsup_{n\to\infty}
 \frac1n\sum_{v\in T}(|m_v-r_v+x_v|-i)_+=0.
\end{equation}
The limiting frequencies of all triples $(m_v,r_v,x_v)$
exist and $m_v$ is bounded on triples of positive limiting frequency.
\end{lemma}
\begin{proof}
Use Lemma~\ref{anchor-sum} to obtain a set
$R_0\subseteq U'$ of order $n+\ell_0$ with $\ell_0$ constant on
a subsequence and
\begin{equation}\label{compact-start}
 \sum_{v\in T}(|S_v\triangle R_0|+x_v)=O(n).
\end{equation}

Order the columns $u\in U'$ by decreasing
$|\{v:u\in S_v\triangle R_0\}|$, and record these counts divided
by $n$. After passing to a subsequence each fixed position has a
limiting count $\gamma_i$ and fixed membership in $R_0$.
We have $\sum_i\gamma_i<\infty$ by \eqref{compact-start}. Choose
the first $k_n$ columns as a set $J$, where $k_n\to\infty$ so
slowly that $k_n=o(n^{1/3})$, all their memberships in $R_0$ have
stabilised and the sum of the absolute errors in their normalised counts
is $o(1)$. For example, choose increasing integers $N_j\ge j^6$
so that whenever $n\ge N_j$ the first $j$ memberships agree with
their limits and each of the first $j$ errors is at most $1/j^2$.
Take $k_n:=j$ for $N_j\le n<N_{j+1}$. Write
\[
 L_0:=R_0\setminus J,\qquad V:=U'\setminus(R_0\cup J),
 \qquad A_v:=J\cap S_v,\qquad d_v:=d_H(v).
\]
Put $m_v:=|L_0\setminus S_v|$ and $r_v:=|V\cap S_v|$.
Every column of $L_0$ is missed by $o(n)$ rows, and every column
of $V$ meets $o(n)$ rows, uniformly, by the ordering.

Take as type of a row the list $m_v,r_v,d_v,x_v$ and
the neighbours in $H$ (in some fixed labelling), together with
the indices of the set $A_v\triangle(J\cap R_0)$. Pass to a
subsequence with limiting masses of each type, normalising by
$n$. These masses sum to $m$. Indeed, the first four parameters
have bounded averages by \eqref{compact-start} and the mass involving indices above $i$ has limit
superior at most $\sum_{j>i}\gamma_j$. For any fixed bound on the
four integer parameters and on the indices, only finitely many
type labels are possible. Thus no mass escapes to infinity,
and a limiting triple of positive mass contains at least one
type of positive mass. When discussing the limit we work only with types
of positive mass. We may thus reuse a type name $v$ for any row
of that type. In particular $|A_v|-|J\cap R_0|$ and
$|A_v\setminus A_w|$ are well defined for fixed types and large
$n$, independently of $n$.

We claim that every positive type $v$ satisfies
\begin{equation}\label{compact-strong}
 \operatorname{mass}\{w:|A_v\setminus A_w|+r_v-x_v\le s\}\ge m-1 .
\end{equation}
Suppose not and take a finite family $Z$ of types in the
complementary set with total mass greater than one. Put
\[
 D:=\bigcup_{w\in Z}(A_v\setminus A_w),\qquad
 b:=|D|+r_v+d_v-x_v .
\]
Then $D$ has bounded size and $b\ge t+d_v$. Take $b$ rows of type
$v$ as $B$, and put $Y:=D\cup\bigcup_{u\in B}(S_u\cap V)$.
Write $H_v:=N_G(v)\cap H$, interpreting $v$ as any row of its
type. Put $B$ with $U\setminus(Y\cup H_v)$. Each row in this class has degree at
most $b-1+n+x_v-d_v-|D|-r_v=n-1$ and the vertices of $U'$ have
enough slack. The vertices of $H\setminus H_v$ miss $B$ altogether
and $U$ is good. Take $n+t+d_v-b$ rows of types in $Z$, outside $B$,
missing all the chosen columns of $V$ and including a positive
proportion of each type in $Z$. This is possible since $Y$ has
bounded order, each column of $V$ meets $o(n)$ rows and $Z$ has
mass greater than one. Put the chosen rows with $Y$.
Each such row of type $w$ has at most
\[
 |D\cap A_w|=|D|-|A_v\setminus A_w|\le b-t-d_v
\]
neighbours in $Y$, giving degree at most $n-1$. Each column in
$D$ misses a positive proportion of the chosen rows, by the
definition of $D$, and every other column in $Y$ misses all of
them. This leaves $(m-1)n$ vertices for the other $m-1$ parts, a contradiction proving
\eqref{compact-strong}. In particular,
\begin{equation}\label{ap-strong}
 r_v\le s+x_v .
\end{equation}

Take any finite family $Z$ of types of mass greater than one,
and put $R_*:=L_0\cup\bigcup_{w\in Z} A_w$. Then
$|R_*\triangle R_0|=O(1)$ and $\ell:=|R_*|-n$ is fixed.
Every type $v$ has some witness $w\in Z$ from
\eqref{compact-strong}, so
\[
 |N_G(v)\cap(U\setminus R_*)|
 \le |A_v\setminus A_w|+r_v+d_v\le s+h+x_v.
\]
Since $L_0\subseteq R_*$, this implies $m_v\le\ell+s+h$ on each
positive type. Moreover
\[
 m_v-r_v+x_v=\ell_0+d_v+|A_v|-|J\cap R_0|.
\]
The contribution of the first $i$ positions of $J$ to the last
difference is at most $i$ in absolute value. The sum over all rows of the absolute contributions of the later positions, divided by $n$, has limit superior at most $\sum_{j>i}\gamma_j$. Thus
\[
 \limsup_{n\to\infty}\frac1n\sum_{v\in T}
 (|m_v-r_v+x_v|-i-|\ell_0|-h)_+\le \sum_{j>i}\gamma_j .
\]
This proves \eqref{ap-tail-strong}.
\end{proof}

We denote by $K$ the largest value of $m_v$ on a triple of
positive limiting frequency. We continue to use the refined types
from the proof, with total mass $m$. We call a type of positive
limiting mass a positive type. Unless stated otherwise,
expectations $\mathbb E_v$ refer to the probability measure
obtained by dividing the masses by $m$.
Put
\begin{equation}\label{profile-D}
 \delta_v:=K-m_v,\qquad D_v:=\delta_v+r_v .
\end{equation}
These quantities are defined for all rows, and are nonnegative on
each positive type. At finite $n$ there can be rows with $m_v>K$.

\section{Small sets of rows}\label{sec:small}

\begin{proposition}\label{bounded}
There is a constant $c>0$ such that for any nonempty $B\subseteq T$
of order at most $cn$,
\begin{equation}\label{af-lowrow}
 \min_{v\in B}(f_B(v)-x_v)\le s+h .
\end{equation}
\end{proposition}
\begin{proof}
Otherwise, passing to a subsequence, there is a nonempty
$B\subseteq T$ of order $b=o(n)$ such that
$f_B(v)\ge t+h+x_v$ for every $v\in B$. Take $R$ from
\eqref{anchor-large}. Choose random subsets
$I\subseteq R\setminus H$ and $Y\subseteq U'\setminus R$ by
sampling each position independently at rate $\rho/4$ and $\rho$,
respectively. For sufficiently small fixed $\rho>0$, with probability
at least $1/2$ at least $n$ rows outside $B$ miss $Y$ altogether,
by Markov's inequality and \eqref{anchor-large}. Also
$|I|\ge\rho n/8$ with probability tending to one.

For $v\in B$ write $a_v:=|(R\setminus H)\setminus R_v|$. There
are at least $a_v-h$ neighbours of $v$ in $U'\setminus R$.
Therefore
\[
 \mathbb E\big(|I\setminus R_v|-d_Y(v)\big)_+
 \le\mathbb E 2^{|I\setminus R_v|-d_Y(v)}
 \le(1+\rho/4)^{a_v}(1-\rho/2)^{a_v-h}=O(1).
\]
Thus we can satisfy the previous conditions with the sum of
these positive parts over $B$ being $o(n)$. Delete from $I$
non-neighbours of rows with positive deficit until there is
no such row. Each deletion decreases the sum.
Reduce $I$ further to size $b-t-h$, which is nonnegative by
the degree condition on $B$.

Put $B$ with $U'\setminus(I\cup Y)$. For every $v\in B$,
$d_{I\cup Y}(v)\ge|I|$ and hence its degree in this class is at most
\[
 b-1-f_B(v)+n+x_v-|I|\le n-1.
\]
The columns have degree at most $(1-\eta)n+b<n$.
Put $Y$ with $n$ rows outside $B$ missing $Y$. This class is good
since $U$ is good. There are exactly $(m-1)n$ vertices left, including
$H$ and $I$, which can be split into $m-1$ good sets. This contradiction proves \eqref{af-lowrow}.
\end{proof}

For $|B|>cn$ we have $\min_{v\in B}(f_B(v)-x_v)\le O(1)$
by averaging, since $e(F)=O(n)$ and $x_v\ge0$.
Together with \eqref{af-lowrow} this gives \eqref{sm-small}.

\section{An interval of scores}\label{sect:interval}

Use the limiting types of Lemma~\ref{compact}, including adjacencies
to each member of $H$. Write $B_{i,p}$ for a binomial variable
with parameters $i,p$, with a prime for an independent copy. Put
\[
 M_v:=B_{m_v,p}-B'_{r_v,p},\qquad w_v:=s+x_v .
\]
Our interval will have length $w_v$. We will also use the argument
after setting aside some good classes, when different lengths may
be convenient.

Suppose that the remaining graph has rows $T^*\subseteq T$,
columns $U^*\subseteq U$, and no partition into $d+1$ good sets.
Here $|T^*|=dn+t^*$ with $d\ge2$ fixed and $1\le t^*=o(n)$.
Assume the limiting type masses on $T^*$ exist, normalised by
$n$. They sum to $d$ by tightness on $T$. Write $\int^*$ for
summation with these masses. Take $\mathcal L\subseteq L_0\cap U^*$
and $\mathcal V\subseteq V\cap U^*$ with
$|\mathcal L|=n+o(n)$ and $|U^*\setminus(\mathcal L\cup\mathcal V)|=o(n)$.
Choose a nonnegative integer $w_v$ for each type of positive
mass in $T^*$ such that
\begin{equation}\label{short-hyp}
 |\mathcal L\setminus R_v|=m_v,\qquad
 |\mathcal V\cap R_v|=r_v,\qquad
 t^*-1+d_{U^*}(v)-n\le w_v
\end{equation}
on all but $o(n)$ rows of that type. In the original graph these
assumptions hold with $d=m$, $\mathcal L=L_0$, $\mathcal V=V$
and $w_v=s+x_v$.

For an integer $j$ define
\begin{align}
 A_j(p)&:=\int^*\Pr(M_v\ge j),\qquad
 B_j(p):=\int^*\Pr(M_v+w_v<j),\label{ap-A-B}\\
 I_j(p)&:=\int^*\Pr(j-w_v\le M_v<j)=d-A_j(p)-B_j(p).
 \label{ap-short}
\end{align}
These functions are continuous by dominated convergence.

\begin{lemma}\label{ap-short-lem}
If $0<p<1$ and $A_j(p)>1-p$, then $B_j(p)\le p$.
In particular, at every boundary point $p_0\in(0,1)$ of
$\{p:A_j(p)>1-p\}$ we have $I_j(p_0)\ge d-1$.
\end{lemma}

\begin{proof}
Suppose both $A_j(p)>1-p$ and $B_j(p)>p$ in \eqref{ap-A-B}. Retain finite
lists of types witnessing these strict bounds, keeping in each
list only types with positive contribution.
Pass to a subsequence so that the labels of $H^*:=H\cap U^*$
are fixed. Let $H_0$ consist of those members of $H^*$ adjacent
to all types on the second list, and put $h_0:=|H_0|$.

Sample each column of $\mathcal L\cup\mathcal V$ independently at
rate $p$ to form $Y$, and put $a:=|\mathcal L\cap Y|$. Use only
rows of the listed types satisfying \eqref{short-hyp}.
Then $a-d_Y(v)$ has the law of $M_v$, as it counts sampled
non-neighbours in $\mathcal L$ less sampled neighbours in
$\mathcal V$. The numbers satisfying the corresponding score
tests, divided by $n$, converge in probability to the contributions
of the types to $A_j(p)$ and $B_j(p)$. Indeed each score uses
$O(1)$ positions, and each occurs in $o(n)$ scores by
Lemma~\ref{compact}. Thus all but $o(n^2)$ pairs use disjoint
positions and we can apply Chebyshev's inequality.
Also $a=pn+o(n)$ and $d_Y(u)=p d_{U^*}(u)+o(n)$ uniformly for
$u\in U^*$ with probability tending to one, by \eqref{bin},
as only $o(n)$ columns are outside the sample space and $O(n)$
columns are incident to edges of $G[U]$.

Take $n-a+j$ rows of the first list with $a-d_Y(v)\ge j$ and
$a+t^*+h_0-j$ rows of the second list with
$a-d_Y(v)+w_v<j$, taking a positive proportion of each
type on the latter list. The tests are disjoint since $w_v\ge0$.
Put the first group with $Y$ and the second with
$U^*\setminus(Y\cup H_0)$. Every first-group row has degree at
most $n-a+j-1+a-j=n-1$. Every second-group row has degree at most
\[
 a+t^*+h_0-j-1+d_{U^*}(v)-d_Y(v)-h_0\le n-1
\]
by \eqref{short-hyp} and integrality. The degree test on
$U^*\setminus H^*$ follows by the uniform concentration estimate
and $d_U(u)\le(1-\eta)n$ there. Each column of $H^*\setminus H_0$
misses a positive proportion of the second group and has at most
$(1-p)n+o(n)$ neighbours in $U^*\setminus Y$.
The remaining $(d-1)n$ vertices, including $H_0$, can be split
into $d-1$ good classes, a contradiction. At a boundary point we have $A_j(p_0)=1-p_0$
by continuity, and $B_j(p_0)\le p_0$ by approaching from the
open set in the statement. Substitution in \eqref{ap-short}
proves the boundary assertion.
\end{proof}

\subsection{A comparison with symmetric binomial variables}

Write $\mathbb E^*_v:=d^{-1}\int^*$ for averaging over types in
$T^*$, which coincides with $\mathbb E_v$ when no classes are set
aside.
For integers $j\ge1$ and $w\ge0$ put
\begin{equation}\label{ce-H}
 H_j(w):=\begin{cases}
 \Pr(j-w\le B_{2j-w-1,1/2}<j),&w<j,\\
 1,&w\ge j .
 \end{cases}
\end{equation}
The first probability is the mass of a central interval of
$w$ integers.

\begin{lemma}\label{ce-anti-exact}
For every positive integer $j$ at least one of the following inequalities holds.
\begin{align}
 \mathbb E^*_v H_j\big((2j-K-1+D_v)_+\big)&\ge 1-1/d,\label{ce-D}\\
 \mathbb E^*_v H_j(w_v)&\ge 1-1/d.\label{ce-X}
\end{align}
In particular for $K\ge1$ we may take $j:=\lceil K/2\rceil$
and replace the argument in \eqref{ce-D} by $D_v$.
\end{lemma}

\begin{proof}
For $0<w<j$ consider $f_i:=\Pr(j-w\le B_{i,1/2}<j)$.
We have
\begin{equation}\label{ce-increment}
 2(f_{i+1}-f_i)=\Pr(B_{i,1/2}=j-w-1)-\Pr(B_{i,1/2}=j-1).
\end{equation}
By symmetry and unimodality the right hand side of
\eqref{ce-increment} is nonnegative for
$i\le2j-w-2$ and nonpositive for $i\ge2j-w-2$.
Thus $\max_{i\ge0}f_i=H_j(w)$. The same identity for the maximum
holds for $w=0$ and for $w\ge j$ by taking $i=0$.
This also gives monotonicity of $H_j$ in $w$. In fact, for
$0\le w<j$ we have
\begin{equation}\label{ce-recur}
 H_j(w+1)-H_j(w)=\Pr(B_{2j-w-2,1/2}=j-1).
\end{equation}
Indeed, by symmetry $H_j(w)=1-2\Pr(B_{2j-w-1,1/2}\ge j)$
also for $w=j$. Condition on the last trial to get \eqref{ce-recur}.
As the number of trials decreases from $2j-2$ to $j-1$, the
probability on the right is nonincreasing by the binomial formula.
Further, $H_{j+b}(w)\le H_j(w)$ for every integer $b\ge0$.
Indeed, when $w<j$, condition on the last $2b$ trials in
\eqref{ce-H} with $j+b$ in place of $j$. For the remaining
$2j-w-1$ trials no interval of $w$ integers has greater
mass than the central one.

Put $M_v:=B_{m_v,p}-B'_{r_v,p}$. At $p=1/2$ we have
\begin{equation}\label{ce-half}
 1-2\Pr(M_v\ge j)\le H_j\big((2j-K-1+D_v)_+\big).
\end{equation}
Indeed, $M_v+r_v$ is a symmetric binomial variable of order
$m_v+r_v$. When the left side is positive, symmetry identifies
it with the probability that
$m_v+r_v-(j+r_v)+1\le M_v+r_v<j+r_v$.
By \eqref{profile-D}, the number of integers here is
$w:=2j-m_v-1+r_v=2j-K-1+D_v$.
This probability is at most $H_{j+r_v}(w)\le H_j(w)$.

If $\mathbb E^*_v\Pr(M_v\ge j)\le1/(2d)$ at $p=1/2$,
then \eqref{ce-half} gives \eqref{ce-D}.
Otherwise, as this average is zero at $p=0$, Lemma~\ref{ap-short-lem}
and continuity give some $p\in(0,1/2)$ such that
\begin{equation}\label{ce-interval}
 \mathbb E^*_v\Pr(M_v\ge j)=(1-p)/d,\qquad
 \mathbb E^*_v\Pr(j-w_v\le M_v<j)\ge 1-1/d.
\end{equation}
For example, take the infimum of the $p$ with $A_j(p)>1-p$.
This is a boundary point in $(0,1/2)$, irrespective of any
monotonicity of $A_j$.
Generate $B_{m_v,p}$ by retaining each of the $m_v$ positions
independently with probability $2p$, then taking each retained
position independently with probability $1/2$. Conditional on
the number $i$ retained and on $B'_{r_v,p}=b$, the second
probability in \eqref{ce-interval} is
\[
 \Pr(j+b-w_v\le B_{i,1/2}<j+b)
 \le H_{j+b}(w_v)\le H_j(w_v).
\]
This proves \eqref{ce-X}.
\end{proof}

Unless specified otherwise we use these bounds in the original
graph, with $d=m$, $\mathbb E^*_v=\mathbb E_v$ and $w_v=s+x_v$.

\section{Two rates of sampling}
\label{ap-stop-section}

We return to Lemma~\ref{sm-stop}, now with $D=1$.
Take $0\le c<1/2$. For the two sets of columns sampled in
Section~\ref{sec:stop}, we use respective sampling rates
\begin{equation}\label{af-parameters}
 p,\qquad q(p):=c+(1-2c)p.
\end{equation}
The identity $q(1-p)=1-q(p)$ ensures that we can again use
complementary samples for the two parts of the cut. The freedom
to take $c>0$ will be useful when we estimate the stopping
values by an exponential martingale.

\subsection{The processes and the two choices of reference set}

For a nonnegative integer $a$ let $B_{a,p}$ be the process obtained
by putting independent uniform marks on $a$ positions and counting
those with mark at most $p$. Again a prime means an independent copy.
For a continuous function $R$ on $[0,1]$ with $R(0)=0$ let
\begin{equation}\label{ap-Z}
 Z_c(a,b;R):=\sup_\tau \mathbb E\left[
 {\bf1}_{\tau>0}\left(B_{a,\tau}-B'_{b,q(\tau)}-R(\tau)\right)\right].
\end{equation}
We use stopping times as $p$ runs from $1$ down to $0$, with possible
values on any fixed finite grid including $0,1$. At time $p$ we know
the marks above the respective thresholds $p$ and $q(p)$, together
with their positions. The supremum is over all such grids and rules.
Observing further independent processes cannot increase the supremum
since we may fix their complete paths before playing. This observation
also applies when one process is split into sums on disjoint sets of
positions.

We shall use the bound
\begin{equation}\label{ap-maximal}
 \mathbb E\sup_{0\le p\le1}|B_{a,p}-ap|\le4\sqrt a.
\end{equation}
This follows as in \eqref{sm-linear}, using the exact factor $p(1-p)$
in the variance and the $L^2$ maximal inequality on each half.
It suffices to take the bound on finite grids and use a dense countable
union. 

Put $w_v:=s+x_v$, $\nu:=\sqrt{\max\{1,K\}}$ and recall
$\delta_v=K-m_v$, $D_v=\delta_v+r_v$, $d_v=d_H(v)$,
and $r_v\le w_v$ on positive types. For a fixed positive type $z$
put $e_z(v):=|A_v\setminus A_z|$.
We use two choices of disjoint sets $\mathcal L,V^*\subseteq U'=U\setminus H$.
In both cases put
\[
 N:=|\mathcal L|,\quad a_v:=|\mathcal L\setminus S_v|,\quad b_v:=|V^*\cap S_v|,
 \quad l_v:=a_v-b_v .
\]
\begin{enumerate}
\item Take $\mathcal L:=L_0$ and $V^*:=V$, so $a_v=m_v$, $b_v=r_v$ and
$l_v=K-D_v$.
\item For a fixed positive type $z$ take a finite set $P_0$ of
indices in $J$ outside $A_z$, possibly empty. Put
$A_z^+:=A_z\cup P_0$, $\mathcal L:=L_0\cup A_z^+$,
$V^*:=U'\setminus\mathcal L$.
Thus $N=n+\sigma_z$ with $\sigma_z$ fixed and
$|\mathcal L\triangle R_0|=O(1)$. Here
\begin{align}
 a_v&=m_v+|A_z^+\setminus A_v|,\qquad
 b_v=r_v+|A_v\setminus A_z^+|,\notag\\
 l_v&=\sigma_z-x_v+d_v,\qquad
 \sigma_z=K-D_z+x_z-d_z+|P_0| .\label{ap-star-params}
\end{align}
\end{enumerate}
Recall that $A_z$ itself can grow with $n$. The fixed type $z$
specifies its finite list of differences from $J\cap R_0$, so
the positions in $P_0$ are indeed available for all large $n$.

In either case $|N-n|+|J|=o(n^{1/3})$ and
$\sum_{v\in T}(a_v+b_v+x_v)=O(n)$ by Lemma~\ref{compact}.
Also $x_v+l_v$ and $b_v-r_v$ have uniformly integrable absolute
values on the rows. For $x_v+l_v$ use \eqref{ap-tail-strong}
and \eqref{ap-star-params}. For $b_v-r_v$ use the same summability
argument on the exceptional columns, as $A_z$ differs from
$J\cap R_0$ in a bounded number of positions.

\section{A partition with prescribed columns}\label{sec:prescribed}

We now work on the bounded scale. We use $m=k-1$, the notation
of Lemma~\ref{compact}, and
\[
 e(G)\le L+\varepsilon_0 n,\qquad
 \delta_v=K-m_v,\qquad
 \alpha_y:=\Pr_v(y\in A_v)
\]
for a fixed index $y$ in the ordered list defining $J$.
Thus $0\le\alpha_y\le1$ and the probability is taken over
the limiting types. The set $A_w$ of a fixed positive type $w$
specifies membership of every fixed index for all sufficiently
large $n$. We use this convention when summing over indices
outside $A_w$. In particular
\begin{equation}\label{mc-tail}
 \sum_{y\notin A_w}\alpha_y=\mathbb E_v|A_v\setminus A_w|<\infty .
\end{equation}
Indeed, $A_w$ differs from $J\cap R_0$ in a bounded number
of positions, and we can use \eqref{compact-start} and truncation.

For a fixed $0\le c<1/2$ use $q(p):=c+(1-2c)p$ and the stopping
value $Z_c$ of \eqref{ap-Z}. Put
\[
 g_c(\alpha):=\begin{cases}
  \min\{\alpha,2/5\}&\text{if }c\le1/5,\\
  0&\text{otherwise}.
 \end{cases}
\]
\begin{lemma}\label{mc-first}
Suppose $\mathbb E_v(1-c)^{r_v}>1/m$. For every positive type $w$
and every continuous function $\rho$ on $[0,1]$ with $\rho(0)=0$,
\begin{multline}\label{mc-bound}
 K+\frac2m\big((1-c)s+(1-2c)h-\varepsilon_0\big)
       +\sum_{y\notin A_w}g_c(\alpha_y)-\delta_w\\
 \le 2\mathbb E_v Z_c(m_v,r_v;\rho)+2\int_0^1\rho(p)\,dp .
\end{multline}
There is a second form of this bound. In the partition below
take all of $J$ in $R$. For this choice set $\tau:=s-b-S$,
which is nonnegative by \eqref{mc-S}. Then
\begin{multline}\label{mc-extra}
 K+\frac2m\big((1-c)s+(1-2c)h-\varepsilon_0\big)-\delta_w
  +\limsup_n\left(\tau+\frac2m\sum_{i=2}^m(i-1)\ell_i\right)\\
 \le 2\mathbb E_v Z_c(m_v,r_v;\rho)+2\int_0^1\rho(p)\,dp .
\end{multline}
\end{lemma}

\begin{proof}
We first prescribe some columns in a partition to be used in
the stopping argument. Apart from controlling the edges of $F$
between its parts, this will allow us to charge the cost of each
prescribed column only to the pairs containing its part.

\subsection*{The partition}

Let $k_n:=|J|$. Uniformly over the indicated columns,
\begin{equation}\label{mc-uniform}
 k_n|T\setminus N_G(y)|=o(n)\quad(y\in L_0),\qquad
 k_n d_T(y)=o(n)\quad(y\in V).
\end{equation}
Indeed, in the ordering used in Lemma~\ref{compact}, either
left hand side divided by $n$ is at most twice the sum of the
normalised counts in positions $\lfloor k_n/2\rfloor+1,\ldots,k_n$.
This sum is $o(1)$ by summability of the limiting counts
and the choice of $k_n$.

Take $L'\subseteq L_0$ consisting of all columns $y\in L_0$
with $d_U(y)\ge n/k_n$, and, if necessary, a bounded number of
further columns so that
\begin{equation}\label{mc-b}
 b:=|A_w|+|L'|+r_w+d_w-x_w=n-N+K-\delta_w\ge1,
 \qquad N:=|L_0\setminus L'|.
\end{equation}
The equality follows by counting the neighbours in $U$ of a
row of type $w$. We have $|L'|+b=O(k_n)$ since $e(G[U])=O(n)$.
Choose $b$ rows of type $w$ with bounded $F$-degree, each
adjacent in $G$ to every column of $L'$, and call their set $B$.
There are enough such rows by \eqref{mc-uniform} and $e(F)=O(n)$.
Put
\[
 V_B:=\bigcup_{v\in B}(S_v\cap V),\qquad
 R:=H\cup L'\cup A_w\cup V_B,
\]
\[
 P:=J\setminus A_w,
 \qquad \mathcal L:=L_0\setminus L',\qquad \mathcal V:=V\setminus V_B .
\]
For \eqref{mc-extra} change $R$ to $R\cup P$ and set $P:=\varnothing$.
In either case $|R|+|P|=O(k_n)$. The set $B\cup(U\setminus R)$ is good.
In fact each row of $B$ has exactly $n-b$ neighbours in
$U\setminus R$ and each column there has degree
at most $(1-\eta)n+b$ in this set together with $B$.

Use Section~\ref{block-section} with these $B,R,\mathcal L,\mathcal V,P$.
In particular $\sum_i\ell_i=O(k_n)$ and $|C_i|=n+O(k_n)$ for
the resulting partition.

\subsection*{Two parts at a time}

Fix $i<j$. For $y\in P$ write $\alpha_l(y):=d_{C_l}(y)/n$. Assign $y$
to the part with the smaller value among $\alpha_i(y),\alpha_j(y)$,
breaking ties arbitrarily. Write $a:=\min(\alpha_i(y),\alpha_j(y))$ and
\begin{equation}\label{mc-loss}
 q_0(a):=\min\{c,(a-1/2)_+/(1-2c)\},\qquad
 g_{ij}(y):=\max(\alpha_i(y),\alpha_j(y))-q_0(a).
\end{equation}
This specifies $P_i,P_j$ with $P_\circ=\varnothing$ in
Lemma~\ref{block-stop}. In particular
\begin{equation}\label{block-cost}
 \omega_{ij}\le c\sum_{y\in R_i\cup R_j} d_U(y)/n
        +\sum_{y\in P}q_0\big(\min(\alpha_i(y),\alpha_j(y))\big)
\end{equation}
by \eqref{sm-cap} and \eqref{mc-loss}.

We claim that
\begin{multline}\label{mc-pair}
 a_i+a_j+\sum_{y\in P}g_{ij}(y)-s_{ij}+N-n
 -c\sum_{y\in R_i\cup R_j} d_U(y)/n\\
 \le \frac1n\sum_{v\in C_i\cup C_j}Z_c(m_v,r_v;\rho)
              +2\int_0^1\rho(p)\,dp+o(1).
\end{multline}
Take $\rho$ piecewise linear and apply Lemma~\ref{block-stop}
in setting (ii) with $g:=k_n$. Indeed, the hypotheses follow
from Lemma~\ref{compact}, Section~\ref{sec:small} and our choice
of $B$, as $|\mathcal L\setminus R_v|\le m_v$ and $H\subseteq R$.
In \eqref{sm-fine} we have $\mathcal E=o(n)$ since $d_U(y)<n/k_n$
on $\mathcal L$, $e(G[U])=O(n)$ and $d_T(y)<n/3$ on
$\mathcal V$ by \eqref{mc-uniform}.
The left side of \eqref{block-bound} is at least that of
\eqref{mc-pair} by \eqref{block-cost}, since
\[
 e_G(C_i,P\setminus P_i)+e_G(C_j,P\setminus P_j)
 =n\sum_{y\in P}\max(\alpha_i(y),\alpha_j(y)).
\]
Finally
\[
 \mathbb E Z_{v,N_*}
 \le Z_c(|\mathcal L\setminus S_v|,|\mathcal V\cap S_v|;\rho)
 \le Z_c(m_v,r_v;\rho)+d_{V_B}(v).
\]
Here adding positive positions cannot decrease the stopping
value and each added negative position can cost at most one,
by coupling and independence. Since
$\sum_v d_{V_B}(v)=o(n)$ by \eqref{mc-uniform}, these bounds
prove \eqref{mc-pair}.

\subsection*{Averaging}

For $y\in P$ write $\bar\alpha:=m^{-1}\sum_{l=1}^m\alpha_l(y)$.
Then
\begin{equation}\label{mc-avg}
 \binom m2^{-1}\sum_{i<j}g_{ij}(y)\ge g_c(\bar\alpha).
\end{equation}
Indeed, for $c>1/5$ use $q_0(a)\le a$, which also gives
nonnegative contributions for every $c$. For $c\le1/5$ put
$D:=\{l:\alpha_l(y)>1/2\}$, $d:=|D|$. The cost $q_0(a)$ is
zero unless both indices are in $D$, and otherwise it is at
most $a-2/5$ since
$\min_{a\ge1/2}(a-q_0(a))=1/2-2c^2\ge2/5$.
Thus twice the sum of $g_{ij}(y)$ is at least
\[
 m(m-1)\bar\alpha+
 m\sum_{l\in D}(\alpha_l(y)-\bar\alpha)
 -(d-1)\sum_{l\in D}(\alpha_l(y)-2/5).
\]
For the middle term we counted the absolute differences only
between $D$ and its complement. The last two terms sum to
\[
 (m-d+1)\sum_{l\in D}(\alpha_l(y)-\bar\alpha)
       -d(d-1)(\bar\alpha-2/5)
 \ge -m(m-1)(\bar\alpha-2/5)_+,
\]
giving \eqref{mc-avg}. For \eqref{mc-bound} every fixed index outside
$A_w$ lies in $P$ eventually and $\bar\alpha\to\alpha_y$. Hence truncating to finitely many indices
gives the term $\sum_{y\notin A_w}g_c(\alpha_y)$ in the limit
inferior of the averaged left hand side of \eqref{mc-pair}.

The average of $a_i+a_j-s_{ij}+N-n$ is
\[
 \frac2m\sum_i a_i-s+(1-2/m)S+N-n
 \ge K-\delta_w+\frac2m(s+u-\varepsilon_0)
    +(s-b-S)+\frac2m\sum_{i=2}^m(i-1)\ell_i-o(1)
\]
by \eqref{mc-cross} and \eqref{mc-b}. Both extra terms are
nonnegative by \eqref{mc-S}. The average cost of columns in
$R_i\cup R_j$ is at most $2cu/m+o(1)$ since
$\sum_{y\in R}d_U(y)\le e(G[U])+\binom{|R|}2$.

For completeness the tail estimate needed on the right is
\begin{equation}\label{mc-stop-tail}
 \limsup_n\frac1n\sum_{v\in T}Z_c(m_v,r_v;\rho)
       \le m\mathbb E_v Z_c(m_v,r_v;\rho)+c(s+h).
\end{equation}
In fact, for any $D\subseteq T$ of size $o(n)$,
\[
 \sum_{v\in D}(cr_v-x_v)_+\le c(s+h)n+o(n).
\]
For $c=0$ this is immediate. Otherwise select each column of $V$
independently with probability $c$. With probability tending to one
at least $n$ rows miss all selected columns, by
$\mathbb E_v(1-c)^{r_v}>1/m$. To see this keep finitely many
types whose contribution already exceeds $1/m$ and use
Chebyshev's inequality, since all but $o(n^2)$ pairs of these
rows have disjoint neighbourhoods in $V$ by \eqref{mc-uniform}.
Apply \eqref{profile-rare} and use $(cr_v-x_v)_+\le cn$
on the at most $s+h$ exceptional rows. The others cost at most
$\epsilon\sum_v r_v+o(n)$ for every fixed $\epsilon>0$.
This proves the assertion. Now
\[
 Z_c(m_v,r_v;\rho)
 \le (m_v-r_v+x_v)_++(cr_v-x_v)_+
       +4\sqrt{2(m_v+r_v)}+\|\rho\|_\infty ,
\]
using \eqref{ap-maximal} and
$pm_v-q(p)r_v\le p(m_v-r_v+cr_v)$.
By \eqref{ap-tail-strong} and the bounded averages of $m_v+r_v$,
only $(cr_v-x_v)_+$ can contribute to the tail.
Restrict to finite families of positive types increasing sufficiently
slowly that their complement has size $o(n)$ and the errors of
their normalised sums tend to zero. More explicitly, choose
increasing finite sets $\mathcal T_i$ of positive types of total
mass at least $m-1/i$. For each $i$, beyond some $N_i$, the
sum over $\mathcal T_i$ of the absolute errors of the masses
weighted by $1+Z_c(m_v,r_v;\rho)$ is at most $1/i$. We may take
the $N_i$ strictly increasing. Use $\mathcal T_i$ between $N_i$
and $N_{i+1}$. This proves \eqref{mc-stop-tail}. The truncation
is for fixed $c,\rho$ and does not change the partition.

Average \eqref{mc-pair} over the pairs, using the nonnegativity
of the stopping values to include $B$ on the right. By
\eqref{mc-stop-tail} the additional term there is at most
$2c(s+h)/m$. Since $u\ge h$ by \eqref{profile-U}, this proves \eqref{mc-bound}
for piecewise linear $\rho$. For \eqref{mc-extra} we have $P=\varnothing$
and retain both extra terms, taking the limit superior.
Uniform approximation proves both inequalities for
every continuous $\rho$ with $\rho(0)=0$, since each stopping value
changes by at most the uniform error.
\end{proof}

\section{An interval estimate after deleting classes}\label{bs-section}

In this section use the partition in \eqref{mc-extra}, with
$m_w=K$ and $R=H\cup J\cup L'\cup V_B$. In particular
$N=|\mathcal L|=n-b+K$ by \eqref{mc-b}, and
$\tau=s-b-S\ge0$. The partition can be fixed independently
of $c$ and the function $\rho$ in that estimate. By taking $c=0$
and $\rho=0$, \eqref{mc-extra} shows that $\tau$ and
$\ell_2,\ldots,\ell_m$ are bounded, since $Z_0(m_v,r_v;0)\le K$
on every positive type. Make all these integers constant by
passing to a subsequence. We will not need a limit for
$\ell_1$, whose coefficient in \eqref{mc-extra} is zero.
Refine the limiting masses to record the
part $C_i$ of each row. This is possible by passing to a further
subsequence, as there are only countably many types.
The $b=o(n)$ rows of $B$ do not affect the limits.
Write $\int_I$ for integration with respect to the masses of
the rows in the parts $C_i$ with $i\in I$. Thus
$\int_I1=|I|$ and $\int_{[m]}f(v)=m\mathbb E_v f(v)$
for every bounded function of the type.

Suppose $K\ge1$ and put $j:=\lceil K/2\rceil$.
Recall the function $H_j$ of \eqref{ce-H}.
For any $I\subseteq\{2,\ldots,m\}$ put
$b_I:=\tau+\sum_{i\in I}\ell_i$, using the limiting values.
We claim that, if $d:=|I|\ge2$, then
\begin{equation}\label{bs-anti}
 \int_I H_j(D_v+b_I)\ge d-1 .
\end{equation}
This holds trivially if $b_I\ge j$, as then the integrand is one.

\begin{proof}
Set aside all the good classes $D_i$ with $i\notin I$.
If $m\notin I$, first reduce $D_m$ to an $n$-set containing
$R_m$ and set aside only this reduced class.
The remaining columns and the number of remaining rows are
\[
 U_I:=\mathcal L\cup\mathcal V\cup\bigcup_{i\in I}R_i,\qquad
 dn+t_I,\quad t_I:=t-\sum_{i\notin I}j_i .
\]
This counts $B$ and any removed rows of $D_m$ among the remaining
rows, in accordance with $j_m=-|R_m|$. We have
$1\le t_I=O(k_n)$ since $U_I$ is good and $|j_i|=O(k_n)$.
Indeed $t_I\le0$ would yield an avoiding partition.

For a remaining row $v$ put $x_v^I:=d_{U_I}(v)-n$. By
\eqref{mc-uniform}, all but $o(n)$ rows see every column of $L'$
and none of $V_B$, as $|L'|+|V_B|=O(k_n)$. For these rows we have
\begin{align}
 t_I-1+x_v^I
 &=s-\sum_{i\notin I}j_i-b+D_v+\sum_{i\in I}d_{R_i}(v)\notag\\
 &=D_v+b_I-\sum_{i\in I}|R_i\setminus N_G(v)|\le D_v+b_I .
 \label{bs-width}
\end{align}
The first equality uses $N=n-b+K$ and the second uses
$j_i=\ell_i-|R_i|$. We suppose $b_I<j$, so the value $b_I$
has stabilised. The upper bound in \eqref{bs-width} is
nonnegative on every positive type, even if $x_v^I$ is negative.

Apply Lemma~\ref{ce-anti-exact} with $U^*=U_I$ and $T^*$ the
remaining rows. This graph has no partition into $d+1$ good
sets and the limiting masses are precisely those in $\int_I$,
since the additional rows number only $O(k_n)$. By \eqref{bs-width}
we may take $w_v:=D_v+b_I$ in \eqref{short-hyp}. The first two
equalities there hold outside $o(n)$ rows since the columns
of $L'$ are seen and those of $V_B$ are missed on these rows.
The unsampled columns of $U_I$ number at most $|R|=O(k_n)$.
As $(2j-K-1+D_v)_+\le D_v\le w_v$, either conclusion of the
lemma gives \eqref{bs-anti} by monotonicity of $H_j$.
\end{proof}

\section{Two further stopping inequalities}\label{sec:swap}

For $m=2,3,4$ we need two further inequalities. In both of
them we use the partition of $T$ from Lemma~\ref{sm-blocks},
without adding any columns. The cost in \eqref{sm-failure}
is paid out of the edges inside $U'$. This is where the
restriction to $m\le4$ is useful.

For $0\le c<1/2$ put
\begin{align}
 \Gamma_0&:=\frac2m\big((1-c)s+(1-2c)h\big),\notag\\
 \Gamma&:=\Gamma_0+
   \sup_z\left\{\sum_{y\notin A_z}g_c(\alpha_y)-\delta_z\right\},
                   \label{af-gamma}\\
 \beta&:=\frac{m-2+2c}{m}(s+h).\label{af-beta}
\end{align}
The supremum is over positive types and is nonnegative by taking
$m_z=K$. It is finite by \eqref{mc-bound} with $c=0$ and
$\rho=0$. Recall $w_v=s+x_v$.

\begin{lemma}\label{af-sampling}
Suppose that
\begin{equation}\label{af-clean}
 \mathbb E_v(1-c)^{r_v}>1/m .
\end{equation}
For every continuous $R$ vanishing at zero we have
\begin{align}
 K+\Gamma&\le 2\mathbb E_v Z_c(m_v,r_v;R)
               +2\int_0^1 R(p)\,dp+\varepsilon_0,\label{af-first}\\
 K+\mathbb E_v(w_v-D_v)-\beta&\le 2\mathbb E_v Z_c(m_v,r_v;R)
               +2\int_0^1 R(p)\,dp+\varepsilon_0,\label{af-swap}\\
 s+\sigma_z+2\mathbb E_v d_v-\beta&\le 2\mathbb E_v Z_c(a_v,b_v;R)
               +2\int_0^1 R(p)\,dp+\varepsilon_0 .\label{af-second}
\end{align}
Here \eqref{af-first} holds for all $m\ge2$, and the other
two inequalities are asserted for $2\le m\le4$. The reference
type $z$ and the finite set $P_0$ in \eqref{af-second} are
arbitrary, and $a_v,b_v,\sigma_z$ are as in \eqref{ap-star-params}.
\end{lemma}

\begin{proof}
The first inequality is \eqref{mc-bound}, since $2\varepsilon_0/m
\le\varepsilon_0$. For the other two use Section~\ref{block-section}
with $B=R=\varnothing$ there. Thus $a_i=(e(F[C_i])-E(C_i))/n$.
Take the average over the ordered pairs of distinct indices.
By \eqref{mc-cross}, \eqref{counterexample} and \eqref{mc-S},
\begin{equation}\label{swap-pair}
 \operatorname{av}(a_i+a_j-s_{ij})\ge\frac2m(s+u-\varepsilon_0)-o(1).
\end{equation}

Apply Lemma~\ref{block-stop} in setting (ii) with
$\mathcal L,V^*$ in place of $\mathcal L,\mathcal V$ there,
$g:=1+|J|$ and $\rho=R$ piecewise linear. The hypotheses
hold by Section~\ref{ap-stop-section} and the observation after
Proposition~\ref{bounded}.
For \eqref{af-swap} take the first reference set and assign
all of $P=H\cup J$ to $C_i$. On $C_j$ we have
$d_P(v)=x_v-N+n+l_v$ by the definitions, with $l_v=K-D_v$.
Move $\omega_{ij}-ch$ to the right of \eqref{block-bound}.
Then its left hand side becomes
\begin{equation}\label{swap-left}
 a_i+a_j-s_{ij}-ch+\frac1n\sum_{v\in C_j}(K+x_v-D_v)+o(1)
\end{equation}
since $|C_j|=n+O(1)$. For \eqref{af-second} take the second
reference set and hold back all of $P=H$. This time
$\omega_{ij}=h$ and the left hand side is
\begin{equation}\label{swap-left-2}
 a_i+a_j-s_{ij}-h+\sigma_z+\frac1n\sum_{v\in C_i\cup C_j}d_v.
\end{equation}

On the right for the first choice, by \eqref{sm-cap},
\[
 \omega_{ij}-ch+\frac{\mathcal E}n
 \le \frac cn\sum_{y\in J}d_U(y)+\frac{e(G[U'\setminus J])}{2n}
 \le \frac{e(G[U'])}{2n}+o(1)=\frac{u-h}2+o(1),
\]
since $c\le1/2$, edges inside $H\cup J$ number $o(n)$ and
\eqref{profile-U} holds. For the second choice we have
$\mathcal E/n=(u-h)/2+o(1)$ directly.
Each stopping value in expectation is at most $Z_c(a_v,b_v;R)$,
by independence of the marks on the remaining positions.
As in \eqref{mc-stop-tail},
\begin{equation}\label{ap-Z-lim}
 \limsup_n\frac{1}{n}\sum_{v\in T}Z_c(a_v,b_v;R)
       \le m\mathbb E_v Z_c(a_v,b_v;R)+c(s+h).
\end{equation}
Indeed, the same proof applies to the second reference set
since $|l_v+x_v|$ and $|b_v-r_v|$ are uniformly integrable,
as observed after \eqref{ap-star-params}.
Every row appears with weight $2/m$ in the stopping sum.
By \eqref{ap-Z-lim} we can therefore pass to the limit.
Thus the averaged right hand side has limit superior at most
\[
 2\mathbb E_v Z_c(a_v,b_v;R)+2\int_0^1 R(p)\,dp+
 \frac{u-h}2+\frac{2c}m(s+h).
\]
Average \eqref{swap-left} and \eqref{swap-left-2}, using
\eqref{swap-pair}, $ch\le h$, \eqref{ap-tail-strong} and
$d_v\le h$. Since $2(u-h)/m\ge(u-h)/2$, both inequalities
follow from
\[
 \frac2m(s+h)-h-\frac{2c}m(s+h)=s-\beta.
\]
Finally use uniform approximation as in Lemma~\ref{mc-first}.
\end{proof}

\section{Reductions for the exact result}\label{sec:reduce}

We argue by induction on $m\ge2$ in the containment assertion
of Theorem~\ref{main}. Only the case $m=2$ will be used to
deal with larger $m$. In this section we explain why in a
sequence as in \eqref{counterexample}, once the case $K=0$
has been dealt with, it suffices to rule out the following
possibilities.
\begin{equation}\label{three-options}
 \begin{array}{ll}
 m=2,& K\ge1,\\
 m\ge3,& K\ge1,\quad s\ge1,\\
 m\ge3,& K\ge1,\quad s=0,\quad\text{\eqref{ce-D} holds for }
                                      j=\lceil K/2\rceil .
 \end{array}
\end{equation}

\subsection{The case of one extra row}

Suppose first $m\ge3$ and $s=0$. No $(n+1)$-set in $T$
induces in $F$ a graph without isolated vertices. Otherwise
this set is good in $G$ and, together with $U$ and $m-1$
sets of size $n$, gives an avoiding partition.

Consequently $F$ is a matching, allowing isolated vertices, or
at most $n$ vertices of $F$ have positive degree. We recall
the component argument from Erd\H{o}s and
Faudree~\cite[proof of Lemma~7]{ErdosFaudree92}, see also
Faudree and Sheehan~\cite[Lemma~1]{FaudreeSheehan83}.
If
there is a component of order at least three, start with this
component and order all other nontrivial components arbitrarily.
We can take a connected set of any desired positive order up to
the order of a component, by growing it one vertex at a time.
If the total order of these components is at least $n+1$,
take them successively up to that size, using a connected set
in the last component if necessary. If we would take just one
vertex there, reduce the number taken from the first component
by one, still taking at least two connected vertices there,
and take an edge in the last component. This gives the forbidden
set in every case.

If at most $n$ vertices of $F$ have positive degree, remove $(m-2)n$ isolated
vertices of $F$ to obtain $G'$ with row set $T'$ of order $2n+1$.
The removed vertices can be split into $m-2$ sets of size $n$,
so $G'$ has no partition into three good sets. All $M$ missing
pairs remain and $E(T')\le E$. Therefore by \eqref{cost}
\[
 e(G')-(4n^2+2n)=E(T')+e(G[U])-M\le\varepsilon_0 n.
\]
Thus, by the case of
three colours, it contains a split construction with clique $Q$
and $n$-set $P$. The set $U$ still maximises
$n|U|-e(G'[U])$ since it was a maximiser before deleting any rows. Comparing it with $V(G')\setminus Q$, which
has the same cardinality, gives
\[
 e(G[U])\le e(G'-Q)\le\varepsilon_0 n.
\]
At least $n$ members of $P\cup Q$ lie in $U$, so $U$ cannot
contain any vertex of $Q$, which would have at least $n-1$
neighbours in $U$. Hence $Q=T'$ and $P\subseteq U$.
In particular $F$ is empty, so $E\le\varepsilon_0 n$
by \eqref{cost}. At least $2n+1-\varepsilon_0 n$ rows of $Q$
have neighbourhood in $U$ exactly $P$. If some row misses
a member of $P$, put it with $P$ and take $n$ rows of the common
neighbourhood type with $U\setminus P$. These sets are good by
the bound on $e(G[U])$. This leaves $(m-1)n$ rows for $m-1$
parts, a contradiction. Thus the split construction is present
in $G$, also impossible.

We can consequently suppose $F$ is a matching when
$m\ge3$ and $s=0$. Since $M\le(mn+1)/2$, by \eqref{cost}
and truncation we have
\begin{equation}\label{matching-x}
 \mathbb E_v x_v\le\liminf_n\frac{E}{mn}
 \le\frac12+\frac{\varepsilon_0}m<1-\frac1m.
\end{equation}
Since $w_v=x_v$ and $H_j(x_v)\le x_v$, if $K\ge1$ then
\eqref{ce-X} fails. This gives the last line of \eqref{three-options}.

\section{Small values of \texorpdfstring{$K$}{K}}\label{sec:small-positive}

We rule out $0\le K\le4$ for all $m$. In this range the
first two moments of a binomial variable suffice for the
stopping estimate. The case $K=0$ will then be settled by a
direct construction of two good classes.
\subsection{Quadratic tests}

Take an integer $N\ge K$ and constants $a>0$, $b\ge0$. For $p>0$ put
\[
 P_i(p):=\frac{ai}{p}+\frac{b}{p^2}\binom i2,\qquad
 R_N(p):=\max_{0\le i\le N}\{i-P_i(p)\},\qquad R_N(0):=0 .
\]
The function $R_N$ is continuous. Put
\begin{align}
 \pi_N&:=2P_N(1)+2\int_0^1R_N(p)\,dp-N+\varepsilon_0,\notag\\
 \psi_N(d)&:=2(P_N(1)-P_{N-d}(1))
    =d(2a+b(2N-d-1))\qquad(0\le d\le N).\label{sc-psi}
\end{align}
When \eqref{af-clean} holds, we claim that
\begin{equation}\label{sc-test}
 \Lambda+\mathbb E_v\big(2cr_v+\psi_N(\delta_v)\big)\le\pi_N
\end{equation}
for each of the following choices of $\Lambda$.
\begin{align}
 &\Gamma,\qquad
 \Gamma_0+\tau+\frac2m\sum_{i=2}^m(i-1)\ell_i
                         &&(m\ge2),\label{sc-all}\\
 &\mathbb E_v(w_v-D_v)-\beta&& (2\le m\le4).\label{sc-few}
\end{align}
The partition is the one fixed in Section~\ref{bs-section}.

Indeed, $P_{B_{m',p}}(p)$ is a martingale for decreasing $p>0$ by
thinning, since each position or pair of positions survives
thinning from $p$ to $q\le p$ with probability $q/p$ or $(q/p)^2$,
respectively. For $m'\le N$ it dominates $B_{m',p}-R_N(p)$ and
remains a supermartingale if given value zero at zero.
For a parameter $L>0$ (local to this argument) and $0<\varepsilon<1$ put
\[
 R_*(p):=R_N(p)-(N-K)p-L\min\{1,p/\varepsilon\}.
\]
We have
\begin{equation}\label{sc-shift}
 Z_c(m_v,r_v;R_*)\le P_{N-\delta_v}(1)+L-
                     \mathbb E\min\{B'_{r_v,c},L\}.
\end{equation}
To see this, condition on the complete negative process, whose
count is always at least $B'_{r_v,c}$. The increase in the reward
from the last term of $R_*$ and the negative positions together is
at most $L-\min\{B'_{r_v,c},L\}$, even at zero. We may add $N-K$
independent centred indicators, since we can still follow the old
rule and then the added sum has expectation zero. This replaces
$B_{m_v,p}+(N-K)p$ by a count on $N-\delta_v$ positive positions,
so the martingale bound gives \eqref{sc-shift}.

Apply \eqref{af-first}, \eqref{mc-extra} with $m_w=K$, or \eqref{af-swap} with $R_*$ and use
\eqref{sc-shift}. Let $\varepsilon$ decrease to zero and then let
$L$ tend to infinity. Indeed, the change in twice the integral
from replacing $R_N$ by $R_*$ is $-(N-K)-2L+L\varepsilon$.
The terms $2L$ cancel. By monotone
convergence the final charge is $2c\mathbb E_v r_v$, proving
\eqref{sc-test}.

We use the following bounds $\pi_N<\Pi_N$.
\begin{equation}\label{sc-pi-table}
 \begin{array}{c|cc|c|c|c}
 N&a&b&10^4(v_1,\ldots,v_N)&\beta_0&\Pi_N\\\hline
 2&.45&.10&(4500,6131)&1.287&.600\\
 4&.33&.065&(3300,4686,5615,6364)&2.894&.955
 \end{array}
\end{equation}
Indeed, $R_N(p)=\sum_{i=1}^N(1-a/p-b(i-1)/p^2)_+$ since the
summands before taking positive parts are nonincreasing in $i$.
The $i$-th summand becomes positive at
$u_i:=(a+\sqrt{a^2+4b(i-1)})/2<1$.
Integration, using $b(i-1)/u_i=u_i-a$, gives
\begin{align*}
 \pi_N&=N+\varepsilon_0+4aN+2bN(N-1)-4\sum_i u_i+2a\log\prod_i u_i\\
 &\le N+\varepsilon_0+4aN+2bN(N-1)-4\sum_i v_i-2a\beta_0<\Pi_N .
\end{align*}
Here $v_i\le u_i<v_i+.0001$ by substitution. For the logarithm use
\[
 \left(\prod_i(v_i+.0001)\right)
 \left(\sum_{m=0}^{20}\frac{\beta_0^m}{m!}+\frac{2\beta_0^{21}}{21!}\right)<1 .
\]
The second parenthesis bounds $e^{\beta_0}$ above by the geometric series.

Take $N=4$ as in \eqref{sc-pi-table}. At $c=0$ we have
$\Gamma_0=2(s+h)/m$. Thus \eqref{sc-test} with the second
choice in \eqref{sc-all} gives
\begin{equation}\label{sc-basic}
 \tau=0,\qquad 2(s+h)<.955m .
\end{equation}
Also whenever \eqref{af-clean} holds, $2c\mathbb E_v r_v<.955$
by \eqref{sc-test}. Thus
$\mathbb E_v(1-c)^{r_v}\ge1-c\mathbb E_v r_v$ exceeds $1/2$
by a fixed positive amount. By continuity, starting at $c=0$,
this proves \eqref{af-clean} for every $0\le c<1/2$.
Now take any $N,a,b$ as above. Using the second choice in
\eqref{sc-all}, multiplying \eqref{sc-test} by $m$ and
letting $c$ increase to $1/2$ gives
\begin{equation}\label{sc-many}
 s+2\sum_{i=2}^m(i-1)\ell_i+
 m\mathbb E_v\big(r_v+\psi_N(\delta_v)\big)\le m\pi_N.
\end{equation}
Here $\tau,\ell_2,\ldots,\ell_m$ do not depend on $c$,
and $m\Gamma_0\to s$.
When $m=2$, \eqref{sc-basic} gives $s=h=0$, so $w_v=x_v$,
$\beta=0$ and \eqref{sc-few} also gives
\begin{equation}\label{sc-pair}
 \mathbb E_v\big(w_v+\psi_N(\delta_v)-\delta_v\big)\le\pi_N .
\end{equation}

\subsection{The case of no missed positions}

If $K=0$, take $N=0$, $a=1$, $b=0$ in \eqref{sc-test} at $c=0$.
Then $\pi_0=\varepsilon_0$, $\delta_v=0$ for every positive type
and \eqref{mc-bound} with $\rho=0$ gives, without replacing
$2\varepsilon_0/m$ by $\varepsilon_0$,
\begin{equation}\label{zero-type}
 \frac2m(s+h)+\sum_{y\notin A_z}\min\{\alpha_y,2/5\}
             \le\frac{2\varepsilon_0}m
\end{equation}
for every positive type $z$. In fact $Z_0(0,r_v;0)=0$.
By \eqref{zero-type}, $s=h=0$ and no summand reaches the
truncation level $2/5$, since $2\varepsilon_0/m\le0.01$. Thus
$\mathbb E_v e_z(v)=\sum_{y\notin A_z}\alpha_y\le\varepsilon_0$. By \eqref{sc-many}, $\mathbb E_v r_v\le\varepsilon_0$.
There exists a positive type $z$ with $x_z=0$, by \eqref{sc-pair}
for $m=2$ and by \eqref{matching-x} otherwise.
Then $r_z=0$ by \eqref{ap-strong}. With probability at least
$1-2\varepsilon_0$, $r_v=e_z(v)=0$. Every such type sees
$L_0$, none of $V$ and a subset of $A_z$ in $J$.
Since $|L_0|+|A_z|=n$ and $x_v\ge0$, it must equal $z$.
Thus at least $3n/2$ rows have the same neighbourhood $P$
in $U$, of size exactly $n$.

If a row $v$ misses any column of $P$, put $v$ with $P$ and put
$n$ rows of this common type with $U\setminus P$. This leaves
$(m-1)n$ rows and gives an avoiding partition, since
$\Delta(G[U])\le(1-\eta)n$. Thus every row sees $P$.
If $F$ has an edge, put its endpoints with $n-1$ columns of $P$
and put $n$ other rows of the common type with $U\setminus P$.
In the first class the two rows have degree $n-1$ and the
columns have degree at most $2+(1-\eta)n<n$. The second class
is good as before and exactly $(m-1)n$ vertices remain. This is
impossible. Hence $T$ is a clique, so $T$ and $P$ give the
forbidden split construction.

\subsection{The four positive values for at least four colours}

For $K=1,3$ use $N=K$ with $a=1/2,b=0$. We have
$\psi_K(d)=d$ and $\pi_K=(1-\log 2)K+\varepsilon_0$ by integrating
$R_K(p)=K(1-1/(2p))_+$. Here $\log 2>.693$ by using the first
five terms of the series for $2\operatorname{arctanh}(1/3)$.
For $K=2,4$ take $N=K$ as in \eqref{sc-pi-table}.
Then by \eqref{sc-psi}
\begin{equation}\label{sc-psi4}
 (\psi_2(1),\psi_2(2))=(1.1,2),\qquad
 (\psi_4(1),\ldots,\psi_4(4))=(1.05,1.97,2.76,3.42).
\end{equation}
For $j=\lceil K/2\rceil$ these tests give
\begin{equation}\label{sc-simple}
 r_v+\psi_K(\delta_v)\ge C_K H_j(D_v),\qquad
 (C_1,C_2,C_3,C_4):=(1,1,2,1.97).
\end{equation}
Indeed $H_1(d)=\min\{1,d\}$ and $H_2(d)=\min\{1,d/2\}$,
so it is enough to check $r_v+\delta_v\le2$, by monotonicity. For example, when $K=4$ and $D_v=2$,
the three possible values of $r_v+\psi_4(\delta_v)$ are
$2,2.05,1.97$.

Suppose $m\ge3$. The alternative \eqref{ce-D} is impossible,
since it gives $m\pi_K\ge C_K(m-1)$ by \eqref{sc-many} and
\eqref{sc-simple}. Thus $s\ge1$ by \eqref{three-options}.
Let $i_0$ be the largest element of
$\{1\}\cup\{i\ge2:\ell_i>0\}$. By \eqref{sc-basic}, $b_I=0$ for
$I=\{i_0+1,\ldots,m\}$. Hence $\int_I H_j(D_v)\ge m-i_0-1$
by \eqref{bs-anti} if $|I|\ge2$, and trivially otherwise.
Using \eqref{sc-many} and \eqref{sc-simple} we get
\[
 m\pi_K\ge 1+2(i_0-1)+C_K(m-i_0-1)
 \ge 1+C_K(m-2).
\]
This is impossible, since $\pi_K$ is less than
$.317,.600,.931,.955$, respectively, while
$(1+C_K(m-2))/m\ge(1+C_K)/3$.

\subsection{The four positive values for three colours}

Let $m=2$. In this subsection we suppress subscripts on the
random variables $w_v,\delta_v,D_v,r_v,m_v$, writing $M$
for the signed binomial count and $m'$ for $m_v$.
For $K=1,3$, by \eqref{sc-many} and \eqref{sc-pair} we have
$\max\{\mathbb E_v D,\mathbb E_v w\}\le\pi_K$, which is less
than $1/2$ for $K=1$ and less than one for $K=3$. This
contradicts Lemma~\ref{ce-anti-exact} with $j=\lceil K/2\rceil$.
Let $K=2,4$ and take $N=K$ as in \eqref{sc-pi-table}, writing
$\psi:=\psi_K$. Put $j:=K/2$. The alternative \eqref{ce-D} fails.
Indeed, for $K=2$ we have $\psi(1)=1.1$, $\psi(2)=2$, giving
$\mathbb E_v D<.6$ and $\mathbb E_v w<.6$ by \eqref{sc-many} and \eqref{sc-pair}.
For $K=4$, by \eqref{sc-psi4}
$\psi(d)\ge.855d$ and $\mathbb E_v D<.955/.855<3/2$.
Now use $H_1((D-1)_+)\le D/2$ and $H_2((D-1)_+)\le D/3$.

By the proof of Lemma~\ref{ce-anti-exact} we have \eqref{ce-interval}
for some $0<p<1/2$. With $M:=B_{m',p}-B'_{r,p}$ and
$V:=\Pr(j-w\le M<j)$ for each type, this gives
\begin{equation}\label{sc-V}
 \mathbb E_v V\ge1/2,\qquad V\le H_j(w),\qquad
 \Pr(B_{K,p}\ge j)\ge(1-p)/2.
\end{equation}
For $K=2$ the last inequality gives $p>.219$. We have
$V\le .611w+.195\delta$. Indeed only $w=1$ needs checking.
Condition on the negative count and use that the maximum atom of
$B_{m',p}$ is at most $.611,.781,1$ for $m'=2,1,0$, respectively.
This contradicts \eqref{sc-V}, since $.806\cdot.6<1/2$.

Finally take $K=4$. Then $p>.30$ by \eqref{sc-V}.
We use the following two choices of $u,B,C$.
\begin{equation}\label{sc-details}
 \begin{array}{c|ccc|c}
 &u&B&C&W\\ \hline
 p\ge1/3&.755&1.91&0&32/81\\
 p<1/3&.85&2.04&.32&.412
 \end{array}
\end{equation}
We claim that
\begin{equation}\label{sc-weight}
 uw+\psi(\delta)-u\delta\ge BV-C\mathbf1_{\delta\ge3}.
\end{equation}
For $\delta=0$, condition on the negative count and use
$V\le Ww$. In fact each atom of $B_{4,p}$ is at most $W$, by
maximising $\binom4i p^i(1-p)^{4-i}$ at $i/4$ clipped to the
indicated interval. In both cases $u\ge BW$.
For $\delta>0$ use $V\le\min\{w/2,1\}$ with two improvements
at $w=2$. If $\delta=1,2$ then $V\le.784,.91$, respectively.
These are upper bounds for the probability of two consecutive
integers under $B_{3,p}$ and $B_{2,p}$. For the former the
pair $0,1$ is maximised at $.30$ and the middle pair has
probability $3p(1-p)\le3/4$. For the latter the pair $0,1$
has probability $1-p^2\le.91$. By symmetry the top pairs
are no larger than the bottom pairs. Substituting these bounds
and \eqref{sc-psi4} for each row of \eqref{sc-details} gives
\eqref{sc-weight} by checking
$1\le\delta\le4$ and $0\le w\le3$, since for $w\ge3$ only
the left side of the comparison increases.

When $p<1/3$, types with $\delta\ge3$ have $m'\le1$, so by
\eqref{ce-interval}
\[
 1/3<(1-p)/2\le\Pr_v(\delta<3)\Pr(B_{4,1/3}\ge2)
            =\tfrac{11}{27}\Pr_v(\delta<3).
\]
Hence $\Pr_v(\delta\ge3)<2/11$. Averaging \eqref{sc-weight}
and combining the two inequalities of \eqref{sc-many} and \eqref{sc-pair} with
weights $1-u,u$ gives
\[
 .955>\pi_4\ge B/2-2C/11\ge.955,
\]
the required contradiction.

\section{Exponential estimates for the stopping values}\label{sec:tests}

We can assume $K\ge5$ from now on. Recall $\nu=\sqrt K$.
We first give the parameter conditions for our comparisons.
They will be verified for $K\ge400$ in Section~\ref{sec:exp}
and for $5\le K<400$ in Section~\ref{finite}.

\subsection{Exponential test functions}

Take $0<c\le1/5$.
Put
\begin{equation}\label{af-def}
 \xi:=-\log(1-c),\quad a:=\frac c{1-2c},\quad
 d:=\log(1+a)=-\log(2-e^\xi),\quad \Delta:=d-\xi>0 .
\end{equation}
For $0<p\le1$ let $r(p):=1/\log(1+a/p)$, and put $r(0):=0$.
For any $\lambda>0$ and real $C$ put
\begin{align}
 R_{C,\lambda}(p)&:=r(p)\big(Cd+\log(\lambda r(p))-1\big),\qquad
 R_{C,\lambda}(0):=0,\label{af-barrier}\\
 A(C,\lambda)&:=1+\lambda\left(\int_0^1 R_{C,\lambda}(p)\,dp-(C-\varepsilon_0)/2\right).
 \label{af-A}
\end{align}
Then
\begin{equation}\label{af-mg}
 Z_c(i,b;R_{C,\lambda})\le\frac1\lambda\exp\big(d(i-C)-\xi b\big).
\end{equation}
Here and in the next calculation $i$ in $Z_c(i,b;R)$ is a nonnegative integer count. Indeed, for decreasing $p>0$ the product
\[
 (1+a/p)^{B_{i,p}}(1-c/q(p))^{B'_{b,q(p)}}
\]
is a martingale by independent thinning, with expectation
$(1+a)^i(1-c)^b$. Indeed for one positive
position still present at $p$, its conditional expected factor at
$p'\in(0,p)$ is $1+(p'/p)(a/p')=1+a/p$. For a negative position it
is $1-(q(p')/q(p))(c/q(p'))=1-c/q(p)$. Multiply the factors and
use \eqref{af-def}. The point of choosing $q$ as in \eqref{af-parameters} is that
$1-c/q(p)=(1+a/p)^{-1}$. Thus if $Y$ is the raw signed count
at time $p$, put $x:=\exp(Y/r(p)-Cd)/(\lambda r(p))$.
The reward is
\[
 Y-R_{C,\lambda}(p)=r(p)(1+\log x)\le r(p)x
 =\exp(Y/r(p)-Cd)/\lambda .
\]
This proves \eqref{af-mg} by stopping on any finite grid,
taking the martingale value to be zero at zero, which makes it
a nonnegative supermartingale there.

We verify \eqref{af-clean} whenever
\begin{equation}\label{af-a-small}
 0<c\le1/5,\qquad a\le 0.26,\qquad \nu a\le0.66 .
\end{equation}
Assume first that \eqref{af-clean} holds. We will use the
fact that the upper bound in \eqref{af-mg} is multiplicative
in the two counts. Use $R_{K,\lambda}$
in \eqref{af-first}. By \eqref{af-mg} and \eqref{af-A} this gives
\begin{equation}\label{af-F0}
 \widetilde D:=1-\mathbb E_v e^{-d\delta_v-\xi r_v}
 \le A(K,\lambda)-\lambda \Gamma/2 .
\end{equation}
Take $\lambda:=a$. We have $p\le u:=ar(p)\le p+a/2$
by $\log(1+y)\le y$ and $\log(1+y)\ge2y/(2+y)$ for $y\ge0$.
Thus
\[
 u(\log u-1)\le p(\log p-1)+(a/2)\log(1+a/2)
 \le p(\log p-1)+a^2/4.
\]
Also $\int_0^1(dr(p)-p)\,dp\le((1+a)\log(1+a)-a)/(2a)
\le a/4$, by integrating $\log(1+y)\le y$ from zero to $a$.
It follows that
\[
 1-\mathbb E_v(1-c)^{r_v}\le \widetilde D\le A(K,a)
 \le 1-3/4+a^2/4+K a^2/4+a\varepsilon_0/2<0.38.
\]
By dominated convergence $\mathbb E_v(1-c)^{r_v}$ is continuous
in $c$ and equals one at zero. Thus there is no first point
where it equals $1/m$ in the range \eqref{af-a-small}. This
proves \eqref{af-clean} throughout that range.

\subsection{The first exponential bound}

Assume \eqref{af-a-small}.
Choose $\lambda\ge d$ and constants $A>0$ and $\mu$ satisfying
\begin{equation}\label{af-line}
 A(C,\lambda)\le A+\frac{\mu}{K}(C-K)
 \quad\text{for every } C\ge0.
\end{equation}
Suppose further that
\begin{equation}\label{af-test2}
 A\max\left\{\frac1\lambda\left(2+\frac{2+2c}{1-2c}\right),
                     \frac{3K}{1-e^{-dK}}\right\}<K .
\end{equation}

Applying \eqref{af-line} to \eqref{af-F0} gives
\begin{equation}\label{af-F}
 \widetilde D\le A-\lambda\Gamma/2 .
\end{equation}
The same calculation using \eqref{mc-extra} with $m_w=K$
in place of \eqref{af-first} gives
\begin{equation}\label{priced-suffix}
 m\widetilde D+\lambda\left((1-c)s+(1-2c)h+
 \frac m2\tau+\sum_{i=2}^m(i-1)\ell_i\right)\le mA .
\end{equation}
We will use $j:=\lceil K/2\rceil$ and the inequality
\begin{equation}\label{fi-static}
 1-(1-c)^i>2A H_j((i+2j-K-1)_+)\qquad(i=1,2,\ldots).
\end{equation}
Since $d>\xi$, \eqref{ce-D} and \eqref{fi-static} would give
$\widetilde D\ge1-\mathbb E_v(1-c)^{D_v}>2A(1-1/m)\ge A$
by averaging, a contradiction to \eqref{af-F}. Here \eqref{ce-D}
requires positive probability of $D_v>0$, so that the strict
inequality is preserved.
Thus \eqref{ce-D} fails. In particular we may assume $s\ge1$
if $m\ge3$, by \eqref{three-options}. We have \eqref{ce-interval}
for some $0<p<1/2$ by the proof of Lemma~\ref{ce-anti-exact}.

\subsection{The case of at least five parts}\label{larger-m}

Suppose that $m\ge5$, $K\ge5$ and $s\ge1$. We will use the
same parameters $c,\lambda,A$ as above. Write $j:=\lceil K/2\rceil$.
We need the following numerical estimates, for some $C$ in
$[0.41,1)$.
\begin{align}
 1-e^{-\xi w}&\ge C H_j(w)\qquad(w\in\mathbb Z_{\ge0}),
                                               \label{larger-m-anti}\\
 \frac{\lambda}{\xi}&\ge\frac{40}{27},\qquad
 A\le0.54 C,\qquad 5A-\lambda(1-c)\le 2.495 C .
                                               \label{larger-m-parameters}
\end{align}
For $K\ge400$ these follow with $C:=0.578$ from
\eqref{af-anti}, \eqref{af-large-parameters},
\eqref{af-large-direct} and \eqref{af-bound}, since
$5\cdot0.2881<2.495\cdot0.578$.
For $5\le K<400$ use the checks in Section~\ref{finite}.
It suffices to check \eqref{larger-m-anti} at $1\le w\le j$
since $H_j(w)=1$ for $w\ge j$. We will take the largest possible
$C$ given our upper bounds on $(1-c)^w$.

For $2\le q<m$ take the last $q$ indices
$I_q:=\{m-q+1,\ldots,m\}$ and write
\[
 h_q:=b_{I_q}=\tau+\sum_{i\in I_q}\ell_i,\qquad
 P:=\frac{m}C\mathbb E_v(1-e^{-\xi D_v}).
\]
Since $D_v=\delta_v+r_v$ and $d\ge\xi$,
we have $CP\le m\widetilde D$ by \eqref{af-F0}.
Recall that \eqref{priced-suffix} holds for the partition in
\eqref{mc-extra}, as \eqref{af-clean} holds for our choice of $c$.
Hence for any $0\le\theta_q\le1$ with
$\sum_{q=2}^{m-1}\theta_q\le m/2$ we have
\begin{equation}\label{larger-m-upper}
 mA-\lambda(1-c)\ge CP+
                    \lambda\sum_{q=2}^{m-1}\theta_q h_q .
\end{equation}
Indeed, $\ell_i$ enters at most $i-1$ of the sums defining $h_q$,
and we used $s\ge1$ and $(1-2c)h\ge0$.

By \eqref{bs-anti} and \eqref{larger-m-anti},
\begin{align*}
 C(q-1)
 &\le\int_{I_q}(1-e^{-\xi(D_v+h_q)})\\
 &=q(1-e^{-\xi h_q})+e^{-\xi h_q}\int_{I_q}(1-e^{-\xi D_v})\\
 &\le q(1-e^{-\xi h_q})+CP e^{-\xi h_q}.
\end{align*}
Therefore, for $0\le P\le q-1$, by $\log x\ge2(x-1)/(x+1)$ for
$x\ge1$,
\begin{equation}\label{larger-m-rational}
 \frac{\xi h_q}C\ge\frac1C\log\frac{q-CP}{q-C(q-1)}
 \ge\frac{q-1-P}{q-C(q-1+P)/2}
 \ge\frac{q-1-P}{q-0.205(q-1+P)} .
\end{equation}
Let $f_q(P)$ equal the last fraction for $0\le P\le q-1$
and zero for $P>q-1$. Combining \eqref{larger-m-upper},
\eqref{larger-m-rational} and \eqref{larger-m-parameters} gives
\begin{equation}\label{larger-m-result}
 2.495+0.54(m-5)\ge\frac{mA-\lambda(1-c)}C
 \ge P+\frac{40}{27}\sum_{q=2}^{m-1}\theta_q f_q(P).
\end{equation}

For $m=5$ take $\theta_2:=1/2$, $\theta_3:=\theta_4:=1$.
The right hand side is concave between successive integers
since $f_q$ is concave on $[0,q-1]$, as can be seen by
differentiating twice. It equals $P$ for $P\ge3$. At
$P=0,1,2,3$ it is at least $2.869,2.552,2.497,3$ respectively,
by substitution. This contradicts \eqref{larger-m-result}.

For $m\ge6$ take
$\theta_q:=|[q,q+1]\cap[3m/5,m]|$, where $|\cdot|$ denotes
length. Thus the weights sum to $2m/5$ and are supported on
$q\ge3$. For such $q$, since $40/(27(1-0.205\cdot2/3))>12/7$,
\[
 \frac{40}{27} f_q(P)\ge \frac{12}7\left(1-\frac{1+P}q\right).
\]
We have
\[
 S_m:=\sum_q\frac{\theta_q}q
 =\int_{3m/5}^m\frac{dx}{\lfloor x\rfloor}\le S_6
 =\frac{2/5}3+\frac14+\frac15=\frac7{12}.
\]
Indeed, with $a:=3m/5$,
$S_{m+1}-S_m=1/m-\int_a^{a+3/5}1/\lfloor x\rfloor\,dx\le0$.
Here the mean of $\lfloor x\rfloor$ on $[a,a+3/5]$ is at
most its mean on $[a,a+1]$, which equals $a$, so the mean
of the reciprocal is at least $1/a$.
Consequently the right hand side of \eqref{larger-m-result}
is at least
\[
 P+\frac{12}7\left(\frac{2m}5-(1+P)S_m\right)
 \ge \frac{24m}{35}-1>2.495+0.54(m-5),
\]
again a contradiction.

\subsection{The cost of the extra rows for four and five colours}
\label{sec:few}

We now have $m\in\{2,3,4\}$. Put $\omega:=\mu/K$, suppose that
\begin{equation}\label{af-slope}
 \max\{\lambda a/2,5\omega/2\}\le\Delta\le
 \min\{3\omega,d/5\},
\end{equation}
and write $\eta_*:=2\Delta/\lambda$. Thus $a\le\eta_*\le2/5$
since $d\le\lambda$.

For $m=3,4$ we have $s\ge1$. Let $C$ satisfy
\eqref{larger-m-anti} and assume that
\begin{equation}\label{few-constant}
 L_*:=\min\{C,\lambda/(2H_j(1))\}\ge3A/2 .
\end{equation}
We use $h_q=\tau+\sum_{i\in I_q}\ell_i$ for the last $q$
indices $I_q$ as in Subsection~\ref{larger-m}.
By \eqref{bs-anti}, the decreasing increments in \eqref{ce-recur}
and \eqref{larger-m-anti}, for $2\le q<m$ we have
\[
 (q-1)L_*\le L_*\int_{I_q}H_j(D_v+h_q)
 \le m\widetilde D+qL_*H_j(1)h_q
 \le m\widetilde D+q\lambda h_q/2 .
\]
For $m=3$ take $q=2$. For $m=4$ take the bounds for $q=2,3$
with weights $1/3,2/3$, giving
$m\widetilde D+\lambda(h_2+h_3)\ge5L_*/3$.
Since $\sum_{q=2}^{m-1}h_q\le m\tau/2+\sum_{i=2}^m(i-1)\ell_i$,
\eqref{priced-suffix} implies
\begin{equation}\label{few-upper}
 \lambda(1-c)\le\lambda((1-2c)(s+h)+cs)
 \le\begin{cases}
  3A-L_*&\text{if }m=3,\\
  4A-5L_*/3&\text{if }m=4
 \end{cases}
 \le3A/2 .
\end{equation}

The additional term in the next estimate is
$B:=\lambda\beta/2-\Delta\Gamma_0$. We claim that
\begin{equation}\label{few-loss}
 B\le\frac{m-2}m\cdot\frac{3A}2(1/2+\eta_*) .
\end{equation}
Indeed, by \eqref{af-beta} and \eqref{af-gamma},
\begin{align*}
 m B&=\lambda(1-2c)(s+h)
  \big((m-2)/2+(m-1)a-\eta_*\big)-\lambda\eta_*cs\\
 &\le\lambda(1-2c)(s+h)
   \big((m-2)/2+(m-1)a-\eta_*\big)\\
 &\le\lambda(1-2c)(s+h)(m-2)(1/2+\eta_*) .
\end{align*}
This suffices for $m=2$, while for $m=3,4$ use \eqref{few-upper}.

\subsection{The second exponential bound}

Define
\begin{equation}\label{af-pivot}
 \widetilde X:=1-\mathbb E_v e^{-d(w_v-r_v)-\xi r_v},\qquad
 I:=\min_v\{w_v-r_v+2\delta_v\}.
\end{equation}
The minimum exists by \eqref{ap-strong} and integrality on
positive types. We claim that
\begin{equation}\label{fi-dyn}
 I<K,\qquad \widetilde X\le A+\Delta\Gamma+\omega I+B .
\end{equation}
Indeed, by \eqref{af-F} and \eqref{af-gamma},
\[
 s+h\le\frac{m(A-\widetilde D)}{\lambda(1-2c)} .
\]
Applying the test that gave \eqref{af-F} to \eqref{af-swap}
gives $\mathbb E_v(w_v-D_v)\le2(A-\widetilde D)/\lambda+\beta$.
By concavity on $[0,K]$ we have
$\mathbb E_v\delta_v\le K\widetilde D/(1-e^{-dK})$. Thus
\begin{align*}
 I&\le\mathbb E_v(w_v-D_v)+3\mathbb E_v\delta_v\\
 &\le\frac{A-\widetilde D}{\lambda}
         \left(2+\frac{m-2+2c}{1-2c}\right)
              +\frac{3K\widetilde D}{1-e^{-dK}}<K
\end{align*}
by \eqref{af-test2}.

\medskip
\noindent\emph{The choice of the reference set.}
Fix a positive type $z$ attaining the minimum in
\eqref{af-pivot}. Include in the reference set all columns of
$A_z$ and those further columns of $J$ which occur sufficiently often.
For each fixed index $i$ let $\alpha_i:=\Pr_v(i\in A_v)$ in the
limiting distribution. Membership of $i$ in $A_v$ is eventually
fixed for each positive type. Use the second choice in
\eqref{ap-star-params} with
\[
 P_0:=\{i\notin A_z:\alpha_i>2/5\},\qquad
 e^+(v):=|A_v\setminus A_z^+| .
\]
This set of indices is finite by \eqref{mc-tail}.
Consequently
\begin{equation}\label{af-E}
 \tfrac25 |P_0|+\mathbb E_v e^+(v)
 =\sum_{i\notin A_z}g_c(\alpha_i)
 \le\Gamma+\delta_z-\Gamma_0
\end{equation}
by \eqref{af-gamma}. Furthermore
\begin{equation}\label{af-bcap}
 e^+(v)\le5(w_v-r_v).
\end{equation}
Indeed, by \eqref{compact-strong}, with probability at least
$1/2$ a random $A_{v'}$ contains all but at most $w_v-r_v$ of
the $e^+(v)$ positions of $A_v\setminus A_z^+$. The expected
number it contains is at most $2e^+(v)/5$, proving the bound.

Put $C:=K+w_z-D_z+|P_0|=K+I-3\delta_z+|P_0|$, which is nonnegative
since $K-\delta_z=m_z\ge0$ and $w_z\ge r_z$.
Write $R_C:=R_{C,\lambda}$.
Use $R(p):=R_C(p)-d_z p$ in \eqref{af-second}. Since
$s+\sigma_z=C-d_z$, this gives
\begin{equation}\label{af-new}
 C\le2\mathbb E_v\big(Z_c(a_v,b_v;R)-d_v\big)
       +2\int_0^1R_C(p)\,dp+\beta+\varepsilon_0.
\end{equation}
We claim that
\begin{equation}\label{af-signed}
 Z_c(a_v,b_v;R)-d_v\le
 \frac1\lambda\exp(-d w_v+\Delta b_v).
\end{equation}
Indeed, by \eqref{ap-star-params},
locally $m':=a_v-d_v+d_z=C-w_v+b_v$. For $m'\ge0$, replace the
positive count together with $d_z p-d_v$ by the count on $m'$
positive positions. If $d_z\le d_v$, this deletes $d_v-d_z$
positions, each contributing at most one. If $d_z>d_v$, use
$d_z p-d_v\le(d_z-d_v)p$ and add $d_z-d_v$ independent
positive positions, still following the original rule. Conditional
on the original processes their expected count at the stopping
time is $(d_z-d_v)p$. In the deletion case, observing the deleted
positions is harmless by independence, as noted after \eqref{ap-Z}.
This bounds the left side by $Z_c(m',b_v;R_C)$, and \eqref{af-mg}
applies. If $m'<0$, the positive count together with
$d_z p-d_v$ is at most $m'$ for every $p>0$. At the terminal time we also have $-d_v\le m'$. Hence
\[
 Z_c(a_v,b_v;R)-d_v\le Z_c(0,b_v;R_C)+m'
 \le\frac{e^{-d C-\xi b_v}}\lambda +m'
 \le\frac{e^{d(m'-C)-\xi b_v}}\lambda ,
\]
using $1-e^{dm'}\le-dm'$, $C\ge0$ and $d\le\lambda$.

By \eqref{af-bcap} and \eqref{af-slope},
$-dw_v+\Delta b_v\le-\xi r_v\le0$. Since the derivative of
the exponential function is at most one on the negative half-line,
\[
 e^{-d w_v+\Delta b_v}\le
 e^{-d(w_v-r_v)-\xi r_v}+\Delta e^+(v).
\]
Using this in \eqref{af-new} via \eqref{af-signed}, and applying
\eqref{af-line}, we get
\begin{align*}
 \widetilde X
 &\le A+\omega(I-3\delta_z+|P_0|)
       +\Delta\mathbb E_v e^+(v)+\lambda\beta/2\\
 &\le A+\omega I+\Delta\Gamma+B .
\end{align*}
Indeed apply \eqref{af-E}, using
$\omega\le2\Delta/5$, $\Delta\le3\omega$ and the definition of $B$. This proves \eqref{fi-dyn}.

\subsection{Combining the bounds with the interval of scores}
\label{sec:unified}

Keep the above assumptions, including $A>0$, and put
\[
 j:=\lceil K/2\rceil,\qquad
 b:=e^{-d}=\frac{1-2c}{1-c},\qquad y:=e^{-\xi}=1-c .
\]
For the remaining cases we will verify
\begin{align}
 c\le1/6,\qquad\eta_*\le1/5&\quad\text{if }m\ge3,\label{few-rate}\\
 a\le0.13,\qquad\omega K\le0.11,\qquad A\le0.289&
                       \quad\text{if }m=4.\label{few-four}
\end{align}
Define
\begin{equation}\label{cap}
 I_*:=\max\{0\le i<K:1-b^i\le (2+b^{\lfloor i/2\rfloor})A+\omega i\},
\end{equation}
where $i$ is an integer. We have $I\le I_*$. Indeed, if
$l:=w_v-r_v$ and $t':=\min\{\delta_v,I/2\}$ then $l\ge I-2t'$ and
\[
 b^l-b^I\le b^{I-2t'}-b^I
  =(b^{I-2t'}+b^{I-t'})(1-b^{t'})
  \le(1+b^{I/2})(1-b^{\delta_v}).
\]
Thus $1-b^I\le\widetilde X+(1+b^{I/2})\widetilde D$ by averaging,
since $y^{r_v}\le1$. Using \eqref{af-F} and \eqref{fi-dyn} with
$B=\lambda\beta/2-\Delta\Gamma_0$, $\Delta\le\lambda/2$ and
$\Gamma\ge\Gamma_0$ gives
\begin{equation}\label{few-pivot}
 1-b^I\le(2+b^{I/2})A+\omega I+
  \frac\lambda2\big(\beta-(1+b^{I/2})\Gamma_0\big).
\end{equation}
For $m=2,3$ we have $\beta\le\Gamma_0$ by \eqref{af-beta},
\eqref{af-gamma} and $c\le1/6$ when $m=3$.
For $m=4$ we have $\beta\le(1+3a)\Gamma_0$ and
\[
 \lambda(\beta-\Gamma_0)/2\le3\lambda c(s+h)/4\le9aA/8
\]
by \eqref{few-upper}. If $b^{I/2}<3a$, then \eqref{few-pivot}
and \eqref{few-four} would imply
\[
 1-9(0.13)^2-0.11\le1-9a^2-\omega K
 < (2+33a/8)A\le (2+33\cdot0.13/8)0.289,
\]
which is false. Thus the last term of \eqref{few-pivot}
is nonpositive in every case, proving $I\le I_*$ by \eqref{cap}.

Put $\alpha:=1-1/m$, and suppose that $0\le V_j(a,w)\le1$
with $V_j(a,0)=0$ and
\begin{equation}\label{fi-anti}
 \mathbb E_v V_j(m_v,w_v)\ge\alpha .
\end{equation}
For instance we may take $V_j(a,w):=H_j(w)$ by \eqref{ce-X}.
Set $Q:=2A(1+\eta_*)$. Choose $0\le\rho\le2$ such that
\begin{equation}\label{fi-rho}
 \rho\omega I_*\le Q,\qquad
 \rho\omega I_*\le3A/10\quad\text{if }m\ge3 .
\end{equation}
It follows that
\begin{equation}\label{few-price}
 B\le(\alpha-1/2)(Q-\rho\omega I).
\end{equation}
Indeed for $m=2$ this is \eqref{few-loss}, while for $m=3,4$
use also \eqref{few-rate} and \eqref{fi-rho} to get
\[
 \tfrac32 A(1/2+\eta_*)\le A(1+\eta_*)-3A/20
 \le(Q-\rho\omega I)/2 .
\]

For nonnegative integers $w,\delta,l$ with $0\le\delta\le K$,
$0\le l\le w$ and $w+\delta>0$, put $V:=V_j(K-\delta,w)$.
Our last numerical condition, common to all three cases, is
\begin{multline}\label{fi-price}
 1-b^l y^{w-l}+\eta_*(1-b^\delta y^{w-l})\\
 >\omega\min\{I_*,w+2\delta\}\big(1+\rho(1/2-V)\big)+Q V .
\end{multline}
When $w=\delta=0$, both sides are zero.
Use $w:=w_v$, $l:=w_v-r_v$ and $\delta:=\delta_v$.
Since $1+\rho(1/2-V)\ge0$, we may replace the minimum by $I$
by \eqref{af-pivot} and \eqref{cap}. Now the right side is a
nondecreasing affine function of $V$ by \eqref{fi-rho}.
Averaging, with strict inequality since $w_v>0$ with positive
probability by \eqref{fi-anti}, gives
\begin{align*}
 \widetilde X+\eta_* \widetilde D
 &>\omega I+Q/2+(\alpha-1/2)(Q-\rho\omega I)\\
 &\ge\omega I+A(1+\eta_*)+B
\end{align*}
by \eqref{few-price}. This contradicts \eqref{af-F} and
\eqref{fi-dyn} since $\eta_*\lambda/2=\Delta$.
It remains to verify the numerical conditions.

\section{The large parameter range}\label{sec:exp}

For all $K\ge7$ we shall use the parameters
\begin{equation}\label{af-large-parameters}
 c:=\frac{54}{100\nu+81},\qquad \lambda:=\frac{0.8}\nu ,
\end{equation}
rounding $\nu$ slightly when $K<400$ as specified in
Section~\ref{finite}. Suppose first $K\ge400$, put $u:=1/\nu\le1/20$
and $\theta:=0.525$.
All the terminating decimals in the proof stand for rationals.
For clarity, the scalar comparisons with exponentials in this
section can all be made using
\[
 \sum_{i=0}^{40}\frac{x^i}{i!}\le e^x
 \le\sum_{i=0}^{40}\frac{x^i}{i!}+\frac{2x^{41}}{41!}
 \qquad(0\le x\le11).
\]
This follows by bounding the tail by a geometric series.
For logarithms use the equivalent comparison after exponentiating.
The bound $\pi>3.14$, for example, follows by using the first
two terms for $\arctan(1/5)$ and one for $\arctan(1/239)$
in $\pi=16\arctan(1/5)-4\arctan(1/239)$, the latter identity
following from the tangent addition formula.

We have
$a=0.54u/(1-0.27u)\le0.548u\le0.028$, so \eqref{af-a-small} holds.
With $D:=K\Delta$ we have
\begin{equation}\label{af-large-direct}
 \theta\le \nu\xi\le0.54,\qquad 0.283\le D\le0.292,\qquad d<\lambda .
\end{equation}
Indeed, writing $x:=0.54u/(1+0.27u)$ gives
$\xi=\log(1+x)\in[2x/(2+x),x]$ and
$\Delta=-\log(1-x^2)\in[x^2,x^2/(1-x^2)]$.
Now $\nu d=\nu\xi+D/\nu<0.8$.

\subsection{The integral estimates}

Take
\begin{equation}\label{af-A-large}
 A:=A(K,\lambda),\qquad
 \mu:=\lambda K\int_0^1\big(d r(p)-p\big)\,dp ,
\end{equation}
giving equality in \eqref{af-line} by \eqref{af-barrier} and \eqref{af-A}.
We claim that
\begin{equation}\label{af-bound}
 0.099\le\mu\le0.109,\qquad A\le0.2881-0.194u .
\end{equation}

Write $x:=p/a+1/2$. For $p>0$ the arithmetic and geometric
mean bounds applied to
$ar(p)=\int_0^1 p^{1-t}(p+a)^t\,dt$ give
\[
 0\le x-r(p)\le x-\frac{\sqrt{p(p+a)}}a\le\frac{a}{8p+2a}.
\]
Thus for $\mu_0:=\lambda K\int_0^1(d\,x-p)\,dp$,
\begin{align*}
 \frac14-\frac a{12}
 &\le\frac{\mu_0}{0.8\nu a}
 =\frac{(1+a)\log(1+a)-a}{2a^2}
 \le\frac14-\frac a{12}+\frac{a^2}{24},\\
 0&\le\frac{\mu_0-\mu}{0.8\nu a}\le\frac d8\log(1+4/a).
\end{align*}
The first line uses the alternating series for the logarithm,
integrated from zero to $a$. Since $\nu a=0.54(1+a/2)$, we get
\begin{equation}\label{af-mu}
 0.099\le\mu\le\mu_0\le0.108(1+a/6+a^3/12)
     \le0.108+0.011u<0.109 .
\end{equation}
For the lower bound use $d\le a$ and $a\log(1+4/a)<0.14$,
as the latter expression on the left is increasing in $a\le0.028$.

Put $G(y):=y(\log(\lambda y)-1+Kd)$ and $G(0):=0$. Since
$G$ is convex and $G(x)>0$ by $Kd+\log(\lambda/2)>1$,
we have $G(r(p))\le G(x)$. Here we used that
$0.525\nu+\log(0.4/\nu)$ is increasing for $\nu\ge20$ and exceeds
one at $\nu=20$. Thus, writing $g:=\lambda/a$ and
$t_0:=g(1+a/2)$, integration gives
\begin{align*}
 A-0.004u&\le1+\lambda\int_0^1 G(x)\,dp-\lambda K/2\\
 &=1+\mu_0+\frac{g(1+a)}2(\log t_0-3/2)
          +0.1u a\log(1+2/a).
\end{align*}
Here $t_0=40/27$ and $g(1+a)=(40/27)(1+0.27u)$.
Thus \eqref{af-bound} follows from \eqref{af-mu},
$\log(40/27)<0.3931$ and $a\log(1+2/a)<0.12$.
In particular \eqref{af-test2} holds
since its left side is at most $\max\{1.51\nu,0.865K\}<K$, using
$dK\ge0.525\nu$ and $c\le0.027$.

\subsection{The symmetric interval estimate}

For $j:=\lceil K/2\rceil$ and every integer $w\ge0$ we have
\begin{equation}\label{af-anti}
 0.578 H_j(w)\le 1-e^{-\xi\min(w,1.68\nu)} .
\end{equation}
We need only check $0<w<1.68\nu<j$, since $1-e^{-0.525\cdot1.68}>0.578$.
Put $h_i:=H_j(i+1)-H_j(i)$ for $0\le i<j$. By \eqref{ce-recur},
\[
 h_0\le\sqrt{\frac{2}{\pi(K-2)}},\qquad
 \frac{h_{i+1}}{h_i}=\frac{2(j-1-i)}{2j-2-i}\le e^{-i/K}
 \qquad(0\le i\le j-2).
\]
Here the first estimate is Wallis' bound
$\binom{2m}m4^{-m}=(2/\pi)\int_0^{\pi/2}(\cos x)^{2m}\,dx
\le1/\sqrt{\pi m}$, by integration by parts and
$\cos x\le e^{-x^2/2}$, since $\tan x\ge x$ there.

Write $v:=\theta+u/2$ and $z_i:=iu$. Then
\[
 h_i\le h_0 e^{-i(i-1)/(2K)}
      =h_0 e^{v^2/2}e^{-\theta z_i} e^{-(z_i-v)^2/2}.
\]
We claim that the weighted average of $e^{-(z_i-v)^2/2}$ on
$0\le i<w$, with weights $e^{-\theta z_i}$, is at most
$1-g$ where $g:=0.0315+0.12u$. Since the weights are decreasing
it suffices that every initial segment has ordinary average
at most $1-g$, by writing the weights as a nonnegative linear
combination of indicators of initial segments.
Each term with $z_i\ge1$ is at most $1-g$.
For $z_i\le1$ use $1-e^{-(z_i-v)^2/2}\ge0.46(z_i-v)^2$,
as $(z_i-v)^2/2\le1/6$ and $1-e^{-1/6}>0.92/6$.
On $z_i=0,u,\ldots,b$ the average of $(z_i-v)^2$ is
\[
 v^2-bv+b(2b+u)/6\ge v^2/4+uv/4-u^2/48\ge g/0.46 ,
\]
proving the claim.

Summing the geometric series and using $\xi\ge\theta u$ now gives
\[
 \frac{H_j(w)}{1-e^{-\xi w}}\le
 \sqrt{\frac{2}{\pi(1-2u^2)}}\,
 \frac{u}{1-e^{-\theta u}}\,e^{v^2/2}(1-g)<\frac1{0.578}.
\]
Indeed the bound is increasing in $u$, since $v(1-g)/2>0.12$,
and we may substitute $u=1/20$ and $\pi>3.14$.

\subsection{Verification of the two conditions}

By \eqref{af-large-direct}, \eqref{af-bound} and $\nu a\le0.548$
we have \eqref{af-slope} and $0.707/\nu\le\eta_*\le0.73/\nu$.
In particular
\begin{equation}\label{af-max}
 2A(1+\eta_*)\le2(0.2881-0.194u)(1+0.73u)<0.578 .
\end{equation}
Here $A>0$ follows, for example, from \eqref{af-A-large}
and $x(\log x-1)\ge-1$ for $x>0$. By \eqref{af-anti} and
monotonicity of $H_j$, \eqref{fi-static} holds. The parameter
bounds for $m\ge5$ were deduced from these estimates in
Subsection~\ref{larger-m}. We verify \eqref{fi-price} for
$m=2,3,4$ with $V_j(a,w):=H_j(w)$ and $\rho:=0$.

For $m=3,4$, use $C:=0.578$ in \eqref{few-constant}. Since
$H_j(1)\le0.801/\nu$ by the estimate on $h_0$, we have
$L_*\ge0.8/(2\cdot0.801)>3A/2$.
The bounds \eqref{few-rate} and \eqref{few-four} hold by
$c\le0.027$, $a\le0.028$, $\eta_*\le0.73/\nu$ and \eqref{af-bound}.
Also \eqref{fi-rho} is immediate.

We have $I_*<4\nu$. Indeed, for $4\nu\le i\le K$,
$b^{\lfloor i/2\rfloor}\le0.36$ since $\lfloor i/2\rfloor\ge2\nu-1$
and $d\nu\ge0.525$. The concave function
$1-b^i-\omega i$ is bounded below by the smaller of its
values at $4\nu$ and $K$. This is at least
\[
 \min\{1-e^{-2.1}-4\cdot0.109/20,\ 1-e^{-10.5}-0.109\}
 >0.84>2.36\cdot0.2881 .
\]
This excludes such an $i$ in \eqref{cap}.
For any $z\ge0$, by concavity up to $2\nu$ and then monotonicity,
\begin{equation}\label{af-extra}
 \eta_*(1-y^z)\ge \frac{0.109}K\min\{2z,4\nu\},
\end{equation}
using $0.707(1-e^{-1.05})>0.436$. Also for $l':=\min\{l,4\nu\}$
we have
\begin{align*}
 y^{\min\{w,1.68\nu\}}-b^l y^{w-l}
 &\ge e^{-0.54\cdot1.68}(1-e^{-\Delta l'})\\
 &\ge e^{-0.54\cdot1.68}(1-0.292\cdot4/40)
              \frac{0.283}K\,l'\ge\frac{0.109}K\,l' ,
\end{align*}
using $1-e^{-x}\ge x(1-x/2)$ and \eqref{af-large-direct}.
Add \eqref{af-extra} with $z:=\delta+w-l$, noting that $b\le y$.
Since $l+2z\ge w+2\delta$, the sum of the two lower bounds
is at least $\omega\min\{I_*,w+2\delta\}$. This leaves
$1-y^{\min\{w,1.68\nu\}}$, which strictly exceeds
$Q H_j(w)$ if $w>0$ by \eqref{af-anti} and
\eqref{af-max}. If $w=0$ and $\delta>0$ there is already
strict inequality in \eqref{af-extra}. This proves
\eqref{fi-price}, excluding $K\ge400$.

\section{The finite comparison}\label{finite}

\subsection{Sufficient finite inequalities}

Let $5\le K<400$. We show that this entire range is impossible.
Take $c:=0.17$, $\lambda:=0.32$ if $K=5,6$. Otherwise use
\eqref{af-large-parameters}, replacing $\nu$ by
$\widehat\nu:=10^{-5}\lfloor10^5\sqrt K\rfloor$.
Verify \eqref{af-a-small}, \eqref{af-line}, \eqref{af-test2},
\eqref{af-slope} and $\lambda\ge d$, with $A>0$, and also
\eqref{larger-m-anti} and \eqref{larger-m-parameters} as described
in Subsection~\ref{larger-m}. This takes care of the cases
$m\ge5$ once \eqref{fi-static} is checked.

We check \eqref{few-constant} and the inequalities
\[
 3A-L_*<\lambda(1-c)\quad(K<10),\qquad
 4A-5L_*/3<\lambda(1-c)\quad(K<20).
\]
Thus \eqref{few-upper} implies $K\ge10$ when $m=3$ and
$K\ge20$ when $m=4$. We check \eqref{few-rate} for $K\ge10$
and \eqref{few-four} for $K\ge20$.

Take $\rho:=7/(2j)$ for $K<68$, and $\rho:=0$ otherwise.
We verify \eqref{fi-rho} for all the remaining cases, and
\eqref{fi-static} and \eqref{fi-price}. Only $1\le i\le j+1$
need be considered in \eqref{fi-static} since $H_j$ equals
one from $j$ onwards. For $K\ge68$ take $V_j(a,w):=H_j(w)$.

Suppose $K<68$. Put $p_0:=0.33$ if $K=6,10$ and
$p_0:=0.35$ otherwise. We have $p>p_0$ in \eqref{ce-interval}.
Indeed, otherwise
\[
 (1-p_0)/m\le (1-p)/m\le\Pr(B_{K,p}\ge j)
 \le\Pr(B_{K,p_0}\ge j)<(1-p_0)/m .
\]
For the strict inequality we check the binomial sum directly,
taking the largest possible $m$, namely
$2+\mathbf1_{K\ge10}+\mathbf1_{K\ge20}$.

For $w>j$ take $V_j(m',w):=1$. Otherwise put
\begin{equation}\label{fi-grid}
 V_j(m',w):=\max_{\substack{0\le i\le m'\\ j\le h\le j+w}}
 \Pr(h-w\le B_{m'-i,p_0}+B'_{i,1/2}<h)
\end{equation}
where $m':=m_v$ and $i,h$ are integers. Indeed, to generate $B_{m',p}$, for each
trial independently choose one of the two success probabilities
$p_0,1/2$ with mean $p$, then perform the trials independently.
Condition on the choices and on $B'_{r_v,p}=h-j$ in \eqref{ce-interval}
to get \eqref{fi-anti}, since $0\le r_v\le w_v$ by
\eqref{ap-strong}.

In \eqref{fi-price} only $l=0,w$ need be checked, since the
left side is concave in $l$. Indeed the terms subtracted are
positive multiples of exponentials of affine functions of $l$,
and the right side is independent of $l$.
Also $w\le K$ suffices. Indeed for
$w\ge K$ both endpoint expressions are nondecreasing in $w$,
while $V_j=1$ and the minimum on the right equals $I_*$.

\subsection{Details of the computation}\label{fi-implementation}

The complete program \texttt{finite.py} is included in
Appendix~\ref{app:code}. For clarity,
we describe how the rational estimates are obtained.

We bound \eqref{af-A} simultaneously for all $C\ge0$. In the
present range we have $\lambda\le1$. The function
$g(p):=r(p)(\log(\lambda r(p))-1)$, with $g(0):=0$, is convex,
while $r$ is concave. Indeed, put
$z:=(1+2p/a)\log(1+a/p)-2$ for $p>0$. By the two bounds on
the logarithm used after \eqref{af-F0} we have $0\le z\le1/r(p)$.
Differentiating gives
\[
 rr''=-z(r')^2,\qquad
 rg''=(r')^2(1-z\log(\lambda r))\ge0 ,
\]
using $\log(\lambda r)\le r$. Both functions extend continuously
to zero.

Use the partition $p_i:=(i/N)^2$ of $[0,1]$ for $0\le i\le N$,
where $N:=128$. Let $S_\lambda$ bound the midpoint sum of $d r$
from above and $T_\lambda$ bound the trapezoidal sum of $g$
from above. By concavity and convexity, respectively, these are
upper bounds for the integrals. Since $C\ge0$, this proves
\eqref{af-line} with
\[
 \mu:=K\lambda(S_\lambda-1/2),\qquad A:=1+\lambda(T_\lambda+\varepsilon_0/2)+\mu .
\]

In using these estimates in \eqref{af-line} it is important to
keep the same $\mu$ in both places. The resulting affine function
of $C$ is
$1+\lambda(T_\lambda+\varepsilon_0/2)+C\lambda(S_\lambda-1/2)$,
so the bound also holds when $C<K$.

Here are the rounding details. Put $U:=10^{10}$ locally. To bound
a logarithm write its argument as $2^j x$, $1\le x\le2$, $|j|<100$.
For each of $\log 2,\log x$ use the first twelve terms of
$2\sum_{i\ge0} t^{2i+1}/(2i+1)$ with $t=1/3,(x-1)/(x+1)$,
respectively. The error in either series is at most
$2\cdot3^{-25}/(25(1-1/9))<2\cdot10^{-13}$. Round the
resulting approximation to $j\log 2+\log x$ up to a multiple
of $1/U$, then subtract $2/U$ or add $1/U$ for the lower or
upper bound. This suffices since the error before rounding is
less than $1/U$ even after multiplying the first series by $j$.

Bound $d$ from above and enclose $r(p)$ in $[r_-,r_+]$ by
taking reciprocals of the positive bounds on $\log(1+a/p)$.
For the midpoint sum use the upper bound on $d$ times $r_+$.
In the trapezoidal sum multiply an upper bound on
$\log(\lambda r_+)-1$ by whichever of $r_-,r_+$ gives the
larger product. The weight of an interior point $p_i$ in this
sum is $(p_{i+1}-p_{i-1})/2=2i/N^2$. The weight at $p_N$
is $(p_N-p_{N-1})/2$. Round each weighted summand up to a
multiple of $1/U$.

For \eqref{fi-grid}, compute $100^{m'}$ times the probability of
fewer than $h$ successes for each $h$, for the indicated $m'$
trials. Starting with $P(h)={\bf1}_{h>0}$ for no trials, a
trial of success probability $a/100$ replaces the array $P(h)$ by
$(100-a)P(h)+aP(h-1)$, where $a$ is $33$, $35$ or $50$.
An entry beyond the last stored entry equals that last entry.
Take the maximum of $(P(h)-P(h-w))/100^{m'}$ over the specified
choices. We use this value and the numbers $H_j(w)$ computed by
\eqref{ce-recur} exactly.

Round the powers $b^i,y^i$ up to multiples of $1/U$ and denote
the results by $P_i,Q_i$, respectively. Take
\[
 C:=\min_{1\le i\le j}\frac{1-Q_i}{H_j(i)}.
\]
Use this $C$ in \eqref{larger-m-parameters} and \eqref{few-constant}.
Denote by $\Delta_-,\Delta_+$ the bounds on $\log(y/b)$.
Compute $\bar I$ by \eqref{cap} with $P_i$ in place of $b^i$.
Then $\bar I\ge I_*$. Check \eqref{fi-rho} using $\bar I$ and
$\Delta_-$, checking the second inequality for $K\ge10$.
It is enough to check \eqref{fi-price} with $\bar I$ in
place of $I_*$, since $1+\rho(1/2-V)\ge0$. Use
$\Delta_-$ and the upper bounds on powers on the left,
and $\Delta_+$ in $Q$ on the right.
There is one further reduction when $\rho=0$. For fixed $w$
and $l=0$ or $w$, before rounding powers the left side is
increasing and concave in $\delta$. The right side, with
$V=H_j(w)$, is affine up to $\delta=(\bar I-w)/2$ and constant
thereafter. Thus, writing $t':=(\bar I-w)_+$, it suffices to
test
\[
 \delta\in\{\mathbf1_{w=0},\lfloor t'/2\rfloor,\lceil t'/2\rceil\},
 \qquad w+\delta>0 .
\]
Indeed the minimum of the difference on the first integer
interval is attained at one of its ends and on the second at
its first point. If $\rho>0$ the interval bound depends on
$\delta$ and we simply check every $\delta$ from zero to $K$.

All checks succeed. The last loop tests $201217$ pairs
$(w,\delta)$ over $5\le K<400$, comparing the minimum of
the two endpoints with the right side of \eqref{fi-price}.
In each of these comparisons, and also in each check of
\eqref{fi-static}, the left side exceeds the right side by
more than $0.00036$ even with the stated rounding.

As a check, the separate program \texttt{audit.py} in the
supplementary files uses a different bound on the integral in
\eqref{af-A} and computes the probabilities in \eqref{fi-grid}
by convolution. With \texttt{--full} it verifies all
$3226726165$ quadruples $(K,w,\delta,l)$ with $5\le K<400$,
$0\le w,\delta\le K$, $w+\delta>0$ and $0\le l\le w$ for
all three cases simultaneously.
This check uses neither of the concavity reductions in $l,\delta$.

\begin{proof}[Proof of Theorem~\ref{main}]
First take $k=3$ and then any fixed $k\ge4$. For a sequence as
in \eqref{counterexample}, apply Theorem~\ref{D-bounded} and
choose the limiting profile of Lemma~\ref{compact}, refining
it as in Section~\ref{bs-section}. We use the three-colour
conclusion only in Section~\ref{sec:reduce}, and there only
when $k\ge4$. By Section~\ref{sec:small-positive}, $K\ge5$.
The estimates in Sections~\ref{sec:exp} and~\ref{finite} verify
the numerical conditions of Section~\ref{sec:tests}.
Thus \eqref{ce-D} fails. By \eqref{three-options}, either
$m=2$ or $s\ge1$. If $m\ge5$ the contradiction is given in
Subsection~\ref{larger-m}, and if $2\le m\le4$ it follows in
Subsection~\ref{sec:unified}, using \eqref{few-upper} of
Subsection~\ref{sec:few}
to exclude $K<10$ for $m=3$ and $K<20$ for $m=4$.
This proves the containment assertion, from which the result
follows by the upper bound in the introduction.
\end{proof}
\appendix

\section{The initial stability estimate}\label{app:start}

Here we prove \eqref{start} for each fixed $k\ge3$. Thus
$G$ has no avoiding partition and $e(G)\le L+o(n^2)$
along a sequence with $n\to\infty$. We give the deletion argument
of~\cite{Pikhurko26}, keeping track of the slack in two of the
estimates. We then show that a large total excess in the set
of remaining rows would give an avoiding partition.
We only use the elementary concentration bound \eqref{bin},
whose proof does not depend on \eqref{start}.

\subsection{Deletion of a prescribed set}

For integers $j,m\ge1$ say that a graph $D$ is
\emph{$(j,m)$-obstructing} if it admits no partition into $j$ sets each
inducing maximum degree less than $m$. Then
\begin{equation}\label{app:lovasz}
 D\text{ is $(j,m)$-obstructing}\quad\Longrightarrow\quad
 \Delta(D)\ge jm.
\end{equation}
Indeed, take a partition minimising the number of edges inside
the parts. Some vertex has at least $m$ neighbours in its own part,
and moving it shows that it has at least as many in each other
part. This is the special case of the decomposition argument
of Lov\'asz~\cite{Lovasz66} used in~\cite[Lemma~3.1]{Pikhurko03}.

Fix $C>0$ with $e(G)\le Cn^2$. Below the errors will be uniform
for $e(D)\le Cn^2$, $n\le m\le 2^k n$ and $1\le j\le k$.
Let $D$ be $(j,m)$-obstructing with $j\ge2$,
$\Delta\ge\Delta(D)$, and $S\subseteq V(D)$ have size $i\le m$.
We claim that $D-S$ is $(j-1,m')$-obstructing for some
integer $m'\in[m,2m]$ satisfying
\begin{equation}\label{app:transfer}
 m'\ge\frac{m(\Delta-i)}{\Delta-m}-o(n)
     =m+\frac{m(m-i)}{\Delta-m}-o(n).
\end{equation}
Indeed we have $\Delta\ge2m$ by \eqref{app:lovasz} and
$D-S$ is $(j-1,m)$-obstructing, since $S$ can have its own colour.
Put $\ell:=n^{3/4}$. It thus suffices to consider $i<m-2\ell$.
Independently choose each vertex outside $S$ with probability
$p:=(m-i-2\ell)/(\Delta-i)$ to form $Y$.
Write $q:=1-p$ and put $m_0:=\lfloor(m-2\ell)/q\rfloor$.
Suppose that $D-S$ can be partitioned into $j-1$ parts inducing
maximum degree less than $m_0$.

For each vertex of degree at least $m$ in $D$, consider the number
of neighbours in $Y$ and, for vertices outside $S$, the number of
same-part neighbours outside $Y$. With probability tending to one
all these counts differ from their means by at most $\ell$.
Indeed, there are $O(n)$ such vertices by the size bound on $D$,
and all means are $O(n)$ since $p\Delta\le m$, $qm_0\le m$, so
we can use \eqref{bin}. Thus moving $Y$ to a new part together
with $S$ gives a contradiction. Each vertex of degree at least $m$
has at most $(1-p)i+p\Delta+\ell=m-\ell$ neighbours in that new
part, and each retaining its part has at most $qm_0+\ell<m$
neighbours in it. The claim now follows with $m':=\max\{m,m_0\}$,
since $q\ge1/2$ and
\[
 \frac{m(\Delta-i)}{\Delta-m}-\frac{m-2\ell}{q}
 =\frac{2\ell\Delta(\Delta-i)}{(\Delta-m)(\Delta-m+2\ell)}
 \le8\ell .
\]

\subsection{Degrees spaced by \texorpdfstring{$n$}{n}}

In a graph $D$ delete repeatedly a vertex of maximum current
degree and let $\Delta_i$ denote the maximum degree after $i$
deletions. If $D$ is $(j,m)$-obstructing with $e(D)\le Cn^2$
and $n\le m\le 2^{k-j}n$, then
\begin{equation}\label{app:blocks}
 \sum_{a=0}^{j-1}\Delta_{an}\ge j^2m-\binom j2 n-o(n).
\end{equation}
The indices exist and the case $j=1$ holds by \eqref{app:lovasz}.
For $j\ge2$ apply \eqref{app:transfer} to the first $n$ deleted
vertices with $\Delta:=\Delta_0$. The deletion order continues
on the remaining $(j-1,m')$-obstructing graph, so by induction the
left side of \eqref{app:blocks} is at least
\[
 \Delta+(j-1)^2\frac{m(\Delta-n)}{\Delta-m}
 -\binom{j-1}2n-o(n).
\]
This gives \eqref{app:blocks} since
\[
 \Delta+(j-1)^2\frac{m(\Delta-n)}{\Delta-m}-j^2m+(j-1)n
 =\frac{(\Delta-jm)(\Delta-jm+(j-1)n)}{\Delta-m}\ge0
\]
by \eqref{app:lovasz}.

Put $r:=k-2$, $H:=G[T]$, $l:=n+t$, $N:=|T|=(r+1)n+t$.
Note that $N\le e(G)/n=O(n)$ and $H$ is $(r+1,n)$-obstructing,
as $U$ is good. For a graph $D$ write $I_D(P)$ for the number of
edges incident to a set $P$, counting each edge only once.
Take $A$ to consist of the first $rn$ vertices in the deletion
order of $H$, and use $\Delta_i$ for the degrees in this order.
For each $0\le i<n$ apply \eqref{app:transfer} with $D=H$,
$\Delta=N$, $m=n$ and $S$ the first $i$ deleted vertices.
Use \eqref{app:blocks} for the remaining graph with $j=r$
and $m'\le2n$ to get
\[
 \sum_{a=0}^{r-1}\Delta_{i+an}
 \ge r^2\left(n+\frac{n(n-i)}{rn+t}\right)-\binom r2n-o(n).
\]
On summing over $i$ every edge meeting $A$ is counted once, at
the deletion of its first end. Hence
\begin{equation}\label{app:first}
 I_H(A)\ge\binom{r+1}2n^2+\frac{r^2n^3}{2(rn+t)}-o(n^2).
\end{equation}

\subsection{The remaining \texorpdfstring{$n$}{n} deletions}

We will find a further $n$ vertices $P'$ outside $A$ with
\begin{equation}\label{app:second}
 I_{G-A}(P')\ge n^2+\frac{n^3}{2l}-E(A)/2-o(n^2).
\end{equation}
Starting with $B:=\varnothing$, add a vertex of $T\setminus(A\cup B)$
with at least $n+l-|B|$ neighbours outside $A\cup B$ as long as
one exists and $|B|<n$. Thus for $b:=|B|$ at the end,
\begin{equation}\label{app:high}
 I_{G-A}(B)\ge b(n+l)-\binom b2 .
\end{equation}
If $b=n$, this proves \eqref{app:second} as $l\ge n$. Otherwise
choose an $rn$-set $A'\subseteq A\cup B$ maximising $I_G(A')$ and
put $R:=(A\cup B)\setminus A'$. The graph $D:=G-A'$ is
$(2,n)$-obstructing since $A'$ can be split into $r$ sets of order
$n$. Let $c:=(\Delta(D)-n-l)_+$. We have
\begin{equation}\label{app:excess}
 E(A)\ge(n-b)c .
\end{equation}
Indeed, if $c>0$, any vertex $z$ of maximum degree in $D$ lies
in $R$. Vertices of $U$ have degree less than $n+l$ in $D$ since
$U$ is good and $|T\setminus A'|=l$. The same holds for vertices of
$T\setminus(A\cup B)$ by the stopping rule and $|R|=b$.
Swapping $z$ with any $v\in A'$ cannot decrease the number
of edges outside $A'$, so $v$ has at least $n+l+c$ neighbours
in $V(D)\setminus\{z\}$. In particular $d_U(v)\ge n+c$.
Now use $|A\cap A'|\ge rn-b\ge n-b$.

In $D$, delete $R$ and then $n-b$ vertices of maximum current
degree. Let $Z$ be the set of these latter vertices. By
\eqref{app:transfer} with $\Delta=n+l+c$, $m=n$ and $S$ the
first $i$ deleted vertices for each $b\le i<n$, the next degree
is at least $n+n(n-i)/(l+c)-o(n)$ by \eqref{app:lovasz}. Therefore
\[
 I_{G-A-B}(Z)\ge(n-b)n+\frac{n(n-b)^2}{2(l+c)}-o(n^2).
\]
Replacing $l+c$ by $l$ costs at most $(n-b)c/2\le E(A)/2$
by \eqref{app:excess}, since $l\ge n$. Adding \eqref{app:high}
proves \eqref{app:second} with $P':=B\cup Z$, using
\[
 bl-\frac{b^2}2+\frac{n(n-b)^2}{2l}-\frac{n^3}{2l}
 =\frac{b(l-n)}l(l+n-b/2)\ge0 .
\]

The choice of $U$ maximises $I_G(T)-n|T|$, so
\begin{equation}\label{app:potential}
 e(G)\ge e(G[U])+ I_G(P)+n(|T|-|P|)
 \qquad(P\subseteq V(G)).
\end{equation}
Take $P:=A\cup P'$, so $|T|-|P|=t$. Since
$I_G(A)=I_H(A)+rn^2+E(A)$, we get from \eqref{app:first},
\eqref{app:second} and \eqref{app:potential}, writing $y:=t/n$,
\begin{align}
 \frac{e(G)-e(G[U])-E(A)/2}{n^2}
 &\ge\binom k2+y+\frac{r^2}{2(r+y)}+\frac1{2(1+y)}-o(1)\notag\\
 &=\frac{k^2-1}2+\frac{y^2}2
       \left(\frac1{r+y}+\frac1{1+y}\right)-o(1).
 \label{app:almost}
\end{align}
Thus $t=o(n)$ and $e(G[U])+E(A)=o(n^2)$ as $y=O(1)$ and
$e(G)\le L+o(n^2)$.

\subsection{Controlling the excess on the other rows}

Let $X:=T\setminus A$. By \eqref{app:first} only $o(n^2)$
pairs of $T$ meeting $A$ are missing, since the number of
possible pairs is $\binom{rn}2+rn(n+t)$ and $t=o(n)$.
Thus \eqref{cost} implies
\begin{equation}\label{app:residual}
 e(F[X])\ge E(X)-o(n^2).
\end{equation}
Suppose $E(X)\ge4\varepsilon n^2$ on a subsequence for some
fixed $0<\varepsilon<1/10$. Choose $B\subseteq X$ maximising
\[
 e(F[B])-(1-\varepsilon)E(B)-\varepsilon^2 n|B|.
\]
At $X$ the value is at least $3\varepsilon^2n^2-o(n^2)$
by \eqref{app:residual}, so $|B|\ge2\varepsilon n$.
Testing deletion gives
$f_B(v)\ge(1-\varepsilon)x_v+\varepsilon^2 n$ for $v\in B$.
Trim $B$ if necessary to order $\lfloor(1-\varepsilon^2/4)n\rfloor$,
removing at most $\varepsilon^2n/4+o(n)$ vertices since
$|X|=n+o(n)$. We still have $b:=|B|\ge2\varepsilon n$ and
\begin{equation}\label{app:peel}
 f_B(v)\ge(1-\varepsilon)x_v+\varepsilon^2n/2\qquad(v\in B).
\end{equation}

Put $H_0:=\{u\in U:d_U(u)>\varepsilon^2n/8\}$, so $h:=|H_0|=o(n)$.
Sample $Y\subseteq U\setminus H_0$ independently at rate
$p:=1-b/n+\varepsilon^2/4\le1-\varepsilon$.
Put $B$ with $Y$ and $n+t+h-b$ rows of $A$ having $x_v=o(n)$
with $U\setminus(Y\cup H_0)$. There are enough such rows by
$E(A)=o(n^2)$ and $r\ge1$. The expected degree of $v\in B$ in
its class is at most
$b-1-f_B(v)+p(n+x_v)\le n-\varepsilon^2n/4$ by
\eqref{app:peel}. For any of the chosen rows of $A$ it is at most
$n+t+h-b+(1-p)(n+o(n))=n-\varepsilon^2n/4+o(n)$.
All selected rows have $x_v=O(n)$ by \eqref{app:peel} or their
choice in $A$, so by \eqref{bin} both classes pass the degree
test on all their rows with probability tending to one.
The column degrees are bounded by
$\varepsilon^2n/8+\max\{b,n+t+h-b\}<n$.
This leaves $rn$ vertices for the other $r$ classes, a contradiction.
Hence $E(X)=o(n^2)$. As $e(G)\ge(k^2-1)n^2/2-o(n^2)$ by
\eqref{app:almost}, now \eqref{cost} gives $M=o(n^2)$,
proving \eqref{start}.

\section{Other targets in the edge problem}\label{app:critical}

Recall that $S_k(n)$ is the join of a clique $T$ of order
$(k-1)n+1$ and an independent set $U$ of order $n$.
Here we also allow $k=2$. Write $G\to(K_{1,n},Q)$ if every blue--red
colouring of the edges of $G$ gives a blue $K_{1,n}$ or
a red copy of $Q$. An edge $e$ of $Q$ is \emph{colour-critical}
if $\chi(Q-e)<\chi(Q)$.

\begin{theorem}\label{critical}
For each fixed $k\ge2$ and fixed graph $Q$, we have
$S_k(n)\to(K_{1,n},Q)$ for all sufficiently large $n$
if and only if either $\chi(Q)\le k$ or $\chi(Q)=k+1$ and
$Q$ has a colour-critical edge.
If neither condition holds, then for all sufficiently large $n$
the arrowing property still fails after the addition of any
number of vertices and at most $n/100$ edges to $S_k(n)$.
\end{theorem}

For $k=2$ this gives the fixed-target version of the question
of Erd\H{o}s and Faudree~\cite[pp.~234, 236]{ErdosFaudree92}.
For the related problem concerning complete hosts and large
trees in place of stars see Burr et al.%
~\cite{BurrErdosFaudreeRousseauSchelpGouldJacobson87} and
Burr and Faudree~\cite{BurrFaudree93}. The proof of Theorem~\ref{critical}
does not use Theorem~\ref{main}. It uses a stability argument
in the spirit of Simonovits~\cite{Simonovits68}.

\begin{proof}
Suppose first that no deletion of at most one edge of $Q$ makes
it $k$-colourable. Consider any host as in the last assertion of
the theorem. Take $z,z'\in T$ and $y\in U$ incident to none of
the added edges. Partition $T\setminus\{z,z'\}$ into one set
of order $n-1$ and $k-2$ sets of order $n$. Put $y$ with
the first set. The last class consists of $z,z'$, the rest of
$U$ and all the added vertices. Colour the edges within the
classes blue and the crossing edges red, with the single exception
that $zz'$ is red. Every vertex of the first $k-1$ classes has
blue degree at most $n-1$. The vertices $z,z'$ each have blue
degree $n-1$ and every other vertex of the last class has blue
degree at most $2+n/100<n$ for large $n$. Deleting $zz'$ makes
the red graph $k$-colourable, proving this direction.

For the converse, let $s\ge2$ be fixed and let $K_j(s)$ be the
complete $j$-partite graph with $s$ vertices per part. Let $D$
be $K_k(s)$ with one extra edge inside one part. It suffices to
force a red $D$ in $S_k(n)$ whenever there is no blue $K_{1,n}$.
Indeed, each of the targets in the first assertion embeds in $D$
for $s$ sufficiently large. In the case of a colour-critical edge,
use a $k$-colouring after deleting that edge and observe that its
ends have the same colour.

Suppose to the contrary that we have a sequence of colourings
with $n\to\infty$ avoiding both graphs. Throughout this proof
adjacency and degree refer to the red graph. Count a vertex as
a non-neighbour of itself. Each vertex of $T$ has at most $n$
non-neighbours in the whole graph.

\medskip
\noindent\emph{The red graph on the clique.}
We claim that $T$ contains no $K_k(2s)$. Otherwise, the sum over
its $2sk$ vertices of their numbers of non-neighbours in the
whole graph is at most $2skn$. Since there are $kn+1$ vertices,
some vertex $x$ has fewer than $2s$ non-neighbours in this
$K_k(2s)$. Thus it has a neighbour in each part and at least $s$
in all but at most one part. Take a neighbour in the exceptional
part, or in any part if there is no exception. If $x$ itself lies
in the $K_k(2s)$, use its own part. This gives the extra edge of
$D$. Complete the part of this edge with $s-2$ other vertices
of that part of $K_k(2s)$, and choose $s$ neighbours of $x$ in
each other part.

It follows that there are $o(n^k)$ ordered $k$-cliques in $T$.
Here is the standard averaging argument. A set of at least
$\alpha m^j$ ordered $j$-tuples on $m$ elements, with fixed
$\alpha>0$, contains a product of $j$ sets of size $2s$ for
large $m$. For $j=1$ this is immediate. Otherwise at least
$(\alpha/2)m^{j-1}$ prefixes have at least $\alpha m/2$
possible last entries. Double counting pairs of such a prefix
and a $2s$-set of possible last entries, some common $2s$-set
works for at least
\[
 \frac\alpha2 m^{j-1}
 \binom{\lfloor\alpha m/2\rfloor}{2s}\Big/\binom m{2s}
\]
prefixes, so use induction. For tuples forming cliques the sets
in the product are necessarily disjoint.

Put $r:=k-1$. There are at least $n^r$ ordered $r$-cliques in
$T$, by greedy choice since each chosen vertex excludes at most
$n$ vertices. We can choose one, say $(v_1,\ldots,v_r)$, such
that its common neighbourhood in $T$ has order $o(n)$ and,
for every $i$, the common neighbourhood in $T$ of the other
$r-1$ vertices spans $o(n^2)$ edges. Here the common neighbourhood
of the empty set is $T$. Indeed, for a uniformly chosen ordered
$r$-clique the expectation of the first quantity is
$o(n^k)/n^r=o(n)$. To bound the second expectation, the other
$r-1$ vertices together with the ends of the edge form a
$k$-clique and there are at most $|T|$ choices for $v_i$.
Thus the expectation is $o(n^{k+1})/n^r=o(n^2)$. Minimise the
sum of all these quantities divided by their respective scales.

Let $T_i$ consist of the vertices of $T$ whose only non-neighbour
among $v_1,\ldots,v_r$ is $v_i$. Since the sum of the numbers
of non-neighbours in $T$ of the $v_i$ is at most $rn$, and
all but $o(n)$ vertices are counted at least once, only $o(n)$
are counted more than once. Thus each $T_i$ has order $n+o(n)$
as $|T_i|\le n$. Each $T_i$ spans $o(n^2)$ edges by the choice
of the clique. Discarding $o(n)$ vertices from each $T_i$,
obtain $T_i'$ such that each of its vertices has $o(n)$ neighbours
in $T_i$, uniformly. Since at most $n$ non-neighbours are allowed,
each vertex of $T_i'$ is adjacent to all but $o(n)$ vertices
of every other $T_j'$ and of $U$.

\medskip
\noindent\emph{Placing all the clique vertices.}
Every vertex $x\in T$ has $o(n)$ neighbours in some one of
$T_1',\ldots,T_r',U$, uniformly. Otherwise some $x$ has at least
$\alpha n$ neighbours in each of these sets for fixed $\alpha>0$
on a subsequence. Among its neighbours choose $s$ vertices from
each $T_i'$ in turn and finally $s$ from $U$, requiring all
edges between the chosen groups. This is possible since each
previously chosen vertex excludes only $o(n)$ candidates in a
later group. The resulting $K_k(s)$ together with $x$ contains
$D$. Also, $x$ cannot have $o(n)$ neighbours in two of these
sets, since it has at most $n$ non-neighbours in all.

Assign each $x$ to the set in which it has fewest neighbours.
Write $X_i$ for the vertices assigned to $T_i'$ and $Z$ for those
assigned to $U$. Then $T_i'\subseteq X_i$, so $|X_i|=n+o(n)$
and $|Z|=o(n)$. Every vertex of $X_i$ misses only $o(n)$
vertices in each other $X_j$ and in $U$, and every vertex of
$Z$ misses only $o(n)$ vertices in each $X_i$. Indeed, in each
case $n-o(n)$ non-neighbours have already been accounted for
in the set of assignment.

Each $X_i$ and $Z$ is independent. A red edge inside $X_i$
would give $D$ by taking the edge and $s-2$ further vertices
there, then $s$ vertices successively in each of the other
$X_j$ and finally $s$ in $U$, again choosing all crossing edges.
An edge inside $Z$ would also give $D$. Take $s$ common neighbours
of its ends in each $X_i$, with all crossing edges, and then
take $s-2$ vertices of $U$ adjacent to all these chosen vertices
of the $X_i$.

\medskip
\noindent\emph{The last count.}
Let $a_i:=n-|X_i|\ge0$ and $b:=|Z|$. We have
\begin{equation}\label{critical-sum}
 b=1+\sum_{i=1}^r a_i .
\end{equation}
Fix $z\in Z$. Since $Z$ is independent and $|U|=n$, there are
at least $b$ neighbours of $z$ in $U$. Take a set $Y$ of $b$
of them. Put $W_i:=N(z)\cap X_i$, so $|W_i|=n+o(n)$.
For $y\in Y$ write $d_i(y):=|N(y)\cap W_i|$. We claim that
\begin{equation}\label{critical-miss}
 \sum_{i=1}^r\left(1-\frac{d_i(y)}{|W_i|}\right)
 \ge 1-\frac{2s}{n}.
\end{equation}
If some $d_i(y)<s$, this follows from $|W_i|\ge n/2$.
If two of the $d_i(y)$ are at most $n/3$, their two terms alone
sum to more than one for large $n$. Otherwise, assuming all
$d_i(y)\ge s$, we can choose $s$ neighbours of $y$ in each $W_i$
with all crossing edges, starting with the smallest set of
candidates. In fact, each later set starts with more than $n/3$
candidates and loses only $o(n)$. As before, we can add $s-2$
vertices of $U\setminus\{y\}$ adjacent to all the chosen vertices.
Together with $zy$ this gives $D$, proving \eqref{critical-miss}.

Every vertex of $W_i$ already has $n-a_i$ non-neighbours in
$X_i$, so it has at most $a_i$ non-neighbours in $Y$. Summing
\eqref{critical-miss} and using \eqref{critical-sum} gives
\[
 b-o(1)=b(1-2s/n)
 \le\sum_{i=1}^r\frac{\sum_{y\in Y}(|W_i|-d_i(y))}{|W_i|}
 \le\sum_{i=1}^r a_i=b-1 ,
\]
since $b=o(n)$. This contradiction finishes the proof.
\end{proof}

\begin{corollary}\label{critical-cor}
For every fixed $k\ge3$ and every fixed $(k+1)$-chromatic graph $Q$,
if $Q$ has a colour-critical edge, then for all sufficiently large $n$
\[
 \hat r(K_{1,n},Q)=\binom{kn+1}{2}-\binom n2
\]
with the same uniqueness and containment conclusions as in
Corollary~\ref{edge-Ramsey}. Otherwise
$\hat r(K_{1,n},Q)>\binom{kn+1}{2}-\binom n2+n/100$
for all sufficiently large $n$.
\end{corollary}
\begin{proof}
If $G\to(K_{1,n},Q)$ then $G$ has no avoiding partition, since
a graph of chromatic number $k+1$ cannot lie in the $k$-partite
red graph of the colouring used in the proof of
Corollary~\ref{edge-Ramsey}. Thus the result follows from
Theorems~\ref{main} and~\ref{critical}.
\end{proof}

\subsection*{Deleting a clique}

There is also a consequence for the complete-critical Ramsey
number studied by Wang and Li~\cite{WangLi20}. Given $P,Q$, let
$R(P,Q)$ be the least $m$ such that $K_m\to(P,Q)$, with the
obvious extension of the arrow notation. The complete-critical
Ramsey number $R_{\mathbb K}(P,Q)$ is the largest $p$ such that
$K_{R(P,Q)}$ still arrows $(P,Q)$ after we delete the edges of a
$p$-clique, with value zero if no $p\ge2$ works.

Suppose that $\chi(Q)=k+1$ and $Q$ has a colour-critical edge.
For all large $n$ we have
\[
 R(K_{1,n},Q)=kn+1,\qquad R_{\mathbb K}(K_{1,n},Q)=n .
\]
Indeed, Theorem~\ref{critical} gives both positive arrowing
statements. To see the first lower bound, take $k$ disjoint blue
$n$-cliques with all crossing edges red. For the second upper
bound, use $k-1$ blue $n$-cliques and the independent $(n+1)$-set
left by the deletion, again with all crossing edges red. For
$Q=K_{k+1}$ see~\cite[Theorem~1]{WangLi20}.

\section{Books in the split graph}\label{app:book}

Write $B^{(k)}_q$ for the graph consisting of $q$ copies of
$K_{k+1}$ sharing a $K_k$ and otherwise disjoint.
Theorem~\ref{critical} applies to any fixed $q$. For $k\ge3$
the following simple observation gives a linear range of $q$.
For size Ramsey numbers of stars versus generalised books when
the star is fixed and the number of pages is large, see
Faudree and Sheehan~\cite[Theorem~3]{FaudreeSheehan83}.

\begin{proposition}\label{book-linear}
For all $k\ge3$, $n\ge1$ and
$1\le q\le\lceil((k-2)n+3)/(k+1)\rceil$, we have
$S_k(n)\to(K_{1,n},B^{(k)}_q)$.
Thus for every fixed $k\ge3$, for all sufficiently large
$n$ and all $q$ in the indicated range,
\[
  \hat r(K_{1,n},B^{(k)}_q)=\binom{kn+1}{2}-\binom n2
\]
with the same uniqueness and containment conclusions
as in Corollary~\ref{edge-Ramsey}.
\end{proposition}

\begin{proof}
Suppose there is no blue $K_{1,n}$. Take a red $K_{k+1}$ on a set
$A$ having at least $k$ vertices in $T$, using the same greedy
argument as in Corollary~\ref{edge-Ramsey}. For each vertex $v$
let $m(v)$ be the number of vertices of $A$ to which $v$ is
not joined in red, counting $v$ itself if applicable.
Summing first over $A$ gives
\[
 \sum_v m(v)\le kn+(2n-1),
\]
since a vertex of $T$ has at most $n$ red non-neighbours and
one of $U$ at most $2n-1$. Each $v$ is a common red neighbour of
at least $2-m(v)$ of the $k$-subsets of $A$. Thus some such
$k$-set has at least
\[
 \frac{2(kn+1)-kn-2n+1}{k+1}=\frac{(k-2)n+3}{k+1}
\]
common red neighbours. This proves the first assertion. For
the second assertion use that $B^{(k)}_q$ contains a $K_{k+1}$ and apply
Corollary~\ref{edge-Ramsey}.
\end{proof}

\subsection{The case of triangles}

Write $B_q:=B^{(2)}_q$. The maximum number of pages of a red book
is the maximum number of common red neighbours of the ends of
a red edge. We determine this guaranteed number for $S_2(n)$.
The quantitative question on p.~237 of~\cite{ErdosFaudree92}
concerns the complete graph $K_{2n+1}$. Here the host has an
independent set $U$ of order $n$ and a clique $T$ of order $n+1$.
For the related result on deleting the edges of a path see Wang
and Song~\cite[Theorem~2]{WangSong25}.

\begin{theorem}\label{book-theorem}
For all sufficiently large $n$, the largest integer $q$ such
that every blue--red edge colouring of $S_2(n)$ contains a
blue $K_{1,n}$ or a red $B_q$ is
\[
 q_0:=\min\{q\in\mathbb N:q(q+1)\ge n+1\}.
\]
\end{theorem}

\begin{proof}
For the upper bound, partition $T$ into $X,Y$ and $U$ into
$V,W$, where $|Y|=|W|=q_0$. Colour all edges between $X,Y$,
between $X,V$ and between $Y,W$ red. Give each vertex of $X$
one red neighbour in $W$, distributing these choices as evenly
as possible. Colour all remaining edges blue. As $n$ is large,
$2\le q_0<n$, so every blue degree is at most $n-1$. Each red
triangle uses one vertex from each of $X,Y,W$. The edges between
$X,Y$ are in just one red triangle each, the red edges between
$X,W$ are in $q_0$ each, and those between $Y,W$ are in at most
$\lceil |X|/q_0\rceil\le q_0$ each.

Suppose conversely that there is a sequence of counterexamples
with $n\to\infty$, no blue $K_{1,n}$ and at most
$t:=q_0-1$ red triangles through each edge. Thus $t\sim\sqrt n$.
Write $N(x)$ for the red neighbourhood of $x$ and $\overline N(x)$
for its complement in $T\cup U$. For $x\in T$ we have
$|N(x)|\ge n+1$, so $x$ has a red neighbour in $T$.

\medskip
\noindent\emph{The red graph on $T$ is bipartite.}
Indeed, for each red edge $xy$ in $T$ we have
$|N(x)\cap N(y)|\le t$, so at most $t-1$ vertices lie outside
$N(x)\cup N(y)$. Thus
\begin{equation}\label{book-near}
 |N(x)\mathbin{\triangle}\overline N(y)|\le 2t-1,\qquad
 |N(x)\mathbin{\triangle}N(y)|\ge 2n+2-2t.
\end{equation}
Fix such an edge $xy$. For any $z\in T$ take a red neighbour
$w\in T$. The sets $N(x)\cup N(y)$ and $N(z)\cup N(w)$
have a common vertex in $T$, since each misses at most $t-1$
vertices. Hence a red walk in $T$ of length two or three joins
$z$ to $x$ or $y$. If its length is three, append the edge
$xy$, obtaining a walk of even length at most four.
By \eqref{book-near} the neighbourhoods of the ends of any
two-edge red walk in $T$ differ in at most $4t$ positions.
Thus $N(z)$ differs from one of $N(x),N(y)$ in at most $8t$
positions. As $16t<2n+2-2t$, this determines a partition
$X,Y$ of $T$, with $x\in X$, $y\in Y$, and all edges inside
either part blue by \eqref{book-near}.
Moreover each vertex of $X$ misses at most $9t$ vertices of
$Y$ in red. Indeed, $x$ misses at most $t-1$ since $N(y)$
avoids $Y$, and we lose at most a further $8t$. The symmetric
bound holds for the vertices of $Y$.

\medskip
\noindent\emph{Counting the red edges into $U$.}
Write $a:=|X|\ge b:=|Y|$, interchanging the parts if necessary.
Every vertex of $X$ has at least $a$ red neighbours in $U$,
and every vertex of $Y$ has at least $b$. For $u\in U$ let
$d_X(u),d_Y(u)$ be its red degrees into the two parts.
If both are positive, both are at most $10t$. Indeed, a red
neighbour in $Y$ misses at most $9t$ of the red neighbours
of $u$ in $X$, and the red edge joining it to $u$ lies in at
most $t$ red triangles. The other bound is symmetric.
Since
\[
 \sum_{u\in U}\left(\frac{d_X(u)}a+\frac{d_Y(u)}b\right)
 \ge a+b=n+1,
\]
some summand exceeds one, whence $b\le20t$.

Put $W:=\{u\in U:d_Y(u)>0\}$, $q:=|W|$ and $R:=q-b\ge0$.
Let $E$ be the set of red edges between $X$ and $W$.
Every vertex of $X$ has at least $a-(n-q)=R+1$ red neighbours
in $W$. Every vertex of $Y$ has at most $R$ blue neighbours
in $X\cup W$, as $b-1$ in $Y$ and $n-q$ in $U\setminus W$
are already blue neighbours. Consequently $d_X(u)\le R+t$ for
$u\in W$, by considering a red edge from $u$ to $Y$ as before.
Thus
\begin{equation}\label{book-count}
 a(R+1)\le |E|\le q\min\{10t,R+t\}.
\end{equation}
Since $a\sim n$ and $b=O(t)$, the bound
$a(q-b+1)\le10tq$ gives $q=O(t)$ and then $R=O(1)$.

Every vertex of $X\cup W$ is incident to at most
$\max\{q,R+t\}$ edges of $E$. Hence for each $y\in Y$, at
most $R\max\{q,R+t\}$ edges of $E$ have an end joined to $y$
in blue. Counting the triangles
formed by $Y$ and $E$ gives
\begin{equation}\label{book-final}
 t|E|\ge b\big(|E|-R\max\{q,R+t\}\big).
\end{equation}
In particular $b\le t+O(1)$ since $|E|\ge a$.
Thus $q\le t+O(1)$, and \eqref{book-count} gives
$R+1\le (t+O(1))^2/a=1+o(1)$. Hence $R=0$.
Now \eqref{book-final} gives $q=b\le t$ and
\eqref{book-count} gives $a\le qt$. Therefore
$n+1=a+b\le t(t+1)$, contrary to the definition of $q_0$.
\end{proof}

In particular the conclusion for fixed $q\ge3$ differs from the assertion about books with
at least three pages in~\cite[p.~234]{ErdosFaudree92}.
Here is the issue with the suggested colouring there. Put
$n:=2m-1$. The red graph on $T$ is a complete bipartite graph
with parts of size $m$, and each vertex of $T$ has $m$ red
neighbours in $U$. If a vertex $y\in U$ has red neighbours in
both parts, then, to avoid a red book with three pages, it can have
at most two in either part. Indeed, the edge from $y$ to one
part has all the red neighbours of $y$ in the other part as common
red neighbours of its ends. Thus for $m\ge4$ every vertex of $U$
has at most $m$ red neighbours. This accounts for at most
$(2m-1)m$ red crossing edges, whereas the count from $T$ is
$2m^2$.

\section{The complete finite calculation}\label{app:code}

Here is the whole program for Section~\ref{finite}. Save the
listing as \texttt{finite.py} and run \texttt{python3 finite.py}
with Python 3.9 or later and assertions enabled. It requires
only the standard library. The source of this article contains
the listing as plain text in the \texttt{verbatim} environment.

The variable \texttt{L} denotes $\lambda$ and \texttt{W} denotes
$\omega$. Inside \texttt{check}, \texttt{d,D} enclose $\Delta$
and \texttt{r} denotes $\rho$. The variable \texttt{F0} is $L_*$
from \eqref{few-constant}. In the last loop \texttt{h} denotes
$\delta$, and \texttt{x,z} bound the left side of \eqref{fi-price}
from below at $l=w,0$, respectively.

\begingroup
\footnotesize
\begin{verbatim}
from fractions import Fraction as F
from math import ceil, comb, isqrt
from functools import lru_cache

if not __debug__:
    raise RuntimeError("Enable assertions")
U = 10**10
margin = F(36, 100000)

def up(x):
    return F(ceil(x*U), U)

def series(x):
    assert isinstance(x, F) and 1 <= x <= 2
    t = (x-1)/(x+1)
    return 2*sum(t**i/i for i in range(1, 24, 2))

log2 = series(F(2))

def logs(x):
    assert x > 0
    j = 0
    while x < 1:
        x *= 2
        j -= 1
    while x > 2:
        x /= 2
        j += 1
    assert abs(j) < 100
    z = up(j*log2 + series(x))
    return z-F(2,U), z+F(1,U)

def line(K, a, L):
    N = 128
    S = T = 0
    d = logs(1+a)[1]
    assert d <= L <= 1
    for i in range(1, N+1):
        p = F(i*i, N*N)
        h = F(2*i-1, N*N)
        z = logs(1+a/(p-h/2))[0]
        x, y = logs(1+a/p)
        assert z > 0 and x > 0
        S += up(h*d/z)
        v = logs(L/x)[1]-1
        g = h/2 if i == N else F(2*i, N*N)
        T += up(g*max(v/x, v/y))
    W = L*(S-F(1,2))
    return 1+L*(T+F(1,200))+K*W, W

@lru_cache(None)
def cdf(n, i, s):
    if n == 0:
        return (0,1)
    p = cdf(n-1, max(i-1,0), s)
    a = 50 if i else s
    return (0,)+tuple((100-a)*x+a*y for x,y in zip(p[1:]+p[-1:],p))

def mass(n, j, w, s):
    if w > j:
        return 1
    rows = [cdf(n,i,s) for i in range(n+1)]
    return F(max(p[min(h,n+1)]-p[min(h-w,n+1)]
                 for p in rows for h in range(j,j+w+1)),100**n)

def check(K):
    j = (K+1)//2
    u = F(10**5,isqrt(10**10*K))
    c,L = 54*u/(100+81*u),4*u/5
    if K <= 6:
        c,L = F(17,100),F(8,25)
    a,y = c/(1-2*c),1-c
    b = 1/(1+a)
    A,W = line(K,a,L)
    d,D = logs(y/b)  # Lower and upper bounds on Delta
    assert 0 < c <= F(1,5) and a <= F(26,100) and K*a*a <= F(66,100)**2
    assert A > 0 and (2+(2+2*c)/(1-2*c))*A < K*L
    assert 3*A < 1-b**K
    assert max(L*a/2,5*W/2) <= d <= D <= min(3*W,logs(1+a)[0]/5)
    assert 27*L >= 40*logs(1/y)[1]
    # Symmetric interval probabilities and the common bounds
    H = [0]
    for i in range(j):
        n = 2*j-i-2
        H.append(H[-1]+F(comb(n,j-1),2**n))
    assert H[j] == 1
    H += [1]*(K-j)
    P = [up(b**i) for i in range(K+1)]
    Q = [up(y**i) for i in range(K+1)]
    C = min((1-Q[i])/H[i] for i in range(1,j+1))
    assert F(41,100) <= C < 1 and A <= 27*C/50
    assert 5*A-L*y <= 499*C/200
    for i in range(1,K+1):
        assert 1-Q[i] > 2*A*H[max(0,i+2*j-K-1)]+margin
    # Common suffix bounds and one price comparison
    F0 = min(C,L/(2*H[1]))
    assert F0 >= 3*A/2
    assert K>=10 or 3*A-F0 < L*y
    assert K>=20 or 4*A-5*F0/3 < L*y
    r = F(7,2*j) if K<68 else 0
    cap = max(i for i in range(K) if 1-P[i] <= (2+P[i//2])*A+W*i)
    assert 0 <= r <= 2 and r*W*cap <= 2*A*(1+2*d/L)
    if K>=10:
        assert c <= F(1,6) and 2*D/L <= F(1,5)
        assert r*W*cap <= 3*A/10
    if K>=20:
        assert a <= F(13,100) and W*K<=F(11,100) and A<=F(289,1000)
    p0=33 if K in (6,10) else 35
    if K<68:
        m=2 if K<10 else 3 if K<20 else 4
        z = sum(comb(K,i)*p0**i*(100-p0)**(K-i) for i in range(j,K+1))
        assert m*z < (100-p0)*100**(K-1)
    ratio = 2*A*(1+2*D/L)
    count = 0
    for w in range(K+1):
        t = max(0,cap-w)
        tests = range(K+1) if r else {int(w==0),t//2,(t+1)//2}
        for h in tests:
            if h+w == 0:
                continue
            V = mass(K-h,j,w,p0) if r else H[w]
            x = 1-P[w]+(2*d/L)*(1-P[h])
            z = 1-Q[w]+(2*d/L)*(1-P[h]*Q[w])
            cost = W*min(cap,w+2*h)*(1+r*(F(1,2)-V))
            assert min(x,z) > cost+ratio*V+margin,(K,w,h)
            count += 1
    return count

total = 0
for K in range(5,400):
    count = check(K)
    print(K,count,flush=True)
    total += count
assert total == 201217

print("Total",total)
\end{verbatim}
\endgroup

\section{Further related work}\label{app:related}

This appendix was added by Claude Opus~5.6 while proofreading the
paper. We discuss papers which are closely related to the results
above but have not been mentioned so far, and explain how they are
connected to them. Nothing in this appendix is used in the proofs above.
We say so if we have seen a result only as quoted in another paper
or in a scanned copy which is hard to read.
Let $L$ be as in \eqref{target} and let $v(G)$ denote the order
of a graph~$G$.

\subsection{Two colours}

Let $\mathcal C$ be the family of all odd cycles and let
$\hat r(K_{1,n},\mathcal C)$ be the minimum size of a graph in which
every blue--red edge colouring gives a blue $K_{1,n}$ or a red odd
cycle. Then
\begin{equation}\label{two-colours}
 b_2(n)=\hat r(K_{1,n},\mathcal C).
\end{equation}
Indeed, given a partition of $V(G)$ into two good sets, colour the
edges inside the parts blue and the crossing edges red. Conversely,
if the red graph has no odd cycle, take a partition of $V(G)$ into two
sets each independent in the red graph. All edges of $G$ inside the
parts are blue, so both parts are good if there is no blue $K_{1,n}$.

By \eqref{two-colours}, the question of Erd\H{o}s~\cite{Erdos81} whether
$b_2(n)=\binom{2n+1}2-\binom n2$ for every $n\ge3$ is Problem~613 in the
database~\cite{Bloom26}. It is listed there as disproved, with
reference to~\cite{Pikhurko01}. The page also states that
the equality fails already for $n=5$ and that this has been
formalised in Lean. This problem is precisely the case $k=2$, which is
excluded in Theorem~\ref{main}.

The proposed value is however correct for hosts of the least
possible order $2n+1$. Namely, Erd\H{o}s and
Faudree~\cite[Theorem~4]{ErdosFaudree98} proved that, for $n\ge3$, every
graph with $2n+1$ vertices and $\binom{2n+1}2-\binom n2-1$ edges has
a partition into two good sets. (The bound $n\ge3$ is ours, as we could
not read the one in the scanned copy that we have used. It is needed, since
$K_5$ without two disjoint edges is a counterexample for $n=2$.)
This is also the case $k=2$ of Proposition~\ref{least-order} below.
Furthermore, \cite[Theorem~2]{ErdosFaudree98} states that
\[
 S_2(n)\to(K_{1,n},C_m)\qquad\text{for $n\ge2$ and every odd $m$ with
 $3\le m\le n+3$},
\]
where $C_m$ is the cycle of length~$m$. This is relevant for
Theorem~\ref{critical}. Indeed, each edge of an odd cycle is
colour-critical, so Theorem~\ref{critical} with $k=2$ gives the same
conclusion for every fixed odd $m$ and all sufficiently large $n$.
In~\cite{ErdosFaudree98} the length of the cycle can grow linearly
with~$n$. The survey of size Ramsey numbers by Faudree and
Schelp~\cite{FaudreeSchelp02} also discusses the conjecture
of~\cite{FaudreeSheehan83} for stars versus cliques and its failure for
triangles. We have read this survey in a scanned copy, too.

\subsection{Hosts of the least possible order}

As we noted in the introduction, a graph without an avoiding partition
has at least $kn+1$ vertices. For graphs of this order the exact answer
is known for all $n\ge2$, not only for large~$n$. It explains the restriction on
$n$ after Theorem~\ref{main}. We include a proof since it is short
and uses only the component argument from Section~\ref{sec:reduce}.

\begin{proposition}\label{least-order}
Let $k,n\ge2$. The minimum number of edges in a graph of order $kn+1$
without an avoiding partition is
\[
 \begin{cases}
 \binom{kn+1}2-\binom n2&\text{if $n$ is odd or $n>k$},\\[2pt]
 \binom{kn+1}2-\frac{kn}2&\text{if $n$ is even and $n\le k$}.
 \end{cases}
\]
\end{proposition}
\begin{proof}
Let $G$ be a graph of order $kn+1$ and let $F$ be its complement. As noted
in the introduction, $G$ has no avoiding partition if and only if
\begin{equation}\label{no-isolate-free}
 \text{for every $(n+1)$-set $Z\subseteq V(G)$ the graph $F[Z]$ has an
 isolated vertex}.
\end{equation}
Thus we have to maximise $e(F)$ under \eqref{no-isolate-free}.
By the component argument in Section~\ref{sec:reduce},
\eqref{no-isolate-free} implies that $F$ is a matching, allowing
isolated vertices, or at most $n$ vertices of $F$ have positive degree.
In the latter case we have $e(F)\le\binom n2$.
Suppose that $F$ is a matching. If $n$ is odd then $F$ has at most
$(n-1)/2\le\binom n2$ edges, as otherwise the $n+1$ end-vertices of any
$(n+1)/2$ of its edges violate \eqref{no-isolate-free}. If $n$ is even then
$e(F)\le\lfloor(kn+1)/2\rfloor=kn/2$. This proves the lower bound on
$e(G)$, since $kn/2>\binom n2$ if and only if $n\le k$.

To see that these bounds are attained, let $F$ consist of a clique of order $n$
and isolated vertices, in which case $G=S_k(n)$. This satisfies
\eqref{no-isolate-free}, as every $(n+1)$-set contains an isolated vertex of $F$.
If $n$ is even, we can also take for $F$ a matching with $kn/2$ edges.
It satisfies \eqref{no-isolate-free} since $n+1$ is odd.
\end{proof}

For $n\ge3$, Proposition~\ref{least-order} is a special case of a result of Erd\H{o}s, Reid,
Schelp and Staton~\cite[Theorem~2]{ErdosReidSchelpStaton96}, who
determined the minimum size of a graph of order $n+k'$ in which every
$(n+1)$-set contains a star with $n$ edges. Our case is $k'=(k-1)n+1$. For even
$n$ the two cases in~\cite{ErdosReidSchelpStaton96} are separated
at $k'=(n-1)^2$, which corresponds to $n=k+1$, when
$\binom n2=kn/2$. (Some formulas are garbled in the copy of~\cite{ErdosReidSchelpStaton96}
that we have read, but the above is consistent with them.) The analogous result for edge colourings, for $K_{1,n}$
versus $K_{k+1}$ and with hosts of order $R(K_{1,n},K_{k+1})=kn+1$,
is Theorem~1 of Faudree and Sheehan~\cite{FaudreeSheehan83}.

It is instructive to compare this with the result of Low~\cite[Theorem~3.1]{Low26},
who asks for the \emph{fewest} edges whose removal from $K_{kn+1}$
destroys the arrowing property for $(K_{1,n},K_{k+1})$. His theorem gives
$\lceil(n+1)/2\rceil$ edges for $n\ge2$. The optimal choices are
the $(n+1)/2$ edges of a matching if $n$ is odd, and $(n-2)/2$
disjoint edges together with a disjoint path with two edges if $n$ is even.
In terms of \eqref{no-isolate-free}, these are exactly the smallest graphs of order
$n+1$ without isolated vertices. Thus the arrowing property of $K_{kn+1}$ can
be destroyed by removing about $n/2$ suitable edges, while it survives the
removal of all $\binom n2$ edges of an $n$-clique.

The question answered in Theorem~\ref{main} is whether fewer edges suffice when
the order of the host is not restricted. For $k=2$ this is indeed the case, as the value in
Proposition~\ref{least-order} is then $(3+o(1))n^2/2$ while
$b_2(n)=(1+o(1))n^2$ by~\cite[Theorem~1]{Pikhurko01}. By
Theorem~\ref{main}, for every fixed $k\ge3$ and all large $n$ additional
vertices do not help.

\subsection{Size, maximum degree and density}

There are other natural ways to measure how sparse a graph
without an avoiding partition can be. The first one is the maximum degree. By
\eqref{app:lovasz} every graph $G$ without an avoiding partition satisfies
$\Delta(G)\ge kn$. The split construction has $kn+1$ vertices and maximum
degree $kn$. Hence, for every fixed $k\ge3$ and all large $n$, it minimises
simultaneously the order, the maximum degree and, by Theorem~\ref{main},
the size. For edge colourings the corresponding parameter is the degree Ramsey
number, that is, the minimum of $\Delta(G)$ over all graphs $G$ in which every
colouring of the edges with $s$ colours gives a monochromatic $K_{1,n}$.
Kinnersley, Milans and West~\cite{KinnersleyMilansWest12} proved that for
$s\ge2$ it is equal to $s(n-1)$ if $n$ is even and to $s(n-1)+1$ if $n$ is odd. We
quote this from~\cite[Theorem~5.5]{AboulkerAubianHuang22}. As in the
introduction, there is a dependence on the parity of $n$, which disappears
in the vertex version.

The second one is the \emph{maximum average degree}
\[
 \operatorname{mad}(G):=\max\left\{\frac{2e(H)}{v(H)}:
 H\subseteq G,\ v(H)\ge1\right\}.
\]
Its infimum over all graphs without an avoiding partition was
introduced, for a general forbidden monochromatic graph in place of a star,
by Kurek and Ruci\'nski~\cite{KurekRucinski94}, with $e(H)/v(H)$ in place of $2e(H)/v(H)$. We have seen only the abstract of
this paper. Hendrey and
Wood~\cite{HendreyWood19}, improving a result of Havet and
Sereni~\cite{HavetSereni06}, proved that every graph with maximum average
degree less than $(2d+2)k/(d+2)$ can be coloured with $k$ colours, even from
arbitrary lists of $k$ colours, so that every vertex has at most $d$ neighbours of its
own colour. On taking $d:=n-1$ we obtain that every graph $G$
without an avoiding partition satisfies
\begin{equation}\label{mad-lower}
 \operatorname{mad}(G)\ge\frac{2kn}{n+1}.
\end{equation}
On the other hand, for all $k$ and $n$ there are graphs without an avoiding
partition such that $\operatorname{mad}(G)<2k$, see~\cite{HavetSereni06}
and~\cite[Section~5]{Wood18}. We quote the results of~\cite{HavetSereni06}
from~\cite{HendreyWood19} and~\cite{Wood18}. By \eqref{mad-lower}, the infimum tends to $2k$ as $n\to\infty$, while
the average degree of the split construction is
\[
 \frac{2L}{kn+1}=\frac{(k^2-1)n^2+(k+1)n}{kn+1}
 =\left(\frac{k^2-1}k+o(1)\right)n .
\]
In this sense the hosts with the fewest edges are very far from being the
sparsest ones. Theorem~\ref{main} also gives some information about the latter.
Namely, let $k\ge3$ be fixed, let $n$ be sufficiently large and let
$G$ be a graph with $\operatorname{mad}(G)\le2k$ and without an avoiding
partition. Since $2e(G)/v(G)\le\operatorname{mad}(G)\le2k$, we have
\[
 v(G)\ge\frac{e(G)}k\underset{\eqref{target}}{\ge}\frac Lk
 =\frac{(k^2-1)n^2+(k+1)n}{2k}.
\]
Thus such a graph has quadratically many vertices in terms of~$n$,
compared with the $kn+1$ vertices of $S_k(n)$.

For two colours and a given order $N$, one can ask for the minimum size $f(i,j,N)$ of an
\emph{$(i,j)$-critical} graph with $N$ vertices. This is a graph
whose vertex set cannot be partitioned into two sets inducing maximum degree
at most $i$ and at most $j$, respectively, although this is possible for each of
its proper subgraphs. This function was studied mainly when $i$ and $j$
are fixed and $N$ is large, see Borodin and Kostochka~\cite{BorodinKostochka14},
Kostochka and Xu~\cite{KostochkaXu24} and the references there. Since a graph of minimum size without an avoiding partition
is critical once we delete its isolated vertices, we have
$b_2(n)=\min_N f(n-1,n-1,N)$.

Finally, we mention a recent preprint of Wang and Chen~\cite{WangChen26}. According
to its abstract, it estimates the average size of a
class in an optimal defective colouring of the random graph $G(N,p)$, when $p\to0$,
$Np\to\infty$ and the defect is asymptotic to a constant multiple of $\log(Np)$.
This is the same colouring problem but for typical rather than extremal hosts. The web page
of~\cite{WangChen26} states that the text is primarily AI-generated and has not been
checked by a human, and we have not checked it either.

\subsection{Other versions for stars versus a fixed graph}

The pair in Corollary~\ref{edge-Ramsey} was also considered for other versions
of the size Ramsey number.

In the on-line version, edges are presented one at a time and each has
to be coloured blue or red at once. Grytczuk, Kierstead and
Pra\l at~\cite[Proposition~4.5]{GrytczukKiersteadPralat08} showed that a blue $K_{1,n}$
or a red $K_{k+1}$ can be forced by presenting at most $\binom{k+1}2n$
edges. This is linear in $n$ for every fixed $k$. By contrast,
Corollary~\ref{edge-Ramsey} shows that, if all edges have to be
presented in advance, then the smallest possible number is $((k^2-1)/2+o(1))n^2$ for $k\ge3$.

In the induced version, let $\operatorname{IR}(Q,K_{1,n})$ be the minimum order of a graph
$G$ such that, for every blue--red colouring of the edges of $G$, there is an induced subgraph
of $G$ which is isomorphic to $K_{1,n}$ and has all edges blue, or is isomorphic to $Q$ and
has all edges red. For a fixed
$(k+1)$-chromatic graph $Q$, any $\gamma>0$ and all large $n$, Axenovich and
Gorgol~\cite[Theorem~2]{AxenovichGorgol21} proved that
\[
 kn<\operatorname{IR}(Q,K_{1,n})\le(k^2+\gamma)n .
\]
As in Corollary~\ref{critical-cor}, a fixed graph is compared with a
large star and the main parameter is the chromatic number. If copies are not
required to be induced and $Q$ has a colour-critical edge, then the minimum order is $kn+1$ for all large $n$ by
Theorem~\ref{critical}, as was observed at the end of Appendix~\ref{app:critical}.
For the induced version with $Q=K_{k+1}$ the exact value
$\binom{k+1}2(n-1)+k+1$ of Gorgol is quoted in~\cite[Section~2.1]{AxenovichGorgol21}.

The condition $\chi(Q)\ge3$ is essential for the quadratic growth of
$\hat r(K_{1,n},Q)$. If $Q$ is a fixed bipartite graph with at least one edge, then
$\hat r(K_{1,n},Q)/n$ tends to a finite limit by~\cite{Pikhurko02}. For
example, it was shown there that
$\hat r(K_{1,n},K_{s,t})=4(s-1)n+O(1)$ for any fixed $t\ge s\ge2$.
Together with~\cite[Corollary~1]{Pikhurko01} and \cite[Corollary~1.2]{Pikhurko26}
this gives the order of magnitude of $\hat r(K_{1,n},Q)$ for every fixed graph
$Q$ with at least one edge.

For star forests there are other exact results where the extremal graphs are known as well.
Burr, Erd\H{o}s, Faudree, Rousseau and
Schelp~\cite{BurrErdosFaudreeRousseauSchelp78} conjectured a formula for
any pair of star forests and proved it when all components of each forest have
the same size. We quote this
from Davoodi, Javadi, Kamranian and Raeisi~\cite{DavoodiJavadiKamranianRaeisi25}, who
proved further cases of the conjecture. For one forest with exactly two components see
You~\cite{You26}. The extremal graphs for several colours were
characterised by Fu, Luo and Ni~\cite{FuLuoNi26} when, for each colour, all
components of the corresponding forest have the same size. In contrast to $S_k(n)$, they
are, apart from some small cases, vertex-disjoint unions of stars.

For several stars and cliques, restrict the host to have the
order
\[
 N:=R(K_{1,q_1},\dots,K_{1,q_a},K_{p_1},\dots,K_{p_b}).
\]
Let $s$ be the number of even integers among $q_1,\dots,q_a$. Javadi and
Miralaei~\cite[Theorem~4]{JavadiMiralaei26} proved that, if $s$ is positive and even, then
the minimum size of such a host with the arrowing property is $\binom N2-\frac s2+1$. This
continues the work in~\cite{MiralaeiShahsiah20}. Hence, for example, for two stars with an even
number of edges each and any cliques, no edge at all can be removed from the complete graph.
This is in sharp contrast with one star, when one can
remove an $n$-clique by Proposition~\ref{least-order} and~\cite[Theorem~1]{FaudreeSheehan83}.

\subsection{Colour-critical targets and star-critical Ramsey numbers}

Theorem~\ref{critical} has another consequence, similar to that for deleting a
clique in Appendix~\ref{app:critical}. For graphs $P,Q$ let $R:=R(P,Q)$. The
\emph{star-critical Ramsey number} $r_*(P,Q)$ was introduced by Hook and
Isaak~\cite{HookIsaak11} as the smallest $\ell$ such that the graph obtained from $K_{R-1}$ by
adding a new vertex adjacent to exactly $\ell$ of its vertices arrows $(P,Q)$.

\begin{proposition}\label{star-critical}
Let $k\ge2$ be fixed and let $Q$ be a fixed $(k+1)$-chromatic graph with a
colour-critical edge. Then $r_*(K_{1,n},Q)=(k-1)n+1$ for all sufficiently large $n$.
\end{proposition}
\begin{proof}
Let $n$ be sufficiently large. We have $R(K_{1,n},Q)=kn+1$ by the end of
Appendix~\ref{app:critical}. If we add a vertex $x$ adjacent to $(k-1)n+1$ vertices of
$K_{kn}$, then $x$ has exactly $n-1$ non-neighbours. The obtained graph contains $S_k(n)$ as a
subgraph, since we can take $x$ and its non-neighbours for the
independent set of order $n$. Thus it arrows $(K_{1,n},Q)$ by Theorem~\ref{critical}.

Suppose now that $x$ is adjacent to exactly $(k-1)n$ vertices of $K_{kn}$. Let $V_k$ be
the set of the $n$ non-neighbours of $x$ and partition the neighbours of $x$ into
$n$-sets $V_1,\dots,V_{k-1}$. Colour the edges inside each
$V_i$ blue and all other edges red. The blue graph has maximum degree $n-1$. The red graph is $k$-partite with parts
$V_1,\dots,V_{k-1},V_k\cup\{x\}$, so it does not contain~$Q$. The same applies to
every smaller degree of $x$, by passing to a subgraph.
\end{proof}

For $Q=K_{k+1}$ and every $n\ge1$ this is a special case of the result of Hook and
Isaak~\cite{HookIsaak11} that $r_*(T,K_{k+1})=(k-1)n+1$ for every tree $T$ with $n$
edges, which we quote from~\cite[Corollary~2.4]{KamranianRaeisi21}. It implies the bound
\begin{equation}\label{star-bound}
 \hat r(K_{1,n},K_{k+1})\le\binom{kn}2+(k-1)n+1=\binom{kn+1}2-(n-1),
\end{equation}
which is the case of a star of a general upper bound by Kamranian and
Raeisi~\cite[Equation~(2)]{KamranianRaeisi21} for a forest versus a clique. Their bound
is attained when the forest is a matching with $t$ edges and the clique has order at
least $4t-1$. For large stars Corollary~\ref{edge-Ramsey} shows that
\eqref{star-bound} is not sharp, and that the right number of saved edges is $\binom n2$ rather than $n-1$.

Jiang and Hou~\cite{JiangHou23} considered the generalised fan $K_1+\ell K_t$,
which consists of $\ell$ vertex-disjoint copies of $K_t$ and a vertex adjacent to all of
them. For a fixed graph $Q$ as in Proposition~\ref{star-critical}, fixed $t\ge2$ and large $\ell$ they proved that
\[
 R(Q,K_1+\ell K_t)=k\ell t+1,\qquad r_*(Q,K_1+\ell K_t)=(k-1)\ell t+t .
\]
The star $K_{1,n}$ is the excluded case $t=1$ and $\ell=n$. In this case the right hand sides
become $kn+1$ and $(k-1)n+1$, in agreement with the
values in Appendix~\ref{app:critical} and Proposition~\ref{star-critical}. Thus
Theorem~\ref{critical} supplies the case $t=1$ of their result, and shows moreover that all
edges inside an $n$-set can be removed for a star.

\subsection{Books in the complete graph}

Theorem~\ref{book-theorem} determines the number of pages of a red book which one can guarantee
in the split graph $S_2(n)$. As we mentioned in Appendix~\ref{app:book}, the question
in~\cite[p.~237]{ErdosFaudree92} is about $K_{2n+1}$ instead. There the answer
is of a different order of magnitude. The averaging from the proof of
Proposition~\ref{book-linear} applies as follows.

\begin{proposition}\label{complete-pages}
If $q\ge1$ and $n\ge\max\{1,3q-4\}$ then $K_{2n+1}\to(K_{1,n},B_q)$.
\end{proposition}
\begin{proof}
Consider an edge colouring of $K_{2n+1}$ without a blue $K_{1,n}$. For a vertex $v$ let
$N(v)$ be the set of its red neighbours. Then $|N(v)|\ge2n-(n-1)=n+1$. In particular, the
ends of every red edge have at least $2(n+1)-(2n+1)=1$ common red neighbour. Hence there is a
red triangle. Let $A$ be its vertex set. For each vertex $v$ let $m(v)$ be the
number of vertices of $A$ to which $v$ is not joined in red, counting $v$ itself if $v\in A$.
Each vertex of $A$ is counted for at most $n$ vertices $v$, so $\sum_v m(v)\le3n$. Every
$v$ is a common red neighbour of at least $2-m(v)$ of the three pairs in $A$.
Indeed, this number of pairs is $3$ if $m(v)=0$, $1$ if $m(v)=1$ and $0$ otherwise. Therefore some pair in $A$ has at least
\[
 \frac{2(2n+1)-3n}3=\frac{n+2}3>q-1
\]
common red neighbours, where the last inequality is equivalent to $n>3q-5$. As this pair
is joined by a red edge, we obtain a red $B_q$.
\end{proof}

This is not new. Rousseau and Sheehan~\cite{RousseauSheehan78} proved
that $R(K_{1,n},B_q)=2n+1$ for $n\ge3q-4$, and Erd\H{o}s, Faudree, Rousseau and
Schelp~\cite{ErdosFaudreeRousseauSchelp88} extended this from stars to all
trees with $n$ edges. We quote the former result from the latter paper. Thus the
complete graph $K_{2n+1}$ forces a red book with at least
$\lfloor(n+4)/3\rfloor$ pages. By Theorem~\ref{book-theorem}, after removing the edges of an
$n$-clique from $K_{2n+1}$ the number of pages that we can guarantee drops to
$q_0=(1+o(1))\sqrt n$. For fixed $k\ge3$ there is no such drop in the order of magnitude, since
Proposition~\ref{book-linear} gives linearly many pages already in $S_k(n)$.

For the size Ramsey number of a book versus itself, Conlon, Fox and
Wigderson~\cite[Theorem~1.3]{ConlonFoxWigderson23} proved that, for each fixed $k\ge2$ and all
large $q$, the minimum size of a graph in which every blue--red edge colouring gives a
monochromatic $B^{(k)}_q$ is $\Theta(k2^kq^2)$, where the implied constants are absolute.
Proposition~\ref{book-linear} and Theorem~\ref{book-theorem} concern the
off-diagonal problem with one of the books replaced by a star.

\bibliographystyle{plain}
\bibliography{\jobname}
\end{document}